\documentclass[11pt]{article}
\usepackage[margin=.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N_0}
\newcommand{\A}{\mathbb R_{\rm alg}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\ri}{\operatorname{relint}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\cl}{\operatorname{cl}}
\title{Exact integer moment optimization:\\decidability, universal values and optimizer topology}
\author{Jonathan Alter}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We establish exact decision and optimization algorithms for arithmetic moment cones, separating actual finite laws from their projected closures. Quadratic features on integer points in rational polyhedra admit exact closure and quasiconvex optimization, without a trace bound. For arbitrary convex semialgebraic mixed-integer atom admission, the same conclusions hold for affine features; a boundary-slice and torus-averaging argument gives the missing projected closure algorithm. Degree two already makes feasibility undecidable on a fixed relatively open convex rational support. We also identify cubic--quartic boundaries for dense algebraic lattices, a noncoercive ordinary cubic sector, and exact closed-cone recognition at arbitrary order under a proper positive read. On the negative side, fixed quadratic moment objectives exhibit constant-gap hardness, universal right-c.e. values and undecidable optimizer topology. A fixed compact feasible set and one rational objective coefficient already encode noncomputable phase transitions. These results distinguish exact closure, value approximation, attainment and topology, and include precise scope and proofs.
\end{abstract}
\noindent\textbf{AI disclosure.} Jonathan Alter directed the research. The mathematics, proofs, independent checks and manuscript preparation were generated by ChatGPT and other AI research agents under his direction. Independent AI checks are not human peer review; no independent human mathematical or formal verification is claimed.


\section{Results and scope}
Let \(\A\) denote the real algebraic numbers. A semilinear integer set means a finite union of sets \(b+\sum_j\N r_j\), with integral base and generators; no independence or sign condition on generators is imposed. All input data and real semialgebraic formulas are effective over \(\A\), so algebraic arithmetic and real quantifier elimination are available \cite{bpr}. Throughout, \(\cone S\) denotes finite nonnegative linear combinations, including zero.

\begin{theorem}[Projected quadratic closure]\label{main}
Let \(\Phi_i:S_i\to\R^m\) be finitely many quadratic (degree at most two) maps over \(\A\), with \(S_i\) semilinear integer sets or integer points in rational polyhedra. Let \(E_j\subset\R^m\) be finitely many supplied algebraic semialgebraic sets. Put
\[
 K=\cone\left(\bigcup_i\Phi_i(S_i)\,\cup\,\bigcup_j E_j\right),\qquad L=\cl K.
\]
There is an effective enumeration of closed semialgebraic cones contained in \(L\) whose union equals \(L\). Membership of an algebraic point in \(L\) is decidable. Membership in \(K\), and feasibility under arbitrary convex algebraic semialgebraic target constraints, are also decidable with finite algebraic representations on YES.
\end{theorem}

\begin{theorem}[Exact convex optimization of actual moment laws]\label{opt}
Let \(y\) be the quadratic moment vector of a finite probability law on such integer supports (or any specified algebraic quadratic features including mass). Let \(C\subset\{y:y_{\rm mass}=1\}\) be convex algebraic semialgebraic, and \(f:C\to\R\) finite-valued convex algebraic semialgebraic. There is a terminating exact algorithm to decide infeasibility, decide whether the infimum of \(f(y)\) over actual feasible moment laws is \(-\infty\), and otherwise compute that infimum as a real algebraic number, decide its attainment and return a finite actual law with algebraic weights if attained. No closedness, boundedness, or trace bound on \(C\) is required. Concave maximization follows by negation.
\end{theorem}

\begin{theorem}[Sharp objective-degree boundary]\label{boundary}
There exist a fixed dimension \(d\), a fixed quadratic polynomial \(F\) with integer coefficients in the first and second moment coordinates of probability laws on \(\N^d\), and a family of closed rational affine moment constraints indexed by \(N\in\N\), with only one varying integer coefficient, such that:
\begin{enumerate}
\item For every \(N\), the feasible actual moment set is nonempty, has second-moment trace exactly one, and \(F\ge0\) on it.
\item The infimum is always zero, with the same explicit rational optimizer in the closure for every \(N\).
\item The set of indices for which the infimum is attained by an actual law is recursively enumerable complete. When attained, it is attained by a law on at most two atoms with rational weights.
\end{enumerate}
Consequently exact attainment is undecidable at polynomial objective degree two, whereas all degree-at-most-one objectives are covered by Theorem~\ref{opt}, even without a trace bound.
\end{theorem}

\begin{theorem}[Exact value hardness with one fixed quadratic objective]\label{values}
There exist one fixed dimension, one fixed full nonnegative integer orthant, one fixed rational quadratic objective \(f(M)\) in the raw second moments, a fixed rational \(c>0\), and affine moment constraints depending on one integer input \(N\), with the following properties.
\begin{enumerate}
\item Without a trace constraint, the minimum is either \(-c\) or \(0\), always attained by a deterministic law. Distinguishing the two values is recursively enumerable complete (for the negative case), and uniform additive approximation with error less than \(c/2\) is impossible. Equivalently an affine rescaling gives known values \(0\) and \(1\).
\item With the single additional constraint \(\operatorname{tr}M=1\), the same quadratic is strictly concave on the trace-one affine space of second moments. Every optimal value is rational and attained by a rational law with at most two atoms; uniform additive approximations, including actual rational near-optimal laws, are computable. Nevertheless exact value comparison with zero, exact optimization and fixed relative accuracy (relative to the absolute optimum) are undecidable. With one optional strict linear marker constraint, attainment is also undecidable.
\end{enumerate}
\end{theorem}

\begin{theorem}[All quasiconvex semialgebraic objectives]\label{quasi}
The full exact optimization algorithm of Theorem~\ref{opt}, including its rational-weight and rational-output variants under their stated hypotheses, extends to every finite-valued algebraic semialgebraic objective that is quasiconvex on the supplied convex semialgebraic target domain. Quasiconvexity itself is decidable. No continuity, trace bound or closedness of the domain is required.
\end{theorem}

Theorem~\ref{main} gives exact closure membership even after arbitrary quadratic projection; it does not assert a finite semialgebraic description of the whole closure. The familiar univariate integer lower second moment is \((2j+1)\mu-j(j+1)\) on \(j\le\mu\le j+1\), \(j\in\N\), by \(\mathbb E[(X-j)(X-j-1)]\ge0\) and the adjacent-integer mixture. Its infinite piecewise-linear boundary is not semialgebraic. The point is to recognize exact membership and extrema without a finite global description. Further, the closed projected cone can contain limits whose physical moments diverge. An a priori trace cap cannot resolve that issue in general.

For example, take integer pairs \(n,m\ge1\), only the mass constraint,
and objective \(\mathbb E[(n-\sqrt2m)^2]\). Its infimum is zero by
rational approximation to \(\sqrt2\), but no atom has zero cost.
Any approximating sequence has divergent physical second-moment trace:
with uniformly bounded trace, Markov's inequality would give at least
half the probability on a fixed finite integer box, where the minimum
cost is strictly positive. Thus adding a fixed trace bound can change
the exact answer even in two count variables.

\section{The sharp degree boundary}
\paragraph{A fixed arithmetic system.}
Fix a recursively enumerable complete set of nonnegative integers. The Davis--Putnam--Robinson--Matiyasevich theorem gives one fixed integer polynomial \(P(a,x)\) whose solvability \(P(N,x)=0\) in nonnegative integers \(x\) defines this set \cite{dprm,jones}. Express \(P\) as a difference of two polynomials with nonnegative integer coefficients. Evaluate them by a finite addition and multiplication circuit with nonnegative integer constants, introducing an auxiliary variable for each gate and imposing its defining equation and equality of the two final values. This produces a fixed finite system
\[
 Q_1(a,x,z)=\cdots=Q_J(a,x,z)=0
\]
of polynomials of degree at most two, equivalent to solvability of \(P\) for any fixed \(a\). The circuit and the number of variables are fixed once and for all.

\subsection{Known-zero attainment}
\begin{proof}[Proof of Theorem~\ref{boundary}]

Write \(v=(v_1,\ldots,v_k)=(a,x,z)\) for all arithmetic coordinates. The fixed atom space is the entire orthant \(\N^{k+2}\), with coordinates \((b,v,s)\), where \(b\) is a marker and \(s\) an extra dummy count. For the mean \(\mu\) and raw second moment \(M\), require
\[
 \operatorname{tr}M=1,\qquad M_{bb}=\mu_b,\qquad
 M_{bi}=\mu_i\;(i\ne b),\qquad \mu_a=N\mu_b .
\]
Only the coefficient \(N\) varies. Nonnegative integer \(b\) satisfies \(b(b-1)\ge0\), so its zero expectation forces \(b\in\{0,1\}\) at every positive-weight atom. Then \((1-b)X_i\ge0\) for each coordinate \(i\ne b\), and its zero expectation forces every other coordinate to vanish at \(b=0\). Thus the effective atom support is \(\{0\}\cup(\{1\}\times\N^{k+1})\). Conversely every such atom satisfies the marker equalities. Trace one forces \(w=\mu_b=\Pr(b=1)>0\).

On conditioning by \(b=1\), define the variance polynomials
\[
 D_i=\mu_b M_{ii}-\mu_i^2
     =w^2\operatorname{Var}(v_i\mid b=1)\ge0
     \qquad(1\le i\le k).
\]
Write each \(Q_j(v)=c_j+\sum_i l_{ji}v_i+
\sum_{i,h}A_{jih}v_iv_h\) with integral coefficients, and its linear moment functional
\[
 L_j=c_j\mu_b+\sum_i l_{ji}\mu_i+
                  \sum_{i,h}A_{jih}M_{ih}
     =w\mathbb E[Q_j(v)\mid b=1].
\]
The fixed objective is the degree-two polynomial
\[
 \boxed{F(\mu,M)=\sum_{i=1}^k D_i+\sum_{j=1}^J L_j^2.}
\]
It is nonnegative on all feasible moment tuples. Equality is equivalent to all conditional arithmetic coordinates being deterministic, hence a common nonnegative integer vector \(v\), and all \(Q_j(v)=0\). The input equality gives \(a=N\) since \(w>0\). Thus zero can be attained only if \(P(N,x)=0\) has an integer solution.

Conversely, for any fixed arithmetic vector \(v\) with \(a=N\), and any integer dummy \(s\ge0\), put weight
\[
 w_s=\frac{1}{1+\|v\|^2+s^2}
\]
on the atom \((1,v,s)\) and the remaining weight on zero. This is feasible, rational, and exactly satisfies \(F=w_s^2\sum_j Q_j(v)^2\). A solution of the circuit therefore attains zero. In every case, even without a solution, let \(s\to\infty\) with \(v\) fixed; this proves the infimum is zero and gives the common rational closure optimizer
\[
 (\mu,M)=(0,e_s e_s^T),
\]
where \(e_s\) is the coordinate vector of the dummy. That tuple cannot be the actual moment vector of a law on the orthant: mean zero forces every coordinate to be zero almost surely, contrary to trace one. The attainment set is exactly the fixed recursively enumerable complete set. This proves all assertions, with no condition on the unknown actual optimum value. The same argument works for arbitrary finite-second-moment laws, since the marker and variance deductions use only nonnegative integrands.
\end{proof}

\begin{corollary}[No computable exact witness bound]
There is no computable function of \(N\) that bounds the arithmetic coordinates of some attaining law on every YES instance, nor even the bit length of some rational attaining moment tuple on every YES instance.
\end{corollary}
\begin{proof}
A proposed computable coordinate bound would allow finite enumeration of all circuit solutions with \(a=N\), deciding the recursively enumerable complete set. The arithmetic coordinates of every optimal law equal the ratios \(\mu_i/\mu_b\), so a rational moment bit-length bound would supply a coordinate bound. Trace one also implies \(\mu_b(1+\|v\|^2)\le1\), hence there is no computable strictly positive rational lower bound on \(\mu_b\) for some attaining law on every YES instance.
\end{proof}

This lower bound concerns only attainment, not approximating the value (which is known). It is not a result about arbitrary nonnegative quadratic forms on Euclidean space: nonnegativity of the variance terms is required only on actual feasible moment tuples. The degree-four variant \(\sum_iD_i^2+\sum_jL_j^2\) is globally a sum of squares and has the same zero-attainment property.

\subsection{Exact value hardness, with and without a trace bound}
\begin{proof}[Proof of Theorem~\ref{values}]
Use the same fixed quadratic arithmetic system above, with parameter \(a\) and remaining coordinates denoted \(z\). Let the atom coordinates now be \(x=(b,a,z,d)\) on a fixed \(\N^n\), with marker \(b\) and dummy \(d\). Homogenize the equations to degree two:
\[
 q_j(x)=b^2Q_j(a/b,z/b)=x^T A_jx,
\]
where the expression at \(b=0\) is its polynomial extension, and \(A_j\) is a fixed rational symmetric matrix. Unlike the preceding construction, the dummy need not vanish on inactive atoms. Impose the affine moment equalities
\[
 \begin{gathered}
 M_{bb}=\mu_b,\qquad M_{bi}=\mu_i\quad(i=a,z),\\
 M_{aa}-2NM_{ab}+N^2M_{bb}=0 .
 \end{gathered}
\]
The last is the expectation of \((a-Nb)^2\), and the preceding are as in the marker proof. Hence each active atom is \((1,N,z,d)\), while each inactive atom is \((0,0,0,d)\). Conversely every such atom satisfies the equalities. The full orthant and the polynomial objective below are fixed; the sole input parameter is \(N\) in the displayed linear moment equation.

Write \(D=n(n+1)/2+1\), \(c=1/(2D)\), and \(K=1+\sum_j\|A_j\|_F^2\). Use the fixed rational quadratic
\begin{equation}\tag{V}\label{fixedq}
 f(M)=\sum_j\langle A_j,M\rangle^2+
     K[(\operatorname{tr}M)^2-\|M\|_F^2]-c M_{bb}^2 .
\end{equation}
For real vectors \(x,y\), put
\[
 W(x,y)=\|x\|^2\|y\|^2-(x^Ty)^2\ge0,\qquad
 J(x,y)=\sum_jq_j(x)q_j(y)+K W(x,y).
\]
The pair kernel \(J\) is nonnegative pointwise. Indeed, if \(x,y\ne0\), normalize them to unit vectors \(u,v\). For any \(A=A_j\) with \(s=u^TAu\) and \(t=v^TAv\), a negative product satisfies
\[
 -st\le(s-t)^2/4
 \le\|A\|_F^2\|uu^T-vv^T\|_F^2/4
 =\tfrac12\|A\|_F^2[1-(u^Tv)^2].
\]
Multiply by the squared vector norms; nonnegative products obey the same lower bound trivially. Summation proves the assertion, including zero vectors. With independent copies \(X,Y\) of the law, and \(w=\mu_b=M_{bb}\), we have
\[
                 f(M)=\mathbb E J(X,Y)-c w^2 .
\]

\paragraph{Trace-free exact binary values.}
Always \(f(M)\ge-cw^2\ge-c\). If \(P(N,x)=0\) is solvable, a deterministic active solution with dummy zero gives \(f=-c\). If no solution exists and \(w>0\), condition on the active law. Its second moment is a convex combination of at most \(D\) active atom matrices by Carath\'eodory. This preserves the expected pair kernel, which is quadratic in that second moment; all the atomwise constraints are retained. For every such atom \(x_i\), the integer vector of equation values is nonzero, so \(J(x_i,x_i)=\sum_jq_j(x_i)^2\ge1\). If \(p_i\) are the conditional weights, pointwise nonnegativity on distinct pairs gives
\[
              \mathbb E[J\mid\text{both active}]
                  \ge\sum_i p_i^2\ge 1/D=2c.
\]
Consequently \(f(M)\ge c w^2\ge0\); when \(w=0\), nonnegativity follows directly. The all-zero deterministic law achieves zero. Thus the two prices are exactly \(-c\) and \(0\), both attained, and approximating with error less than \(c/2\) decides the fixed recursively enumerable complete set. The optional affine transformation \(1+f/c\) makes the prices \(0\) and \(1\).

\paragraph{Trace-one exact rational values.}
Now additionally impose \(\operatorname{tr}M=1\), leaving every other constraint and the objective unchanged. For a symmetric increment \(H\) of trace zero, the quadratic coefficient of~\eqref{fixedq} satisfies
\[
 \sum_j\langle A_j,H\rangle^2-K\|H\|_F^2-cH_{bb}^2
 \le-\|H\|_F^2,
\]
so \(f\) is strictly concave on the trace-one affine space. Write \(M=\sum_i p_i x_i x_i^T\), discard zero atoms, and put \(\tau_i=p_i\|x_i\|^2\) and \(Z_i=x_ix_i^T/\|x_i\|^2\). The weights \(\tau_i\) sum to one. Each \(Z_i\) is itself a trace-one actual moment matrix: place weight \(\|x_i\|^{-2}\le1\) on the nonzero integer atom and the rest on zero. All atomwise constraints remain valid. Concavity gives \(f(M)\ge\sum_i\tau_i f(Z_i)\). A normalized inactive atom has value zero. For an active atom its value is
\[
 f(Z_i)=\frac{\sum_jQ_j(N,z)^2-c}
                  {(1+N^2+\|z\|^2+d^2)^2},
\]
because its Gram-minor penalty vanishes. The numerator is negative exactly at an arithmetic solution, since \(c<1\). If there is a solution, let \(S_N\) be the least integer \(1+N^2+\|z\|^2\) among all solutions. Setting \(d=0\) at a minimizing solution gives the optimum. Otherwise a pure dummy with \(d=1\) attains zero. Hence the exact value is
\[
 v_N=\begin{cases}
      -c/S_N^2,&\text{if the arithmetic system has a solution},\\
      0,&\text{otherwise}.
      \end{cases}
\]
In every case the optimum is rational and attained by a rational two-atom law (or a Dirac law). For any requested additive precision \(\delta>0\), choose an integer \(T\) with \(c/T^2<\delta\). Enumerate the finitely many \(z\) satisfying \(1+N^2+\|z\|^2\le T\). If any solves the system, return a least-norm solution from this list and its normalized two-atom law; this is exactly optimal. Otherwise return the pure dummy law of value zero. Any unsearched solution gives optimal magnitude less than \(\delta\), proving uniform approximation of the value and an actual near-optimal law. In contrast, deciding whether \(v_N<0\) is undecidable, as is returning an exact optimal law with explicit rational or algebraic moments. Even a fixed relative tolerance \(0<\epsilon<1\) for the signed objective is impossible, whether for value error \(\epsilon|v_N|\) or for an explicit actual law of objective at most \(v_N+\epsilon|v_N|\): a negative optimal value forces a negative output, while zero forces zero.

Finally one may require the strict linear inequality \(\mu_b>0\). On NO every actual law then has strictly positive value by the same normalized-atom concavity argument. Mixing a vanishing positive proportion of any normalized active law with the pure dummy keeps trace one and all equalities while approaching zero. YES retains its optimal active law. Thus this open variant has the identical rational infimum formula, but attainment is undecidable. Both closed and open cases use the same fixed objective. This proves Theorem~\ref{values}.
\end{proof}

\section{Universal noncomputable optimal values}
A real number is \emph{right-c.e.} if it is the infimum of a nonempty computably enumerable set of rational numbers. Such numbers need not be computable, even if confined to $[0,1]$.

\begin{theorem}[Universal values with a fixed ordinary quadratic objective]\label{rightce}
There exist a fixed integer orthant, a fixed rational quadratic polynomial in the raw first and second moments, and closed rational affine moment constraints depending on a single integer right-hand side $e$, such that the resulting finite infima range over every right-c.e. real in $[0,1]$. All instances are feasible. Some individual infima are noncomputable and transcendental; even an algorithm giving arbitrary additive precision for every instance is impossible. The physical second-moment trace is not bounded in this theorem.
\end{theorem}

\begin{proof}
Fix a universal computably enumerable predicate $R(e,n,d)$ for enumerating rational subsets of $[0,1]$, represented by $d\ge1$ and $0\le n\le d$, and include $(n,d)=(1,1)$ for every $e$. Put
\[
 \alpha_e=\inf\{n/d:R(e,n,d)\}.
\]
The family contains every right-c.e. real in $[0,1]$. By DPRM and the fixed quadratic circuit reduction used above, there is one fixed system $Q_j(v)=0$ with nonnegative integer coordinates $v=(a,n,d,z)$, including any necessary auxiliary and slack variables, such that solutions with $a=e$ correspond precisely to $R(e,n,d)$. The system enforces $d\ge1$ and $0\le n\le d$ at its integer solutions. Write $k=\dim v$.

Use the full orthant for $(v,R_0,T)$, where $R_0$ is an extra integer coordinate and $T$ a Bernoulli selector. With $\mu,M$ the actual first and second moments, impose only
\[
 \mu_a=e,\qquad \mu_{R_0}=1+\sum_i M_{ii},\qquad
 M_{TT}=\mu_T,\qquad M_{dT}=\mu_n .
\]
Here the sum is over arithmetic coordinates $v$; the third equation forces $T\in\{0,1\}$ almost surely. The constraints are feasible, for example by taking $a=e,n=0,d=1,T=0$, all other arithmetic coordinates zero, and the indicated constant anchor $R_0$. Define the fixed quadratic penalty
\[
 H=\operatorname{Var}(R_0)
   +\sum_i(M_{R_0R_0}M_{ii}-M_{R_0i}^2)
   +\sum_j(\mathbb E Q_j(v))^2.
\]
All terms are nonnegative on actual laws. Put $S=\sum_i M_{ii}$ and $V=\sum_i\operatorname{Var}(v_i)$. Regress $v_i$ on $R_0$ with coefficient $c_i=M_{R_0i}/M_{R_0R_0}$. Then
\[
 \mathbb E(v_i-c_iR_0)^2
 =\frac{M_{R_0R_0}M_{ii}-M_{R_0i}^2}{M_{R_0R_0}},
 \qquad c_i^2\le\frac{M_{ii}}{M_{R_0R_0}} .
\]
Centering and using $\operatorname{Var}(A+B)\le2\operatorname{Var}(A)+2\operatorname{Var}(B)$ gives
\[
 (1+S)V\le 2kH,\qquad
 (1+\|\mu_v\|)\sqrt V\le2\sqrt{kH},
\]
since $M_{R_0R_0}\ge(1+S)^2$. Let $q$ be the nearest nonnegative integer vector to $\mu_v$, coordinatewise. Then $q_a=e$ and $\|q-\mu_v\|^2\le V$. For each fixed quadratic $Q_j$, expansion at the mean and the covariance trace bound give
\[
 |Q_j(q)-\mathbb E Q_j(v)|
 \le K_j\bigl[(1+\|\mu_v\|)\sqrt V+V\bigr]
\]
for a fixed rational constant $K_j$. For example if $Q_j(v)=v^TA_jv+l_j^Tv+c_j$, use $K_j=2\|A_j\|_F+\|l_j\|+1$ or a rational upper bound. Since $|\mathbb E Q_j(v)|\le\sqrt H$, there is a fixed integer $C_0>0$ such that $H<1/C_0$ implies $|Q_j(q)|<1$ for every $j$. Integrality forces all $Q_j(q)=0$; in particular $q_d\ge1$ and $q_n/q_d\ge\alpha_e$.

For an integer-valued variable $Z$ and a nearest integer $q_Z$ to its mean, the pointwise inequality $|Z-q_Z|\le(Z-q_Z)^2$ gives
\[
 \mathbb E|Z-q_Z|\le\operatorname{Var}(Z)+(\mathbb EZ-q_Z)^2
 \le2\operatorname{Var}(Z).
\]
Using $\mathbb E[dT]=\mathbb E n$ and $0\le T\le1$, we obtain
\[
 q_n-q_d\mu_T
  =(q_n-\mathbb En)+\mathbb E[(d-q_d)T]\le2V\le4kH.
\]
Choose a fixed integer $C>\max(C_0,4k)$ and minimize the ordinary quadratic $\mu_T+CH$. For $H\ge1/C_0$ its value is greater than $1$; otherwise it is at least $\alpha_e+(C-4k)H$. Every arithmetic solution $v$ at $a=e$ lifts by taking $v,R_0=1+\|v\|^2$ deterministic and $T$ Bernoulli of parameter $n/d$. This is a rational two-atom law with $H=0$ and value $n/d$. Thus the infimum is exactly $\alpha_e$, attained precisely when the enumerated set contains its infimum: equality forces $H=0$, hence deterministic arithmetic and a valid witness by the variance and integral equations.

For instance if $A\subset\mathbb N$ is noncomputable and computably enumerable, $1-\sum_{j\in A}2\,4^{-j-1}$ is right-c.e. and noncomputable (the base-four digits are recoverable from sufficiently accurate values using their gaps). Algebraic reals are computable, so this value is transcendental. The stated impossibility follows.
\end{proof}

\begin{theorem}[Universal values at bounded physical trace]\label{rightcebounded}
Every right-c.e. real in $[0,1]$ also occurs in each of the following fixed-format integer-moment families with rational data:
\begin{enumerate}
\item a linear objective and a closed semialgebraic target defined by moment equations of degree at most two, with physical second-moment trace at most two;
\item a fixed bounded semialgebraic objective, continuous on the actual feasible set, and a closed affine target with physical second-moment trace one.
\end{enumerate}
The first target is not required convex; the second objective is not required convex or continuously extendible to the closure.
\end{theorem}

\begin{proof}
Use the same universal arithmetic system, now with arithmetic vector $X=(b,a,n,d,z,r,s)$, marker $b$ and additional integer slacks. Homogenize the arithmetic quadratics as $q_j(X)=b^2Q_j(a/b,n/b,d/b,z/b)=X^TA_jX$. Let $\mu,M$ refer to this vector only, and $w=\mu_b$. Impose the closed affine moment equations
\[
 \begin{gathered}
 M_{bb}=\mu_b,\quad M_{bi}=\mu_i\ (i\ne b),\quad
 \mathbb E(a-eb)^2=0,\
 \mathbb E(d-b-r)^2=0,\quad \mathbb E(d-n-s)^2=0,\quad\operatorname{tr}M=1 .
 \end{gathered}
\]
Thus active atoms have $b=1,a=e,d\ge1,0\le n\le d$, while inactive arithmetic coordinates vanish. For every actual law $w>0$: otherwise all arithmetic coordinates vanish, violating trace one. The conditional active moment matrix is $M/w$. Every active integer tuple can be realized conditionally by one atom, placing weight $1/\|X\|^2$ at it and the balance at zero.

For the first model add a Bernoulli integer coordinate $T$ outside this arithmetic block, enforce $\mathbb E T(T-1)=0$, and add the quadratic moment equalities
\[
 \sum_{i\ne b}(wM_{ii}-\mu_i^2)+
       \sum_j\langle A_j,M\rangle^2=0,\qquad
 (\mathbb E T)\mu_d=\mu_n.
\]
All terms in the first equality are nonnegative, and its vanishing makes conditional arithmetic deterministic with $Q_j=0$. The second then forces $\mathbb E T=n/d$. Conversely every valid tuple lifts by independently taking $T$ Bernoulli $n/d$; the full law has trace at most $1+\mathbb E T\le2$. Thus minimizing the linear objective $\mathbb E T$ yields exactly $\alpha_e$.

For the second model use only the common affine equations, no $T$. Put $D=\dim(X)(\dim(X)+1)/2+1$, $K=1+\sum_j\|A_j\|_F^2$, and
\[
 F_0(M)=\sum_j\langle A_j,M\rangle^2+
                K[(\operatorname{tr}M)^2-\|M\|_F^2].
\]
Use the nonnegative pair kernel proof following~\eqref{fixedq}. Compress the conditional active matrix $M_c=M/w$ to at most $D$ actual active atoms by Carath\'eodory; first moments are preserved as the marker is one. If the total conditional weight on invalid arithmetic atoms is $p$, diagonal pair contributions from these atoms are at least one and all pairs are nonnegative. Hence $F_0(M_c)\ge p^2/D$. The Gram-minor identity $W(X,Y)=\sum_{i<j}(X_iY_j-X_jY_i)^2$ also gives $F_0(M_c)\ge2K\operatorname{Var}_c(d)$, using the marker coordinate and independent conditional copies. Good atoms have $n/d\ge\alpha_e$, so
\[
 \alpha_e-\frac{\mathbb E_c n}{\mathbb E_c d}
 \le\frac{\mathbb E_c[d\,1_{\rm bad}]}{\mathbb E_c d}
 \le p+\sqrt{\operatorname{Var}_c(d)}
 \le\left(\sqrt D+\frac1{\sqrt{2K}}\right)\sqrt{F_0(M_c)}.
\]
The middle inequality uses $\mathbb E_c d\ge1$ and covariance Cauchy. Consequently the fixed objective
\[
 G(\mu,M)=\min\left\{1,\,
 \frac{\mu_n}{\mu_d}+(D+1)\frac{\sqrt{\max(0,F_0(M))}}{w}
 \right\}
\]
is at least $\alpha_e$ on every actual feasible law. It is bounded in $[0,1]$ and continuous there, since $\mu_d\ge w>0$. Each valid active tuple realized as a conditional Dirac has $F_0(M_c)=0$ and value exactly $n/d$. Its infimum is therefore $\alpha_e$. The constraints are closed affine, but actual feasible moments may escape to closure points with $w=0$. No continuous extension of this objective to those points is required or asserted. In particular these examples do not contradict a bounded-trace approximation theorem for an ambient continuous objective on a convex target.
\end{proof}

\begin{theorem}[Exact value classes and the arithmetical hierarchy]\label{hierarchy}
Every finite infimum of a nonempty effective actual integer-moment program with computably enumerable integer support, effectively algebraic atom features, and algebraic semialgebraic target and objective is right-c.e. Conversely every right-c.e. real occurs already by rational rescaling and translation of Theorem~\ref{rightce}. On that fixed quadratic family, strict upper comparison with a fixed rational threshold is $\Sigma^0_1$-complete, equality with zero and equality between two optimal values are $\Pi^0_2$-complete, and strict lower comparison and actual attainment are $\Sigma^0_2$-complete (under computable many-one reductions).
\end{theorem}
\begin{proof}
Enumerate finite lists of actual supported integer atoms. On any fixed list, the moment outputs are affine algebraic functions of the weight variables, and feasibility together with objective strictly below a rational $q$ is decided by real QE. Dovetailing lists and rational $q$ enumerates exactly the open upper cut of the finite infimum. This proves the right-c.e. assertion, with no ambient continuity or closedness needed. The converse follows from Theorem~\ref{rightce}, since any finite right-c.e. real lies in some rational bounded interval and right-c.e. reals are preserved by positive rational affine rescaling.

In the fixed family a strict comparison $\alpha_e<q$ means some listed rational is below $q$. At $q=1/2$, enumerating $1$ always and $0$ just if a designated machine halts proves $\Sigma^0_1$-completeness. The test $\alpha_e=0$ means for every positive integer $j$ there is a stage listing a rational less than $2^{-j}$; this is $\Pi^0_2$. Reduce the classical $\Pi^0_2$-complete totality problem~\cite{rogers}: enumerate $1$ and $2^{-j}$ whenever the first $j$ inputs to the designated partial function have all halted. Its infimum is zero exactly for total functions. Strict lower comparison $\alpha_e>q$ is $\Sigma^0_2$, since it means there is a rational $r>q$ with no listed value less than $r$. Strict comparison $\alpha_e<\alpha_f$ is likewise $\Sigma^0_2$ by inserting a rational strictly between them. More generally $\alpha_e\le\alpha_f$ iff for every rational $q$ and stage witnessing a listed $f$-value less than $q$, there is a stage listing an $e$-value less than $q$. This is $\Pi^0_2$, as is equality by conjunction of both inequalities; comparison with the fixed zero value gives hardness.

Attainment in the family is precisely the existence of a listed rational with no smaller listed rational, a $\Sigma^0_2$ condition by existential stage and universal stage quantification. Reduce the classical $\Sigma^0_2$-complete finiteness problem~\cite{rogers} for c.e. sets: enumerate $1$ and $2^{-|W_s|}$ at each finite enumeration stage $s$. If the c.e. set is finite its last positive value is listed; if infinite the infimum is zero and never listed. This proves completeness. The same finiteness reduction has positive infimum exactly when the set is finite, giving strict lower comparison hardness already at zero and strict two-value comparison hardness against a fixed zero value. The $\Sigma^0_2$ upper bound on actual attainment also holds in the general effective algebraic semialgebraic model above: if attained, some finite support list realizes the global minimum on its semialgebraic weight fiber. That fiber's attained minimum and some minimizing weights are algebraic by QE. One may existentially enumerate an algebraic actual feasible witness, then require that no finite support/weight test finds a strictly smaller value (QE gives a decidable test for each list). This is an existential-universal assertion over effective integers. No higher-level hierarchy claim is made.
\end{proof}

\section{One fixed feasible set and noncomputable phase transitions}
The universal value theorem above varies an affine moment constraint. In fact that variation is unnecessary: a single linear tilt of one fixed quadratic objective already gives an exact landscape of noncomputable phases.

\begin{theorem}[Fixed-domain universal value landscape]\label{fixedphase}
There is a single fixed full integer orthant and a single fixed closed affine actual moment target, on which a fixed rational quadratic objective tilted by just one linear coefficient has, up to a known scalar offset, the exact value function
\[
             V(t)=\min_{a\in\N}\{\alpha_a+P(t-a)^2\},\qquad t\ge0,
\]
where \(P>4\) is a fixed rational integer and the fixed sequence \(\alpha_a\in[0,1]\) contains every right-c.e. real in that interval. Consecutive indices cross at the unique phase transition
\[
                t_a=a+\tfrac12+(\alpha_{a+1}-\alpha_a)/(2P).
\]
Noncomputable values persist on open intervals of fixed width, and some transition locations are noncomputable. Actual attainment occurs exactly when at least one minimizing index has its infimum listed in the corresponding enumeration.
\end{theorem}
\begin{proof}
Use the universal rational enumeration and the fixed quadratic gate system of Theorem~\ref{rightce}, but choose it so that even indices enumerate all programs and odd indices have infimum zero with zero listed. Retain the affine anchor, Bernoulli selector and moment equality \(\mathbb E(dT)=\mathbb En\) from that proof, and delete the input equality \(\mu_a=e\). All feasible constraints are now fixed. Keep its nonnegative fixed quadratic penalty
\[
 H=\operatorname{Var}(R_0)+\sum_i(M_{R_0R_0}M_{ii}-M_{R_0i}^2)
                           +\sum_j(\mathbb E Q_j(v))^2 .
\]
The regression and rounding inequalities proved there do not require a fixed input. With \(V_0=\sum_i\operatorname{Var}(v_i)\), one has \(V_0\le2kH\), and for \(H<1/C_0\) the coordinatewise nearest integer vector \(q\) to \(\mu_v\) is a valid arithmetic witness at index \(q_a\), with \(\mu_T\ge\alpha_{q_a}-4kH\) and \(\mathbb E|v_i-q_i|\le2\operatorname{Var}(v_i)\).

Fix \(P>4\) and a sufficiently large fixed integer \(C\), and minimize
\[
          F_t=\mu_T+CH+P\mathbb E(a-t)^2
              =F_{\rm base}-2Pt\mu_a+Pt^2 ,
 \qquad F_{\rm base}=\mu_T+CH+PM_{aa}.
\]
This varies only one linear coefficient and the explicit scalar \(Pt^2\). Every listed fraction at any index \(a\) supplies a feasible law with \(H=0\), giving the upper bound by the proposed envelope \(E(t)\). A nearest nonnegative integer to \(t\) shows \(E(t)\le B=1+P/4\). For a feasible law of value at most \(B\), choose \(C>BC_0\); then \(q\) is valid and
\[
 |q_a-t|\le\tfrac12+\sqrt{B/P}<2 .
\]
Expanding the square at \(q_a\) and using the integer deviation bound gives
\[
 \mathbb E(a-t)^2\ge(q_a-t)^2-4|q_a-t|\operatorname{Var}(a)
                       \ge(q_a-t)^2-16kH .
\]
Hence \(F_t\ge\alpha_{q_a}+P(q_a-t)^2+
(C-4k-16kP)H\). Choose \(C>4k+16kP\) as well, so this is at least \(E(t)\), strictly so if \(H>0\). Any feasible value greater than \(B\) is already noncompetitive. This proves the claimed exact global envelope. Equality forces \(H=0\), hence deterministic arithmetic, a valid listed fraction and a minimizing index; the converse uses its rational Bernoulli-selector law.

On \([a,a+1]\), any index other than \(a,a+1\) has squared distance exceeding the nearer of these by at least one, so its offset in \([0,1]\) cannot compete. Solving equality gives the displayed crossing, strictly inside the interval. In particular index \(a\) is uniquely minimizing on \(|t-a|\le1/4\) within the parameter range. Thus \(V(t)=\alpha_a+P(t-a)^2\) there. The envelope is continuous and locally Lipschitz, with \(V(t)-Pt^2\) concave and a derivative jump of \(-2P\) at each crossing. A noncomputable even-index constant makes its crossing with the next odd zero constant noncomputable. All these statements are on one fixed feasible set with no trace bound; no arbitrary landscape-shape universality is required.
\end{proof}

\section{Undecidable topology with a supplied exact optimizer}
\begin{theorem}[Known optimum and full optimizer topology]\label{knowntopology}
There exist a fixed integer orthant and fixed rational quadratic objective, and closed rational affine moment constraints of trace one indexed by one integer $N$, such that the exact optimal value is always zero and a rational actual optimizing law is supplied effectively. Nevertheless deciding uniqueness, finiteness, compactness, ambient Euclidean closedness, or connectedness of the entire actual optimizer set is co-r.e.-complete on this family. Every actual optimizer set is countable and discrete.
\end{theorem}
\begin{proof}
Use a fixed DPRM polynomial $P(a,x)=P_+(a,x)-P_-(a,x)$ for a recursively enumerable complete set, with nonnegative coefficients in $P_\pm$. The addition and multiplication circuit equations uniquely determine their gate coordinates $g$ from $(a,x)$; denote final output coordinates by $z_+,z_-$. Add integer selector $u$ and free count $t$, and equations
\[
 u(u-1)=0,\quad (1-u)x_i=0\ (\text{all }i),\quad
 (1-u)t=0,\quad u(z_+-z_-)=0.
\]
Together with the gate equations these are one fixed quadratic system $Q_j(v)=0$, where $v=(a,x,g,u,t)$. At $a=N$, its selector-zero solution is unique and computable: $x=t=0$ and all gates determined. Selector one can occur exactly when $P(N,x)=0$ is solvable; if it occurs, $t$ is arbitrary with every other coordinate held fixed for a given witness.

Apply the marker construction to the full orthant $(b,v)$ and impose
\[
 \operatorname{tr} M=1,\quad M_{bb}=\mu_b,\quad
 M_{bi}=\mu_i\ (i\ne b),\quad \mu_a=N\mu_b .
\]
The marker is zero or one, inactive coordinates vanish, and $w=\mu_b>0$. Let $L_j=w\mathbb E[Q_j(v)\mid b=1]$, a fixed linear moment functional, and minimize
\[
             F=\sum_{i\ne b}(wM_{ii}-\mu_i^2)+\sum_j L_j^2 .
\]
All terms are nonnegative. Their joint vanishing is equivalent to a deterministic conditional integer vector $v$ solving the system at $a=N$. Trace one fixes its active probability $w=(1+\|v\|^2)^{-1}$. Conversely each solution lifts with this weight at $(1,v)$ and its balance at zero. In particular the selector-zero solution supplies an actual rational exact optimizer for every $N$, and the exact optimal value is always zero.

Every actual optimizer has the above form, uniquely identifying $v$ through the integer ratios $v_i=\mu_i/w$. If a sequence of actual optimizers converges to another actual optimizer, its $w$ converges to a positive number and these integer ratios are eventually constant; the sequence is eventually that optimizer. Hence the actual optimizer set is discrete and countable, with singleton connected components. In the case with no arithmetic solution the optimizer set is a singleton. Otherwise any fixed selector-one witness gives distinct optimizers with $t\to\infty$, whose moment tuples converge to $(\mu,M)=(0,e_t e_t^T)$. This limit is not actual: nonnegative coordinates with zero mean vanish almost surely, contrary to trace one. Thus the optimizer set is then infinite, disconnected, nonclosed in the ambient Euclidean moment space, and noncompact (though bounded by trace one). It remains closed relative to its own actual feasible domain. These alternatives coincide with nonmembership or membership in the fixed recursively enumerable complete set, proving the five co-r.e.-completeness claims on the stated family. This concerns the entire actual optimizer set, not the closure and not an unknown numerical optimum.
\end{proof}

\section{Hard contraction of one supplied optimizer loop}
The discrete components above need not be the source of topological hardness. A specified rational optimizer loop can itself have undecidable nullhomotopy.

\begin{theorem}[Supplied-loop contraction]\label{looptop}
There is a fixed full integer orthant, fixed rational quadratic moment objective, closed affine moment constraints of trace one with one integer input, and a fixed rational polygonal loop of exact optimizers at known value zero, such that deciding its nullhomotopy in the actual optimizer set is r.e.-complete on the family. There is also an unbounded-trace variant with the same supplied loop in which this decision is r.e.-complete even in the actual sublevel at the fixed positive tolerance \(1/64\); shifting the objective by one makes this a relative tolerance at known positive price one.
\end{theorem}
\begin{proof}
Use the fixed arithmetic system \(Q_j(v)=0\) with parameter \(a=N\) (without the baseline selector) from Theorem~\ref{boundary}. An integer solution exists exactly for the r.e.-complete input set. Add marker \(b\) and four nonnegative integer flag coordinates \(T_i\), with \(J=\sum_iT_i\). On the full integer orthant impose the affine moment equations
\[
 \begin{gathered}
 \mathbb E b(b-1)=0,\quad
 \mathbb E(1-b)v_i=0\ (\text{all arithmetic }i),\quad
 \mu_a=N\mu_b,\\
 \mathbb E J(J-1)=0,\quad \mathbb E bJ=0,\quad
                       \operatorname{tr}M=1 .
 \end{gathered}
\]
By pointwise nonnegativity these force the effective atom support to be active \((1,v,0)\), inactive flags \((0,0,e_i)\), and zero. Let \(w=\mu_b\), \(\lambda_i=\mu_{T_i}\), \(r=\sum_i\lambda_i\); then \(w,r\ge0\) and \(w+r\le1\). Use the homogeneous quadratic polynomial \(q_j(b,v)=b^2Q_j(v/b)\) and write \(L_j=\mathbb E q_j(b,v)\). The objective is
\[
       F=\sum_i(wM_{ii}-\mu_i^2)+\sum_jL_j^2
                              +\lambda_1\lambda_3+\lambda_2\lambda_4 ,
\]
where the first sum is over arithmetic coordinates. These terms are nonnegative: the first are conditional variance terms on the active branch, also zero if that branch is absent. The last penalty vanishes precisely when at most a pair of adjacent flags in the four-cycle carries positive mass.

If \(w=0\), trace one forces \(r=1\), and the optimizer set on that branch is exactly the four-cycle realized as four line segments in the flag simplex. These are rational moment segments between Dirac vertices and give one explicitly supplied once-around polygonal loop for every input. If \(w>0\), zero objective forces deterministic conditional arithmetic \(v\) at an integer solution with \(a=N\). Conversely each such fixed solution admits every choice of flag masses \(\lambda=r\theta\) with \(0\le r\le1\) and \(\theta\) on the four-cycle. Put active mass \(w=(1-r)/(1+\|v\|^2)\), the prescribed flag masses, and remaining mass at zero. This realizes trace one and zero objective exactly. The resulting moments are continuous in \((r,\theta)\), identify all \(\theta\) only at \(r=0\), and at \(r=1\) reproduce the supplied loop's base circle. Compactness of the cone parameter space and the recovering flag reads give an embedded topological cone. If there is no arithmetic solution, the actual optimizer set is exactly the base circle, whose once-around loop is not nullhomotopic. If there is a solution, the cone contracts that very loop. This proves the exact-optimum statement. More generally a fixed flag complex in place of the four-cycle (using penalty for every nonedge) yields the same cone extension for any fixed supplied non-nullhomotopic rational piecewise linear sphere map in its base; no varying complex or general universality claim is needed.

\paragraph{Fixed positive slack.}
Now remove trace one and instead impose \(\mathbb E(b+J)=1\), so there is no zero filler atom, and replace the parameter condition by \(\mathbb E(a-Nb)^2=0\), fixing \(a=N\) on every active atom. Thus \(r=1-w\). Use the arithmetic subvector \(x=(b,v)\), its raw matrix \(M_x\), and the pair-minor polynomial
\[
 F_0(M_x)=\sum_j\langle A_j,M_x\rangle^2+
           K[(\operatorname{tr}M_x)^2-\|M_x\|_F^2],
 \qquad q_j(x)=x^TA_jx,\quad
 K=1+\sum_j\|A_j\|_F^2 .
\]
Let \(D=(1+\dim v)(2+\dim v)/2+1\) and minimize
\[
                 F=D F_0(M_x)+\lambda_1\lambda_3+\lambda_2\lambda_4.
\]
The supplied loop is unchanged and has exact value zero. For YES, choose one valid solution and mix its active Dirac atom with arbitrary flag-circle mixtures, at weights \(w=1-r\) and \(r\). Arithmetic moments have rank one and all equation reads vanish. This again gives an exact optimizer cone, hence the loop contracts even at zero slack.

For NO, when \(w>0\) the conditional active second moment has a representation on at most \(D\) active atom matrices. Each diagonal pair has energy at least one and all other pair energies are nonnegative by the kernel proof of Theorem~\ref{values}. Therefore its pair-minor objective is at least \(1/D\), and by homogeneity \(F\ge w^2\) (also true at \(w=0\)). In the actual \(1/64\)-sublevel one has \(w\le1/8\), hence \(r\ge7/8\). Normalize flag probabilities \(\theta_i=\lambda_i/r\), giving
\[
                    \theta_1\theta_3+\theta_2\theta_4\le1/49.
\]
Set \(u=\theta_1-\theta_3\), \(v=\theta_2-\theta_4\). They cannot both vanish, since then \(\theta_1=\theta_3\), \(\theta_2=\theta_4\), and the preceding opposition sum is at least \(1/8\). Normalize \((u,v)\) by \(|u|+|v|\) to the diamond boundary, and take its positive and negative components as the four flag probabilities. This is continuous throughout the sublevel and is the identity on the original flag circle. Mapping back to its flag-mixture moments defines a retraction of the entire actual positive-slack set onto that circle. A contraction of the supplied loop would contract its once-around circle after composing with this retraction, impossible. Hence the same supplied loop's positive-slack nullhomotopy is equivalent to arithmetic solvability. This proves the theorem; no bounded-trace positive-slack assertion is made.
\end{proof}

\section{A fixed positive tolerance preserves hard topology}
The known-optimum topology theorem concerns exact minimizers. There is a separate construction where a whole sublevel at one fixed positive tolerance has undecidable topology, with an explicit deformation retraction onto the exact optimizer set.

\begin{theorem}[Constant-slack topology]\label{slacktop}
There is one fixed-dimensional full nonnegative integer orthant, one fixed rational quadratic moment objective with known exact minimum zero and a supplied rational optimizing law, and affine moment constraints depending on an integer input, for which the actual sublevel at the fixed rational tolerance \(\delta=1/16\) strongly deformation retracts onto the exact optimizer set. Each connected component is star-shaped and corresponds to one valid integer solution. Deciding connectedness, path connectedness, finiteness of the number of components or contractibility of that sublevel is co-r.e.-complete on this family. Shifting the objective by one gives known positive price one and the same constant relative tolerance. Physical trace is unbounded.
\end{theorem}
\begin{proof}
Use the selector arithmetic system in Theorem~\ref{knowntopology}: fixed quadratic equations \(Q_j(v)=0\), parameter \(a=N\), one computable unique selector-zero baseline, and infinitely many selector-one solutions via the free integer count if and only if the input belongs to the fixed r.e.-complete set. On atoms \(x=(b,v)\in\N^D\) require \(\mathbb E(b-1)^2=0\), \(\mathbb E(a-N)^2=0\). Every actual atom therefore has \(b=1,a=N\). Let \(Q_j(v)=x^TA_jx\) by homogeneous quadratic read on \(b=1\), and put
\[
 F(M)=\sum_j\langle A_j,M\rangle^2+
          K[(\operatorname{tr}M)^2-\|M\|_F^2],
 \qquad K\ge1+\sum_j\|A_j\|_F^2
\]
with one fixed rational \(K\). The nonnegative pair kernel \(J(x,y)\) used in the proof of Theorem~\ref{values} gives \(F(M)=\mathbb E J(X,Y)\). The minimum is zero, attained at the baseline Dirac law. Because the marker is one, the wedge squared contains the sum \(\|v_X-v_Y\|^2\) of minors involving the marker. Thus \(F\ge K\mathbb E\|v_X-v_Y\|^2\).

For any moment tuple in the closed-in-value actual sublevel \(S_\delta=\{F\le\delta\}\), aggregate a realizing finite law into masses \(p_x\). Distinct integer atoms have squared distance at least one, giving \(F\ge K(1-\sum_xp_x^2)\). There is therefore a unique dominant atom \(r\) of mass \(p_r\ge\sum p_x^2\ge1-\delta/K\ge15/16\). Its self-pair contributes \(p_r^2\sum_jQ_j(v_r)^2\). Nonnegative pair energies imply \(Q_j(v_r)=0\) for all \(j\), since otherwise this contribution exceeds \(\delta\). Both orientations of pairs involving \(r\) give
\[
  2Kp_r\mathbb E\|v_X-v_r\|^2
           \le K\mathbb E\|v_X-v_Y\|^2\le F(M).
\]
Consequently \(\|\mathbb Ev_X-v_r\|^2\le\delta/(2Kp_r)<1/4\). The dominant atom is independent of the chosen representation: it is obtained by rounding each arithmetic mean coordinate to its nearest integer. This map is locally constant on the entire sublevel.

Since \(J(r,r)=0\), the cross energy \(\mathbb E J(X,r)\le F(M)/(2p_r)\le F(M)\), again by nonnegativity of all pair energies. Move along the straight moment segment to the Dirac law at \(r\), i.e. mix the given law with this Dirac law at weight \(u\in[0,1]\). The affine constraints remain exact, and
\[
 F((1-u)M+urr^T)
    =(1-u)^2F(M)+2u(1-u)\mathbb E J(X,r)
    \le (1-u^2)F(M)\le\delta .
\]
This defines a continuous homotopy, because the rounded atom is locally constant; first moments follow the same segment. It fixes every exact optimizer and ends at one. Indeed at value zero the pair distance bound forces a Dirac law at a valid integer solution. Thus it is a strong deformation retraction. Each rounding fiber contains its Dirac endpoint and all such straight segments, so is star-shaped. No connected set crosses distinct fibers, and each fiber is path connected. The fibers are precisely the connected and path components.

There is one fiber when the arithmetic system has no selector-one solution, and infinitely many when the free count is available. The former case is contractible, the latter disconnected. All the stated decision problems are therefore co-r.e.-complete on the fixed-format family. Adding one to \(F\) gives the claimed positive-price relative tolerance. This proves the theorem.
\end{proof}

\section{The exact quasiconvex quadratic regime}
\begin{proof}[Direct reduction for the quadratic case of Theorem~\ref{quasi}]
Quasiconvexity of a supplied quadratic polynomial \(g\) on a convex semialgebraic domain \(C\) is the real closed field sentence
\[
 \forall x,y\in C\;\forall\theta\in[0,1],\qquad
 g((1-\theta)x+\theta y)\le\max\{g(x),g(y)\};
\]
it is decided by QE. Empty domains are immediate. Restrict to the algebraically computable affine hull of \(C\), using affine coordinates there, so the relative interior becomes an ordinary nonempty interior; a zero-dimensional domain is immediate. We recall the classical quadratic quasiconvexity characterization of Schaible and Luc~\cite{luc,schaible}, with a short proof for the reduction used here.

Write \(g(x)=x^T Hx+2l^Tx+c_0\), with real algebraic symmetric \(H\). If \(H\succeq0\), use Theorem~\ref{opt}. Otherwise at every interior point the gradient is nonzero: if it vanished, a negative quadratic direction would give two nearby lower-value endpoints with that point as midpoint, violating quasiconvexity. The same midpoint test proves \(H\) nonnegative on the hyperplane perpendicular to this gradient. Thus \(H\) has exactly one negative eigenvalue. Also \(l\) vanishes on \(\ker H\): if it did not, adjust a negative direction by a kernel direction to make its gradient read zero, retaining its negative quadratic form and contradicting the midpoint test.

Complete the square using \(l\in\operatorname{ran}H\) and diagonalize and scale by algebraic linear operations. The objective becomes
\[
                  g=c_1+\|z\|^2-s^2
\]
with scalar negative coordinate \(s\) and positive coordinates \(z\), and with any null coordinates absent. If an interior point had \(\|z\|>|s|\), then the direction with \(s\)-coordinate one and \(z\)-coordinates \(sz/\|z\|^2\) has gradient read zero and quadratic form \(s^2/\|z\|^2-1<0\), a contradiction. Hence \(|s|\ge\|z\|\); also \(s\) is nonzero throughout the interior, since otherwise the gradient vanishes. Connectedness of the interior gives its constant sign; reverse that coordinate if necessary. Density of the interior in a full-dimensional convex domain then implies \(C\subset\{s\ge\|z\|\}\), including any admitted boundary. This includes the case of no positive coordinates.

On this closed Lorentz cone the semialgebraic function \(h=\sqrt{s^2-\|z\|^2}\) is nonnegative and concave. In fact for cone points \((s,z),(t,w)\),
\[
 st-z^Tw\ge st-\|z\|\|w\|\ge
   \sqrt{s^2-\|z\|^2}\sqrt{t^2-\|w\|^2},
\]
the last inequality follows by squaring nonnegative sides and subtracting, obtaining \((s\|w\|-t\|z\|)^2\ge0\). Squaring the norm of the sum now gives superadditivity of \(h\), which by positive homogeneity is concavity. Since \(g=c_1-h^2\) and \(h\ge0\), minimizing \(g\) is exactly maximizing \(h\). Apply the existing convex theorem to the finite-valued convex semialgebraic function \(-h\) on the original domain, with the computed affine coordinates inserted. Infeasibility is preserved, unbounded supremum of \(h\) gives infimum \(-\infty\), and a finite supremum \(h_*\) gives the exact algebraic value \(c_1-h_*^2\), with attainment equivalent in both problems. The same replacement applies under the rational restrictions of Corollary~\ref{rat}, since the domain and original moment restrictions are unchanged. This proves the quadratic case directly, without requiring continuity at infinity or a trace bound. The general proof below does not require a convex reparametrization.
\end{proof}

\section{Effective inner cones for quadratic closures}
We establish the enumeration assertion first for a broader auxiliary family: quadratic maps from mixed orthants \(\N^k\times\R_+^h\), together with finitely many semialgebraic generator sets. The auxiliary assertion is a positive-membership search, not a negative oracle on general mixed supports. Semilinear integer sets reduce to orthants by their affine generator parameters; Appendix~A proves the integer polyhedron reduction.

For each map write
\[
 \Phi(x)=P(x)+Bx+c,\qquad P(x)=P(x,x),
\]
with \(P(x,z)\) its symmetric vector-valued polar form. We use lexicographic induction on output dimension \(m\) and maximum total variable dimension \(k+h\). We will enumerate closed convex semialgebraic cones lying in \(L\), also closing their successive finite sums. Each closure of a conic hull of a semialgebraic set is effectively semialgebraic: use conic Carath\'eodory with at most \(m\) terms and then quantify the topological closure. The zero cone can always be included. If \(m=0\) or all maps are constant, the auxiliary assertion is immediate (the added semialgebraic generator sets are handled by the same finite conic-hull formula).

\paragraph{Certified lineality.}
If some nonzero algebraic \(a\) is known with \(a,-a\in L\), let \(H=\Span(a)\) and let \(\pi\) project onto \(H^\perp\). Since \(L+H=L\), its projected image is closed, being identified with \(L\cap H^\perp\). Consequently
\[
 L=\pi^{-1}\left(\cl\cone\left(\bigcup_i\pi\Phi_i(S_i)\cup\bigcup_j\pi E_j\right)\right).
 \tag{Q}
\]
Projection of the extra semialgebraic sets is effective by QE. Apply induction in the smaller output dimension and lift every returned cone. All lineality used below is certified inside a known semialgebraic cone contained in \(L\), where a nonzero algebraic lineality vector can be found by QE; no unknown lineality space is assumed given.

\paragraph{A common neutral direction.}
A map may have a nonzero \(d\ge0\) with \(P(d,x)=0\) for every \(x\) and \(Bd=0\). This finite linear feasibility condition gives an algebraic \(d\) if one exists. Let \(J\) be its strictly positive support, and split \(x=(v,z)\) into coordinates in \(J\) and outside. Stack the coefficient rows of all quadratic matrices and all linear terms on \(J\), including cross rows from outside \(J\). An independent-row matrix \(T\) spanning their rows satisfies \(Td_J=0\), has rank \(t\le |J|-1\), and gives an exact polynomial factorization \(\Phi(v,z)=\Psi(Tv,z)\) by a linear right inverse. Write \(T=(T_d,T_c)\) on discrete and continuous coordinates in \(J\).

The closed additive image of the mixed positive orthant is
\[
 \cl T(\N^{J_d}\times\R_+^{J_c})
 =G:=\cl(T_d\Z^{J_d}+T_c\R^{J_c}).                         \tag{G}
\]
Indeed simultaneously approximate arbitrarily large positive multiples of the discrete coordinates of \(d_J\) by integer vectors with errors tending to zero, taking continuous coordinates exactly. This is the pigeonhole argument of Appendix~A; if a positive exact period exists, use its multiples. Their \(T\)-images tend to zero. Any fixed signed discrete and continuous shift is eventually permitted by positivity of \(d_J\), proving (G) by density; the reverse inclusion is immediate. The integer character lattice of \(G\) is given by \(\xi\) with \(T_d^T\xi\in\Z^{J_d}\) and \(T_c^T\xi=0\). Compute a lattice basis of the integer vectors \((r,0)\) in \(\ran T^T\), expanding algebraic equations over a common number-field basis and using integer linear algebra, then solve \(T^T\xi=(r,0)\). The closed-subgroup argument of Appendix~A gives \(G=\{y:Ay\in\Z^s\}\), with independent character rows \(A\). Choose algebraic \(U,V\) satisfying \(AU=I_s, AV=0\), and \([U,V]\) invertible. Then \(G=\{Up+Vw:p\in\Z^s,w\in\R^{t-s}\}\). Replace the map by \(\Psi(Up+Vw,z)\), splitting signs of \(p,w\) into finitely many orthants. For every fixed outside tuple the image is the closure-density extension of the old one, so the closed cone is unchanged. Total variable count on each new branch strictly decreases. Preprocess all maps by this step until none has a common neutral direction; finite branching depth proves this preprocessing terminates.

\paragraph{Leading escape cones.}
After preprocessing, compute
\[
 C_H=\cl\cone\{P_i(u):u\ge0,\ i\text{ any map}\}.
\]
This is semialgebraic and lies in \(L\): scale along \(u\) to infinity, round the discrete coordinates with bounded error, take continuous coordinates exactly, and divide the features by the squared scale. If \(C_H\) has lineality, use (Q). Otherwise \(C_H\) is pointed. Whenever \(P_i(u)=0\) and \(u_j>0\), the two limits
\(P_i(u\pm\varepsilon e_j)/\varepsilon\to\pm2P_i(u,e_j)\) lie in \(C_H\); hence \(P_i(u,e_j)=0\). If \(u_j=0\), the positive derivative \(2P_i(u,e_j)\) lies in \(C_H\), possibly nonzero. Thus for \(u\ge0\) with \(P_i(u)=0\), rounding only positive discrete coordinates of \(tu\) gives bounded quadratic contribution (the cross term vanishes), so dividing features by \(t\) yields \(B_i u\in L\). Include both \(C_H\) and the semialgebraic cone
\[
 C_B=\cl\cone\{B_i u:u\ge0,\ P_i(u)=0\}
\]
as inner cones.

\paragraph{The enumeration.}
Include \(\cl\cone E_j\) for every extra generator family. For each map and fixed discrete tuple \(a\in\N^k\), include the computable cone \(\cl\cone\{\Phi(a,w):w\in\R_+^h\}\). For each coordinate of each map, include the streams from the smaller-variable induction on that single map restricted to \(x_j=0\). Dovetail these streams and the countably many discrete tuples, closing the cumulative finite sum of all returned pieces at each stage, and checking its lineality by QE. If nonzero lineality is ever found, the quotient construction (Q) yields a new stream covering \(L\). Otherwise continue.

\paragraph{Completeness if no lineality is found.}
Let \(D\) be the closure on the unit sphere of the normalized nonzero actual generator vectors. We prove that each direction in \(D\) is a finite conic sum of enumerated pieces. For extra semialgebraic generators or a sequence with bounded discrete tuple, this is immediate from the associated closed cone (pass to a fixed tuple). Otherwise take a sequence \(x_\ell\) of one map with \(t_\ell=\norm{x_\ell}\to\infty\), \(x_\ell/t_\ell\to u\ge0\), \(\norm u=1\), and nonzero \(p_\ell=\Phi(x_\ell)\) with \(p_\ell/\norm{p_\ell}\to a\). Pass to a subsequence so that \(\norm{p_\ell}/t_\ell\) converges in \([0,\infty]\).

If the ratio tends to infinity, the linear and constant terms are negligible after normalization, and \(a\in C_H\). If the limit is \(\lambda\in(0,\infty)\), then \(P(u)=0\) by division by \(t_\ell^2\). The bounded sequence \(P(x_\ell)/\norm{p_\ell}\) lies in \(C_H\); its limit, plus \(Bu/\lambda\in C_B\), equals \(a\).

In the remaining case the ratio tends to zero. Then \(P(u)=0\) and \(P(x_\ell)/t_\ell\to-Bu\in C_H\), whereas \(Bu\in C_B\). If \(Bu\ne0\), these two cones already give nonzero lineality, contrary to the presumed outcome of the stream. Thus \(Bu=0\). Common neutral directions were removed; some \(P(u,e_j)\ne0\). Since all active derivatives vanish, \(u_j=0\) and \(v=2P(u,e_j)\ne0\) lies in \(C_H\). Set \(x'_\ell=x_\ell-x_{\ell,j}e_j\). If \(x_{\ell,j}=0\) infinitely often, induction on the coordinate-zero restriction suffices. Otherwise use the exact difference
\[
 \Delta_\ell=\Phi(x_\ell)-\Phi(x'_\ell)
 =2x_{\ell,j}P(x'_\ell,e_j)+x_{\ell,j}^2P(e_j)+x_{\ell,j}Be_j.
\]
Since \(x_{\ell,j}/t_\ell\to0\), we have \(\Delta_\ell/(t_\ell x_{\ell,j})\to v\). If the ratio \(t_\ell x_{\ell,j}/\norm{p_\ell}\) stays bounded, pass to a limit \(r\ge0\). Then \(a-rv\) belongs to the closure of the lower-coordinate cone, and so to an enumerated piece by induction. If that ratio tends to infinity, \(\Phi(x'_\ell)/(t_\ell x_{\ell,j})\to -v\), again in the lower-coordinate closure and therefore in some enumerated piece. Along with \(v\in C_H\) this would force certified lineality at a finite stage, a contradiction. This exhausts normalized limits.

It follows that \(\cone D\) is pointed: if a nonzero pair of opposite vectors belonged to it, their two finite conic representations would involve finitely many directions just shown covered by finitely many pieces, and the stream would detect lineality. Also \(0\notin\operatorname{conv}D\), since a convex combination of nonzero unit vectors equal to zero implies lineality of \(\cone D\). Compactness of \(\operatorname{conv}D\) now implies \(\cone D\) closed (the nonnegative scale factors of a bounded convergent sequence must be bounded). Since the actual atoms generate a cone in \(\cone D\) and \(D\subseteq L\), we obtain \(L=\cone D\). Every point has a finite conic representation by such directions and hence belongs to a returned finite sum closure. If there are no nonzero atoms, \(L=\{0\}\). This proves coverage and completes the induction.\hfill\(\square\)

\section{Exact decisions and finite reserve correction}
For the original pure integer supports of Theorem~\ref{main}, exact closure membership is a dovetail. The YES side enumerates the inner cones and uses QE. If an algebraic target lies outside \(L\), strict closed-cone separation gives a real linear functional nonnegative on all generators with strictly negative value at the target. Appendix~A, Theorem~\ref{transfer}, gives finite positivity certificates for its integer quadratic pullbacks, which can be conjoined with universal nonnegativity on each extra semialgebraic family and the strict negative target inequality. Real-closed-field transfer produces an algebraic separator. Enumerate algebraic functionals and check them by Appendix~A, Theorem~\ref{oracle}, and QE; this is the NO side. It terminates outside \(L\). This uses pure integer inputs to the negative oracle, not the mixed auxiliary enumeration.

For actual feasibility under a convex semialgebraic target \(C\), compute the span \(V\) of the feature cone: on each integer monoid, values at \(0,e_j,2e_j,e_j+e_k\) span the quadratic coefficient vectors by finite differences; for extra sets compute algebraic spanning points via QE. Intersect \(C\) with \(V\), checking emptiness. If \(C\) meets \(\ri L=\ri K\), a feasible point is actual. Otherwise a proper weak separator in \(V\) of the open relative interior and \(C\) satisfies \(\eta L\ge0\) and \(\eta C\le0\): this follows by scaling the cone and using zero in it. Some atom has positive pairing. Appendix~A positivity transfer together with QE on extra sets and \(C\) gives an algebraic such functional (fix a strict atom witness or require nonzero on \(V\)). Dovetail the search for a finite actual representation in \(C\) (enumerate at most \(m\) integer atoms and choices of extra sets, solve for the latter points and weights by QE) with the search for a proper algebraic weak separator. At least one succeeds. If a separator is found, every feasible law uses only its zero generators. Restrict the integer support by the exact zero oracle in Theorem~\ref{oracle} and the extra sets by linear equality, and restrict \(C\) accordingly. The span strictly drops. Iterate to termination, obtaining algebraic weights and generator data on YES. This proves the remaining assertions of Theorem~\ref{main}.

\paragraph{Projecting then correcting exact constraints.}
Consider arbitrary linear constraints on actual cone outputs, introducing nonnegative slack rays for weak inequalities. In projected constraint coordinates the problem is exact equality to a target \(c_0\); append one objective coordinate \(t\) to the feature map for optimization. Test feasibility first. Now perform facial reduction of the constraint-coordinate cone alone, until \(c_0\in\ri\cl K_C=\ri K_C\), where \(K_C\) denotes the remaining actual constraint projection. This is done by dovetailing a search for a finite actual subcone containing \(c_0\) in its relative interior in the full constraint span, with proper algebraic weak separation. The first search is finite QE for each candidate list of integer atoms and extra sets (one can use a finite actual reserve spanning a relative neighborhood); the second is the above oracle. A separator must pair to zero at the known feasible target, so restrict zero atoms and extra generators and strictly reduce constraint span. Every actual feasible law and its objective are preserved. Once the relative-interior certificate is found, choose a finite set of actual constraint points whose convex hull contains a relative neighborhood of \(c_0\) and fix finite objective lifts of them. This is possible by taking small displacements along a basis within the actual cone.

Let \(L'\) now be the closed joint projected cone in coordinates \((c,t)\). Its intersection with the line \((c_0,t)\) is exactly the closure of the actual objective values. To prove the non-obvious inclusion, approximate any finite \((c_0,t)\in L'\) by actual \((c_j,t_j)\). Choose \(\theta_j\downarrow0\) with \(\norm{c_j-c_0}/\theta_j\to0\). The reserve point \([c_0-(1-\theta_j)c_j]/\theta_j\) lies in the fixed convex hull eventually. Mix using weight \(\theta_j\) and the corresponding convex lift, whose objective stays bounded because finitely many lifts were fixed. This yields exact constraint \(c_0\) and objective tending to \(t\). No physical moment or slack-coordinate boundedness is assumed in this correction.

\section{Trace-free exact optimization}
The closed objective interval just obtained is unbounded below exactly when \((0,-1)\in L'\): if objectives diverge negatively, normalize joint tuples by their absolute objective; conversely add positive multiples of this direction to a feasible closure tuple and use the reserve correction. Upper unboundedness is analogous. Membership of those directions is decidable by Theorem~\ref{main}.

For a finite lower endpoint \(t_*\), the closed line section contains \((c_0,t_*)\). Some enumerated semialgebraic subcone of \(L'\) contains that tuple. Minimization on its line section has this attained minimum and therefore a real algebraic value, by QE. This observation also gives an exact isolator algorithm without a degree or height bound: enumerate the inner cones, compute the algebraic line minimum \(t_j\) for each nonempty section (the section is closed and the known global endpoint finite), and test actual strict objective feasibility \(t<t_j\) by Theorem~\ref{main}. If NO, then \(t_j\) is a closure value and no actual value is smaller, so it equals \(t_*\). The cone containing \((c_0,t_*)\) eventually supplies a successful test. An upper endpoint is analogous. Attainment is the actual feasibility test with equality to the exact algebraic value.

\paragraph{Convex epigraphs.}
To apply this linear result to Theorem~\ref{opt}, define the convex semialgebraic epigraph \(E=\{(z,t):z\in C,\ t\ge f(z)\}\). For each integer feature \(\Phi(x)\) with mass coordinate 1, include joint generator \((\Phi(x),1;0)\); also include the semialgebraic generator family \((-z,0;t)\) for \((z,t)\in E\). The exact constraint target is \((0,1)\). The integer atom weights sum to one, and their moment output \(y\) is a nonnegative combination \(\sum_j\lambda_j z_j\) of epigraph points. Its first (mass) coordinate forces \(\sum_j\lambda_j=1\). Convexity gives \(y\in C\) and the objective \(T=\sum_j\lambda_jt_j\ge f(y)\). Conversely any actual feasible \(y\) yields an epigraph generator \((-y,0;f(y))\) with weight one. Feasibility, infima (including \(-\infty\)), and attainment therefore agree exactly. The linear decision and isolation above prove Theorem~\ref{opt}. The epigraph need not be closed; the algorithm decides attainment on the actual cone, rather than inferring it from closure. It is convexity of the epigraph, not just quasiconvexity of the objective, that is used.

\section{Rational weights and rational moments}
\begin{corollary}\label{rat}
In Theorem~\ref{opt}, if feature values are rational, the output can be required to be rational, with rational weights in the returned law. For arbitrary algebraic feature coefficients the law weights can instead be required rational. Exact finite endpoints, unboundedness and attainment remain decidable under these requirements.
\end{corollary}
\begin{proof}
For rational-valued atoms the span is rational. At each stage intersect the convex target with that span, compute its affine hull by QE, and expand its algebraic affine equations over a common rational number-field basis. Restricted to rational vectors these are equivalent rational equations. Intersect with their solution affine space, preserving all rational points; if empty, report none; if affine dimension drops, repeat. At termination the affine hull is rational, so rational points are dense in the resulting convex target by relative openness. Seek a finite subcone relative-interior witness in the target, rather than stopping at a rational boundary point; dovetail with the same proper weak separator. If the separator is found, restrict zero atoms and apply rational affine preprocessing again. Span drops as before. At the final stage the rational-dense reduced target meets the relative interior of the retained cone. The intersection of the two relative interiors contains a rational point \(z_0\). Every rational point in the actual cone has a rational-weight representation: a minimal conic list is linearly independent with rational columns, so the coefficients solving its rational linear system are rational.

For the linear case, every real feasible point in the reduced program is approximable by rational feasible points by mixing toward \(z_0\) and rational approximation within the two relative interiors. Thus the reduced real and original rational infima agree, and rational attainment is decided by the same rational-target feasibility test at the algebraic endpoint. For general finite-valued convex objectives, use the same mixtures \(y_\theta=(1-\theta)y+\theta z_0\). Jensen's inequality gives \(\limsup_{\theta\downarrow0}f(y_\theta)\le f(y)\); a finite convex function is continuous on the relative interior of its domain, so rational approximants within the two relative interiors have objective tending to \(f(y_\theta)\). The reduced real and rational infima again agree even at a boundary discontinuity. Attainment at the computed finite value is then a rational feasibility test with the convex sublevel constraint \(f\le t_*\). The real feasible set need not be preserved by these reductions; all original rational feasible outputs are preserved.

For rational weights with arbitrary algebraic feature coefficients, expand each coefficient in a rational basis of a common finite number field. This gives an enlarged rational-coefficient feature vector. Rational weights imply rational expanded output; conversely rational expanded output in the actual cone admits rational weights as above. Original feature coordinates are linear algebraic images of the expansion, so pull back the convex domain and objective (including mass). Apply the rational-output argument. This is not an assertion about arbitrary real weights and rational original output for algebraic feature maps.
\end{proof}

\section{A sharp moment-order information boundary}
The degree of an objective in moment coordinates and the order of the available physical moments are different restrictions. The following information-theoretic result concerns the latter, with no auxiliary coordinates in the graph representation.

\begin{theorem}[Sharp moment order for polynomial graph support]\label{graphorder}
Let \(g\in\mathbb R[x_1,\ldots,x_k]\) have degree \(d\ge1\) and map \(\N^k\) into \(\N\). For probability laws on the full orthant \(\N^{k+1}\), their moments through total order \(2d\) suffice to decide whether they are supported on the graph \(z=g(x)\). No smaller order suffices: for each \(h<2d\), there is a finite rational law supported on the graph whose complete order-\(h\) moment tuple equals that of a finite rational law placing positive mass on any prescribed finite list of off-graph atoms. In fact the graph law can be chosen with moment tuple in the relative interior of the mass-one actual moment set.
\end{theorem}
\begin{proof}
At order \(2d\), the single linear moment test \(\mathbb E[(z-g(x))^2]=0\) is necessary and sufficient. For the lower bound suppose a polynomial \(p(x,z)\) of degree at most \(2d-1\) is nonnegative on the integer orthant and vanishes on the graph. Substitution on the infinite grid gives the polynomial identity \(p(x,g(x))=0\), hence
\[
                  p(x,z)=(z-g(x))L(x,z),\qquad \deg L\le d-1 .
\]
If \(L\ne0\), write \(L=\sum_j z^j L_j(x)\), and take the largest \(J\) with \(L_J\ne0\). The weighted degrees of these terms, with weight \(d\) for \(z\), lie in disjoint ordered intervals \([dj,dj+d-1-j]\). Thus the top weighted term is the highest homogeneous part of \(L_J\) times \(z^J\). The top homogeneous part \(g_d\) of \(g\) is nonnegative on the positive orthant by rational-ray scaling and is positive on a nonempty open set. Choose a positive integer vector \(a\) with \(g_d(a)>0\) and top part of \(L_J\) nonzero there; rational density and scaling suffice. Along integer \(t\to\infty\), the two values
\[
              L(ta,g(ta)+1),\qquad L(ta,g(ta)-1)
\]
have the same nonzero leading coefficient and the same sign. Both arguments are eventually in the integer orthant. But nonnegativity of \(p\) requires the first value nonnegative and the second nonpositive, a contradiction. Thus there is no nonzero such \(p\).

Choose the uniform finite graph law on \(x\in\{1,\ldots,d(2d-1)+1\}^k\). If a polynomial of degree \(h\le2d-1\) vanishes on these graph atoms, its substitution into \(g\) has degree at most \(d(2d-1)\) in each coordinate. Grid interpolation makes it identically zero on the graph. The monomial feature vectors of the entire integer orthant span their full space, by the same infinite-grid identity. If the graph law's moment vector were not in the relative interior of their actual conic hull, a proper supporting functional would give a nonzero polynomial \(p\) nonnegative on all integer atoms and vanishing at every positive-weight graph atom. The preceding argument forbids this. Normalizing the mass coordinate thus yields a relative-interior point of the mass-one actual convex hull.

Given any finite list of off-graph atoms, assign them sufficiently small positive rational weights, and subtract those weighted feature vectors from the graph law vector. Divide by the remaining mass. The resulting rational vector remains in the relative interior of the normalized actual convex hull, hence is actually represented by finitely many integer atoms. A minimal independent list of rational feature columns gives rational weights by linear solution. Add back the prescribed atoms with their positive weights. The resulting rational law has exactly the original order-\(h\) moments but is not supported on the graph.
\end{proof}

In particular multiplication has a sharp threshold at order four in its own three physical coordinates. For \(g(x,y)=xy\), the uniform law on the sixteen graph atoms with \(x,y\in\{1,2,3,4\}\) already works at order three, since every cubic substitution has bidegree at most \((3,3)\). This gives an information obstruction even to arbitrary nonlinear tests of the same lower-order moments; it does not exclude auxiliary-variable constructions.

A separate boundary occurs in the zero-restriction method of Appendix~A. On \(\N^3\setminus\{0\}\), the cubic
\[
             q(x,y,z)=x^3+2y^3+4z^3-6xyz-1
\]
is nonnegative: the homogeneous part is the integer field norm of \(x+y\sqrt[3]2+z\sqrt[3]4\), positive on every nonzero nonnegative integer vector by AM--GM and irrationality. Its zero set contains the coefficient vectors of all positive powers of \(1+\sqrt[3]2+\sqrt[3]4=(\sqrt[3]2-1)^{-1}\), a norm-one unit. These vectors are nonnegative integers and distinct. Yet no nontrivial infinite integer progression can lie in the zero set, since along such a progression the leading cubic coefficient is the nonzero field norm of its direction. Therefore this exposed cubic zero support is not a finite union of translated integer monoids. This explains a genuine limit of the quadratic zero-oracle architecture; it does not give a complete order-three decidability classification.

\subsection{Exact positive sectors beyond order two}
The cubic zero-support example does not rule out all exact algorithms beyond quadratic atom features. The following three classes admit the full positive theory, including the general quasiconvex algorithm of Theorem~\ref{quasi}.

\begin{theorem}[Positive higher-order sectors]\label{higher}
Exact projected closure membership, actual convex-target feasibility, and exact linear, convex and quasiconvex semialgebraic optimization (with the corresponding rational variants) hold in each of the following settings:
\begin{enumerate}
\item arbitrary algebraic cubic features on finitely many signed affine integer lattices;
\item algebraic features of ordinary degree at most three, jointly homogeneous of positive degree on rational polyhedral cones, or jointly positively-weighted-homogeneous on rational polyhedral cones invariant under the corresponding integer-weight dilations, with only these homogeneous features output;
\item arbitrary algebraic semialgebraic atom maps on finitely many affine integer rays or lines (including polynomial features of any degree).
\end{enumerate}
The first and third sectors allow a mass coordinate among the features. Independent semialgebraic generator sets can be added in the conic formulations.
\end{theorem}
\begin{proof}
In each class we establish the four interfaces of the earlier proofs: effective projected closed-inner-cone coverage, positivity and real certificate transfer, zero restriction preserving the support class, and hence actual convex-target feasibility. The exact family optimization then follows as in Theorem~\ref{family}.

\paragraph{Signed affine lattices.}
Parameterize each component affinely by all \(n\in\mathbb Z^k\), and write its feature map as \(\Phi(n)=P_3(n)+\) lower-degree terms. For any real direction \(u\), integer rounding of \(tu\) and of \(-tu\), divided by \(t^3\), shows that both \(P_3(u)\) and \(-P_3(u)\) belong to \(L\). The span \(H\) of all these cubic leading values is algebraic and computable from the coefficient vectors, and lies in the lineality of \(L\). Project along \(H\). All projected maps are quadratic, so Theorem~\ref{main} gives an effective inner-cone stream whose inverse images cover \(L\). A nonnegative functional necessarily annihilates \(H\), and its pullbacks are quadratic. The quadratic positivity oracle and its finite real certificates thus apply.

For a nonnegative quadratic \(q(n)=n^TA n+l^Tn+c\) on all of \(\mathbb Z^k\), signed scaling and rounding show \(A\succeq0\). If two zeros \(n,m\) have the same parity class modulo two, their integer midpoint has
\[
             q((n+m)/2)=-\tfrac14(n-m)^TA(n-m)\ge0.
\]
Thus \(A(n-m)=0\) and then \(l^T(n-m)=0\). Conversely both linear relations with a given zero imply another zero. In each of the finitely many parity classes, compute whether a zero exists by the quadratic oracle and enumerate one if it does. All zeros in that class form precisely one affine integer lattice coset: expand the two homogeneous linear relations in a rational number-field basis and intersect the integer kernel with the even lattice. Therefore proper exposed-face restriction preserves finitely many signed affine lattice supports, with their original cubic feature maps restricted affinely. Ordinary convex-target and nested-family algorithms apply. Rational polyhedra with linear-subspace recession cones also reduce to finitely many affine lattices, by quotienting the rational recession space and enumerating the bounded integer image coordinates.

\paragraph{Homogeneous cone features.}
For each component use a dilation \(\delta_t(x)_j=t^{w_j}x_j\) with positive integer weights \(w_j\) (all one in the ordinary homogeneous case), such that \(\Phi(\delta_t x)=t^D\Phi(x)\) for a common positive \(D\), and the rational polyhedral cone is invariant under all these dilations. Rational points are dense in the physical cone, and a positive integer dilation sends every rational point to an integer point. Consequently closure of the actual image cone is exactly the closed cone of the continuous semialgebraic image, computable by QE. Nonnegativity of a pulled-back functional is equivalent to nonnegativity on the continuous cone, providing exact positivity and the real certificate transfer.

A polynomial \(q\) of ordinary degree at most three, nonnegative on a convex polyhedron, has a convex zero set within the relative interior of each face: along the line joining two distinct relative-interior zeros, both roots must be of even multiplicity (the polynomial is nonnegative on neighborhoods along that line), hence a polynomial of degree at most three must vanish identically there. Thus the zero set in the relative interior is its intersection with an affine subspace \(A\): the polynomial vanishes throughout the affine hull of that convex zero set, by its nonempty relative interior there. In the homogeneous or weighted-homogeneous setting, each face is invariant under dilation (the continuously varying automorphism permutes only finitely many faces), and so is the zero set in its relative interior. Dilating towards zero gives \(0\in A\). Hence \(A\) is linear and invariant. Closure of the zero set in the face is exactly \(A\) intersected with the closed face, by mixing toward a relative-interior zero. The union over faces gives all zeros. Compute each \(A\) by QE, rationalize its homogeneous equations over a number-field basis for integer points, and intersect the resulting rational subspace with the face. This preserves weight invariance: rational dilations preserve rational points of \(A\), hence their rational span, and continuity extends to all real positive dilations. Exposed zero support is therefore again a finite union of rational weighted-invariant polyhedral cones.

Here ordinary probability output of the homogeneous features equals their actual conic hull: for any finite conic list, enlarge each integer atom by a large integer dilation and divide its weight by the corresponding factor \(t^D\), making the total weight at most one; put the balance at zero, where the features vanish. Rational weights are preserved by this rescaling. The existing exact cone algorithms apply, and convex epigraph generators can use an independent unit marker for the target contribution, since the original homogeneous outputs are already the full conic hull. No joint lower-order or mass-feature assertion is made.

\paragraph{One-parameter atom maps.}
Reduce each affine integer ray or line to a parameter \(n\in\N\), splitting signs for lines. If a semialgebraic feature map \(\Phi(n)\) is nonzero eventually, its normalized real-parameter direction \(\Phi(t)/\|\Phi(t)\|\) has a unique algebraic limit as \(t\to\infty\), by semialgebraic monotonicity and boundedness; if eventually zero there is no such direction. It is computable by QE. Include these limit rays, all enumerated actual atom rays, and the closed cones of added semialgebraic families. Close finite sums and test lineality. If a nonzero lineality vector is found, quotient and recurse on output dimension, preserving one-parameter semialgebraic maps. Otherwise all normalized generator limit directions are in the included pieces, their cone is pointed and closed by compactness exactly as in the proof of Theorem~\ref{main}, so the stream covers the full closure.

The negative set of a univariate semialgebraic pullback is a finite union of intervals and points. For algebraic coefficients decide by exact rounding whether any contains a nonnegative integer. For an arbitrary real nonnegative-on-integers pullback, its negative set in \([0,\infty)\) lies in a finite union of open unit intervals \((j,j+1)\) with integer endpoints: each negative connected component avoids all integers. Freeze those finitely many integer indices in the universal semialgebraic positivity certificate. This supplies real separator transfer. Zero restriction, for algebraic coefficients, reduces to the integer points in finitely many semialgebraic intervals and points, a finite list and possibly one terminal integer ray. The class is preserved.

All three sectors now have the asserted exact algorithms by the same closure, facial and family methods. The rational variants for rational feature columns use rational independent-column representations and rational-affine preprocessing; algebraic-feature rational-weight variants use number-field expansion. This does not cover general inhomogeneous cubic features on pointed unbounded rational polyhedra.
\end{proof}

\section{Hardness remains under uniform covariance conditioning}
The previous arithmetic obstructions are not artifacts of a poorly conditioned covariance matrix. The distinction is between actual integer moment realizability and its closure, not between nonsingular and singular covariance.

\begin{theorem}[Covariance-only hardness near isotropy]\label{covembed}
For every rational tolerance \(\epsilon>0\), any of the preceding fixed-dimensional integer-moment hardness examples on a trace-one nonnegative orthant, with affine constraints and a quadratic objective, has an exact affine embedding into actual covariance optimization with fixed rational means. The transported objective is quadratic solely in covariance entries and the transported input constraints are affine. All feasible covariance matrices satisfy \(\|\Sigma/L-I\|_{\rm op}<\epsilon\) for a fixed rational scalar \(L>0\), independent of the varying input. This holds with either a fixed nonnegative integer semilinear support and fixed positive means, or a fixed signed integer semilinear support with mean zero. Optimal values, attainment and the entire topology of the actual optimizer tuple set are preserved; a supplied rational optimal law has an effective rational lift.
\end{theorem}

\begin{proof}
Let the hidden law on \(\N^d\) have mean \(\mu\), raw second moment \(M\), and \(\operatorname{tr}M=1\). Thus \(0\le\mu_i\le1\), \(\|\mu\|\le1\) and \(\|M\|_{\rm op}\le1\). All original constraints will be imposed by explicit affine reads of these hidden moments.

\paragraph{Nonnegative integer support and fixed positive mean.}
Choose positive integers \(K,S\), with \(K\) large and \(S\) much larger than \(K\), and write
\[
 R=KS,\qquad L=S^2/4,\qquad q=L/R^2=1/(4K^2),\qquad m_0=L/R.
\]
Require \(dq<1/2\) and \(S>2K\). Use the fixed support in coordinates \((s,X)\):
\[
 \{(S,x):x\in\N^d\}\;\cup\;\{0,(0,Re_i):1\le i\le d\}.
\]
Fix every new mean by \(\mathbb Es=S/2\), \(\mathbb EX=m_0\mathbf1\). The active mass is exactly one half. Given a hidden law, lift it at this active mass and put noise mass
\[
                 q_i=(m_0-\mu_i/2)/R
\]
at the \(i\)-th axis atom, the remaining mass at zero. All are nonnegative and their sum is less than one half, by the choices of \(K,S\). Conversely the fixed means force these noise masses in every actual law, once its conditional active law is given. The raw second moments of the new law satisfy
\[
 M_{ss}^{\rm new}=S^2/2,\quad
 M_{sX}^{\rm new}=S\mu^T/2,\quad
 M_{XX}^{\rm new}=M/2+LI-(R/2)\operatorname{diag}(\mu).
\]
Consequently the hidden mean and second moment are recovered affinely from the new covariance:
\[
 \mu=m_0\mathbf1+2\Sigma_{Xs}/S,\qquad
 M=2(\Sigma_{XX}-LI+m_0^2\mathbf1\mathbf1^T)+
                  R\operatorname{diag}(\mu).
\]
These are an exact affine bijection on the feasible moment tuples, with the original hidden constraints imposed through the reads. The objective remains a fixed rational quadratic if it was so originally. The normalized covariance defect obeys
\[
 \|\Sigma/L-I\|_{\rm op}\le
 2/S^2+2K/S+d/(4K^2)+2/S+\sqrt d/(2K),
\]
by bounding the diagonal block and the symmetric cross block separately using the hidden trace bounds. Choose \(K\) and then \(S\) sufficiently large to make this less than \(\epsilon\), uniformly in all feasible values. These parameters are fixed, not part of the undecidable input.

\paragraph{Signed integer support and mean zero.}
There is also a zero-mean construction with one additional tag coordinate \(y\). Choose integers \(K,S>0\) with \(K^2>d+1\), and now put
\[
 R=KS,\quad L=S^2/2,\quad q=1/(2K^2),\quad q'=(L-dq)/R^2>0 .
\]
On coordinates \((s,X,y)\) use the fixed centrally symmetric support consisting of
\[
 \pm(S,x,0)\;(x\in\N^d),\quad
 \pm(0,Re_i,1)\;(1\le i\le d),\quad
 \pm(0,0,R),\quad 0 .
\]
Require zero mean and the fixed covariance equalities
\[
       \Sigma_{ss}=L,\qquad \Sigma_{X_i y}=Rq,
                         \qquad \Sigma_{yy}=L.
\]
Since mean zero makes covariance equal raw second moment, these fix the active mass at one half, the total signed-pair mass of each axis noise at \(q\), and that of the tag-only noise at \(q'\). The remaining zero mass is positive because \(dq+q'\le(d+1)/(2K^2)<1/2\). On the active branch read the hidden atom as \(\operatorname{sign}(s)X\). Balancing every sign pair lifts any hidden law to an actual mean-zero law with exactly the prescribed covariance. Conversely every feasible actual law has the specified masses and conditional hidden moments, whether its signs are balanced or not. The hidden moment reads are
\[
             \mu=2\Sigma_{Xs}/S,\qquad
             M=2(\Sigma_{XX}-LI).
\]
All remaining covariance entries are fixed, so these are again exact affine inverses on feasible tuples. In normalized form
\[
 \frac{\Sigma}{L}=
 \begin{pmatrix}
  1&\mu^T/S&0\\
  \mu/S&I+M/S^2&\mathbf1/R\\
  0&\mathbf1^T/R&1
 \end{pmatrix},
 \qquad
 \|\Sigma/L-I\|_{\rm op}\le 1/S+1/S^2+\sqrt d/R.
\]
Choose fixed \(S\) to make the last bound less than \(\epsilon\).

In both constructions all new means are fixed constants, so covariance rather than raw moments can be used throughout. The affine map and inverse preserve values of the pulled-back objective, and identify the actual optimizer tuple sets by a homeomorphism of their finite-dimensional affine images. The image affine subspace is closed in the ambient space; thus ambient closedness and compactness, as well as uniqueness, finiteness and connectedness, are preserved. Rational weights lift rationally, and the new physical raw second trace is uniformly bounded by a constant depending only on the fixed choices. If desired the standardized correlation matrix is also close to identity: for \(\|\Sigma/L-I\|\le\epsilon<1\), diagonal rescaling bounds its defect by \(2\epsilon/(1-\epsilon)\). All statements concern the actual moment or covariance tuples, not uniqueness of an underlying representing law. This proves the theorem.
\end{proof}

In particular exact attained-optimizer topology, known-zero attainment and the bounded-trace rational-value comparison obstructions above persist at uniformly positive definite, arbitrarily well-conditioned, covariance-only quadratic programs with fixed means. The support is a fixed finite union of integer polyhedra, not a claim of hardness for unconstrained covariance matrices of arbitrary distributions or of interior in the full moment cone.

\section{Exact decisions for nested convex families}
The epigraph reduction above does not apply to a general quasiconvex objective. We use a different consequence of Theorem~\ref{main}: a finite certificate for feasibility throughout a nested family of targets, even when every sequence approaching the endpoint escapes to infinity.

\begin{theorem}[Eventual convex feasibility]\label{family}
Let \(K\) be an actual quadratic image cone as in Theorem~\ref{main}. Let \((C_t)_{0<t<\delta}\) be an algebraic semialgebraic family of convex sets, increasing under inclusion as \(t\) increases, with \(\delta>0\) algebraic. It is decidable whether \(K\cap C_t\ne\varnothing\) for every sufficiently small positive \(t\).
\end{theorem}

Write \(L=\cl K\), and work in the effectively computable span \(V\) of \(K\), intersecting the family with \(V\). Linear projections of \(K\) preserve the hypotheses of Theorem~\ref{main}; they act on feature maps and not on integer variables. We will first certify the stronger property
\[
       \ri K\cap C_t\ne\varnothing
       \quad\text{for all sufficiently small }t>0.       \tag{R}
\]
It implies intersection also with \(\ri C_t\), by the openness of \(\ri K\) in \(V\) and the density of \(\ri C_t\) in \(C_t\). If the nested family is nonempty for all small \(t\), its affine dimension stabilizes on a sufficiently small initial interval; inclusion and equal dimension then give a common affine hull. This stabilization can be verified by QE, enumerating an algebraic affine flat and a rational initial subinterval, and testing containment and full affine span at every parameter in that interval. Thus we may shrink to a range where the relative interiors are also nested. The same step is allowed after any transformation below.

We use standard finite-dimensional relative-interior identities for convex sets: \(\ri K=\ri L\), \(\ri K+L\subset\ri K\) for a cone, and \(\pi(\ri K)=\ri(\pi K)\) for linear projection. For any nonempty convex \(C\), \(\ri C=\ri\cl C\), and translation by a recession direction of \(\cl C\) preserves \(\ri C\). Also a strict convex combination of a point of \(\cl C\) with a point of \(\ri C\), with positive weight on the latter, lies in \(\ri C\). These facts follow by the relative-ball characterization of relative interior. Closures, relative interiors and recession conditions for the semialgebraic target family are effective by QE.

\subsection{Two dimension-reducing certificates}
\paragraph{A common recession direction.}
Suppose a nonzero algebraic \(d\in L\) belongs to the recession cone of \(\cl C_t\) for all sufficiently small \(t\). Let \(\pi\) project orthogonally along \(\langle d\rangle\) in \(V\), put \(K'=\pi K\) and \(C'_t=\pi(\ri C_t)\). For each such \(t\),
\[
        \ri K\cap C_t\ne\varnothing
        \quad\Longleftrightarrow\quad
        \ri K'\cap C'_t\ne\varnothing .
\]
Forward, choose a point in both relative interiors and project. Conversely, the projected intersection lifts to \(x\in\ri K\) and \(z\in\ri C_t\) with \(z-x=\lambda d\). If \(\lambda\ge0\), then \(z\in\ri K\); if \(\lambda\le0\), then \(x\in\ri C_t\). This proves equivalence. The projected ambient span dimension is one less.

\paragraph{A common finite limit.}
Suppose a nonzero algebraic \(y\in L\) belongs to \(\cl C_t\) for all sufficiently small \(t\). Let \(\pi\) project along \(\langle y\rangle\), and put
\[
       K'=\pi K,\qquad
       C'_t=\pi\{\lambda(z-y):\lambda>0,\ z\in\ri C_t\}.
\]
The positive radial set in braces is convex: combine the positive scales, and take the corresponding convex combination of the two points of \(\ri C_t\). For each \(t\) the same intersection equivalence holds. Forward use \(\lambda=1\) and a point in both relative interiors. Conversely choose a radial vector \(v=\lambda(z-y)\) whose projection belongs to \(\ri K'\). It has a lift decomposition \(v=k+\rho y\) with \(k\in\ri K\). For sufficiently small \(\epsilon>0\),
\[
 y+\epsilon v=\epsilon k+(1+\epsilon\rho)y\in\ri K,
 \qquad
 y+\epsilon v=(1-\epsilon\lambda)y+\epsilon\lambda z\in\ri C_t.
\]
This is an actual intersection, even if the common limit \(y\) belongs to neither actual set. Again the projected span has smaller dimension.

If a common finite limit is zero, use the intermediate replacement \(D_t=\{\lambda z:\lambda>0,z\in\ri C_t\}\); intersection with \(\ri K\) is unchanged by positive rescaling. We will use this step only together with a subsequent nonzero common finite limit of \(D_t\), so that the combined step still reduces dimension.

Each certificate is effective: enumerate algebraic nonzero vectors and rational interval shrinks, use exact membership in \(L\), and test the universal target closure or recession condition by QE. The transformed target families are semialgebraic and convex, and nested on the stabilized interval.

\subsection{Completeness of the certificates}
If \(K=V\), property (R) is direct QE on nonemptiness of the target family, which includes the zero-dimensional base. The full-space case is decidable by testing both signs of a basis of \(V\) for membership in \(L\); if all belong, \(L=V\) and \(\ri K=V\).

Otherwise assume (R). Choose \(t_j\downarrow0\) and nonzero \(x_j\in\ri K\cap\ri C_{t_j}\); zero cannot lie in \(\ri K\) for a proper cone spanning \(V\). If a subsequence is unbounded, choose it with \(\|x_j\|\to\infty\) and normalized limit \(d\) on the unit sphere. Then \(d\in L\). For each fixed \(t>0\) sufficiently small, eventually \(x_j\in C_t\). For any \(x\in\cl C_t\) and \(s\ge0\), the convex combinations \((1-s/\|x_j\|)x+(s/\|x_j\|)x_j\) converge to \(x+sd\in\cl C_t\). Thus \(d\) is a common recession direction. If instead a bounded subsequence has a nonzero limit \(y\), then \(y\in L\cap\cl C_t\) for each fixed small \(t\). If the bounded limit is zero, the radial sets \(D_t\) have a nonzero common unit limit in \(L\), by normalization of the same nonzero feasible points.

These limit vectors need not themselves be algebraic. But Theorem~\ref{main} ensures some enumerated closed semialgebraic inner cone of \(L\) contains the required real vector. Intersect that cone with the semialgebraic universal target condition and with the nonzero-vector condition. The intersection is nonempty, so it has an algebraic point by real closed field transfer. Hence in every case an algebraic certificate of one of the dimension-reducing types exists. The equivalent projected problem satisfies (R); induction on the smaller span dimension completes the certificate. Consequently (R) is positively semidecidable by dovetailing finite certificate searches. No exposed-face restriction is used inside this relative-interior recursion.

\subsection{Actual feasibility and exact endpoints}
For actual eventual feasibility we may first restrict \(K\) by an algebraic proper nonnegative functional to its zero generators, and prove eventual feasibility on that smaller cone. This is sound because the restricted cone is a subset of \(K\). It suffices for completeness: if actual eventual feasibility holds but (R) fails, choose a small rational \(t_0>0\) with \(C_{t_0}\cap\ri K=\varnothing\). Weak separation in \(V\) gives a functional, nonzero on \(V\), nonnegative on \(K\) and nonpositive on \(C_{t_0}\). As in the proof of Theorem~\ref{main}, finite positivity certificates and QE yield an algebraic such functional. All feasible points in \(C_t\) for \(t<t_0\) use only zero generators. The exact zero restriction of Appendix~A and linear restriction on extra semialgebraic generators preserve the admitted cone class and strictly reduce its span. Repetition reaches (R), or the zero-dimensional base. Thus the positive search for actual eventual feasibility terminates on YES. The NO search enumerates small rational \(t\) and runs the exact convex-target feasibility test of Theorem~\ref{main}; if eventual feasibility fails, some sufficiently small rational target is infeasible by nesting. Dovetailing proves Theorem~\ref{family}.

\begin{proof}[Proof of Theorem~\ref{quasi}, real outputs]
Quasiconvexity of a finite-valued algebraic semialgebraic function on a convex domain is decidable by the same first-order inequality used in the quadratic case, now using its semialgebraic graph. Feasibility of the original domain is already decidable. For an algebraic \(a\), apply Theorem~\ref{family} to
\[
                     C_t=\{y\in C:f(y)<a+t\}.
\]
These are convex nested targets; eventual feasibility is equivalent to \(\inf f\le a\). Strict comparison \(\inf f<a\) is the ordinary convex-target test. The family \(\{y\in C:f(y)<-1/t\}\), \(0<t<1\), decides whether the infimum is \(-\infty\).

A finite infimum \(\alpha\) is algebraic. For if it were not, let \(V\) be the current cone span. If \(C\cap V\cap\{f<\alpha\}\) is empty, the infimum over the semialgebraic set \(C\cap V\) equals \(\alpha\), contradicting QE. Otherwise that strict sublevel is disjoint from \(K\). A proper weak separator is nonnegative on \(K\) and nonpositive on the strict sublevel. Conjoin a finite semialgebraic positivity certificate for this separator with the condition that it be nonzero on \(V\) and nonpositive on \(C\cap V\cap\{f<s\}\), where \(s\) is now a variable. The projected semialgebraic set of \(s\) over algebraic coefficients contains the nonalgebraic \(\alpha\), so it contains an open interval about \(\alpha\). Choose algebraic \(s>\alpha\) in that interval and an algebraic separator from the certificate. Restrict to its zero generators. All feasible points with \(f<s\) are preserved, retaining the same infimum in a strictly smaller span. Iteration gives a contradiction, since the zero-dimensional case is immediate. Therefore enumerate algebraic \(a\) and use weak and strict comparisons to identify the unique value with \(\inf f\le a\) but not \(\inf f<a\). Termination follows from algebraicity. Attainment is the actual convex-target test with the sublevel \(f\le a\), which also returns a finite algebraic law. Concave and quasiconcave maximization follow by negation.
\end{proof}

\subsection{Rational restrictions for general quasiconvexity}
For rational features and rational required output, the original cone span is rational, and every rational point of the actual cone has a rational-weight representation, by the independent-column argument above. In a nested-family search first restrict to this span, shrink to a common algebraic affine hull and rationalize its defining equations as in Corollary~\ref{rat}. Intersect the entire family with their rational solution flat, shrink again to a common hull, and repeat if affine dimension drops. This preserves all rational target points. At termination, either the target is empty near zero or every target has the same rational affine hull and is rational-dense there.

In the latter case a real relative-interior certificate (R) for the original preprocessed family proves rational eventual feasibility: for each \(t\), a point of \(C_t\cap\ri K\) can be approximated by rational points of \(C_t\), and openness in the cone span ensures intersection. It is not necessary to preserve rational points through the intermediate algebraic projections in that certificate. Completeness for rational eventual feasibility follows from the same facial reduction when (R) fails, since all rational feasible points are retained and the smaller cone span remains rational. Repeat rational-affine preprocessing after every such restriction. The negative search uses the prior exact rational convex-target test.

The weak comparison and unboundedness tests consequently apply to rational output. Finite rational-output infima are algebraic by the same separation argument: if \(\alpha\) were nonalgebraic, the affine hulls of the nested algebraic family \(C\cap V\cap\{f<s\}\) stabilize on an interval about \(\alpha\) (the semialgebraic integer-valued dimension function changes only at algebraic parameters). If nonempty just above \(\alpha\) but empty at \(\alpha\), the change of nonemptiness would already imply algebraicity. Compute the common hull at an algebraic point of the interval, rationalize its equations and iterate dimension reductions, shrinking about \(\alpha\) each time. This preserves all rational near-optimal points. The strict target at \(\alpha\) cannot meet \(\ri K\), by rational density. Apply the preceding separator certificate to obtain an algebraic proper separator for some \(s>\alpha\), restrict zero generators, and descend in span as before. Thus algebraic-value enumeration and rational attainment testing terminate.

For rational weights with algebraic feature coefficients, expand in a common number-field basis and require rational expanded outputs, as in Corollary~\ref{rat}. Pull back the domain and objective under the algebraic linear readout, preserving quasiconvexity. This completes the rational variants of Theorem~\ref{quasi}. No arbitrary nonconvex semialgebraic objective algorithm or semialgebraicity of the whole moment cone follows.

\section{Sharp scalar-observable and moment-order boundaries}
An algebraic scalar monoid is a set \(D=b+\sum_i\N\alpha_i\subset\R\), with algebraic data. We allow an arbitrary number of hidden integer parameters in this expression. Only the observed scalar and any explicitly permitted real coordinates are used by the support tests and features. This is not a restriction on the number of scalar-valued \emph{features}.

\begin{theorem}[One observed scalar]\label{onescalar}
For finitely many atom components, let \(s\) belong to an algebraic scalar monoid, let \(w\in\R^h\) be arbitrary real coordinates, and allow arbitrary algebraic semialgebraic admission \((s,w)\in S\) and algebraic semialgebraic feature maps \(\Phi(s,w)\). Independent semialgebraic generator sets are also allowed. The actual conic hull of these generators admits exact convex semialgebraic feasibility and the full real-weight quasiconvex optimization conclusions of Theorem~\ref{quasi}. In particular finite infima are algebraic and exactly computable, and attainment is decidable. No degree or trace bound is needed. A constant mass feature gives the corresponding actual probability problem.
\end{theorem}

\begin{proof}
We establish the interfaces used in Theorem~\ref{family}: effective span and closed-cone membership, effective semialgebraic inner coverage of the closure, algebraic separator transfer, linear-projection stability, and exact exposed-zero restriction. We give the extra argument needed for algebraicity of the endpoint in the dense case.

\paragraph{Scalar arithmetic.}
All scalar monoids lie in a computable common real number field \(E\). Membership of an algebraic scalar in one such monoid is decidable: expand the defining linear equality over a common number-field basis, obtaining a rational integer linear feasibility problem. This also yields hidden integer witnesses. Discard zero generators. If all generators have one sign, the set is locally finite in its unbounded half-line (or is a singleton), and its intersection with bounded intervals can be enumerated by bounding each nonnegative integer parameter. If both signs occur and all ratios are rational, the set is an affine lattice: after scaling to relatively prime integer generators, any signed representation can be made nonnegative by adding zero relations between generators of opposite signs. Otherwise there is an opposite-sign pair with irrational ratio, and its nonnegative integer combinations are dense in \(\R\): use density of irrational rotation on the circle with arbitrarily large positive first parameter, then subtract a nonnegative integer multiple of the second magnitude. Thus the original monoid is dense in \(\R\), while remaining contained in \(E\).

\paragraph{Discrete scalar sets.}
For a component define the semialgebraic normalized nonzero direction relation
\[
 U(s)=\{\Phi(s,w)/\norm{\Phi(s,w)}:(s,w)\in S,\ \Phi(s,w)\ne0\}.
\]
For a locally finite monoid include the closures of \(U(s)\) for its actual parameters \(s\) in a growing bounded interval. Include also the real-parameter tail direction sets, computed by QE: on each unbounded end of the monoid's coarse domain, \(u\) is a tail direction if every neighborhood of \(u\) intersects \(U(s)\) for arbitrarily distant real \(s\) on that end. These are exact limits along the monoid itself. Indeed the parameter set of a semialgebraic neighborhood test, if unbounded along that end, contains an entire tail interval, and the monoid visits arbitrarily distant points. Thus the compact closure of all actual normalized directions is the union of these tail pieces and all individual fiber closures. Empty fibers cause no difficulty.

For a real functional \(\ell\), let
\[
 B(\ell)=\{s:\exists w\ ((s,w)\in S,\ \ell\Phi(s,w)<0)\},
\]
restricting \(s\) to the coarse domain of the monoid. If this bad set avoids a locally finite monoid, it is bounded; otherwise its one-dimensional semialgebraicity supplies a forbidden tail interval. For fixed integer bound \(R\), the conditions of nonnegativity at all real parameters outside \([-R,R]\) and at the finitely many monoid parameters inside it are semialgebraic in \(\ell\). These are finite real positivity certificates as in Theorem~\ref{family}. For algebraic \(\ell\), QE and finite arithmetic enumeration decide positivity exactly (unbounded bad intervals on an admitted unbounded end fail). Singletons and affine lattices are included.

\paragraph{Dense scalar sets.}
If \(D\) is dense, use cylindrical semialgebraic cells for the relation \(\{(s,u):u\in U(s)\}\), with \(s\) first. On every cell projecting onto an interval, points with \(s\in D\) are dense in the cell, by the continuous graph/sector parametrizations over the base. On cells projecting onto an algebraic singleton, retain the cell exactly when that parameter belongs to \(D\). Thus the closure of the actual normalized directions is the finite union of the closures of the projections of retained cells onto the direction coordinate. It is semialgebraic and computable by QE.

Positivity on a dense monoid is equivalent to \(B(\ell)\) being finite and disjoint from \(D\). For algebraic \(\ell\) this is decidable by QE and scalar membership. To transfer real separators to algebraic ones, consider any algebraic semialgebraic candidate space of separator variables, imposing that all dense bad sets be finite. At a real witness satisfying positivity, choose its connected analytic semialgebraic stratum on which the finitely many ordered bad-point functions are analytic algebraic functions. Such a finite stratification follows from semialgebraic analytic cell decomposition \cite{bcr}. Functions constant on this stratum already avoid their respective monoids. For every nonconstant function the differential is nonzero on a dense open subset. In any nonempty relatively open algebraic semialgebraic subset of this stratum, choose an algebraic point in such a chart and a rational chart direction transversal to all these differentials. On a small interval the resulting analytic semialgebraic curve has nonconstant bad-point functions \(r_i(t)\).

Each \(r_i\) satisfies an irreducible equation \(P_i(t,r_i(t))=0\) over a common number field \(F\supset E\), enlarging \(F\) to include the finitely many chart and polynomial coefficients before factoring. For \(z\in E\), \(P_i(t,z)\) cannot be identically zero in \(t\); that would give factor \(Z-z\) and a constant function. Choose algebraic \(t\) in this interval with \([F(t):F]>\max_i\deg_t P_i\). Such parameters exist in every interval, for example rational affine transforms of \(2^{1/p}\) for sufficiently large primes \(p\), since their degrees over \(F\) are at least \(p/[F:\Q]\). Then \(r_i(t)\notin E\) for every nonconstant bad-point function, so all avoid their monoids. The resulting separator variables are algebraic. This proves algebraic transfer even inside any nonempty relatively open algebraic semialgebraic subset of the witness stratum. For discrete components, conjoin the finite positivity certificates chosen at the original witness; for independent semialgebraic sets conjoin direct QE positivity.

\paragraph{Closure and actual decisions.}
Let \(A_0\) be the compact closure of the normalized actual directions in the finite union of components. Enumerate the closed convex cones generated by all dense direction sets, all discrete tail sets, and the discrete fiber closures in growing bounded parameter intervals; include normalized directions from any extra semialgebraic sets. Each cone is computable semialgebraic by conic Carath\'eodory and QE. If none ever contains a line, then \(0\notin\operatorname{conv}A_0\): a finite combination of nonzero directions summing to zero would supply a line in a finite piece. Compactness then makes \(\cone A_0\) closed, and every point is covered by some piece. If a line is detected, choose an algebraic direction in it, project along its span, recurse in lower output dimension and lift the resulting pieces, as in (Q). This is exact since the detected line is in the lineality of the closed cone. Feature projections preserve this scalar model. Algebraic closed-cone membership follows by dovetailing this enumeration with strict algebraic separation using the positivity checks above. Span is effective by enumerating independent algebraic actual outputs and checking universal containment via both signs of the orthogonal linear equations.

Exposed zero restrictions are simply \(S\cap\{\ell\Phi=0\}\), preserving the same scalar model. Actual convex feasibility thus follows by the facial iteration used for Theorem~\ref{main}: enumerate finite tuples of hidden integer parameters and use QE for real fibers and weights, dovetailing proper algebraic weak separators when the target misses the relative interior. Proper restriction decreases span. All finite feasible witnesses have algebraic real variables and weights. The recession and radial-tangent quotient certificates of Theorem~\ref{family} apply with the interfaces just established, giving exact weak and strict comparison to algebraic thresholds and unboundedness decisions.

Finally suppose a finite infimum \(a\) is not algebraic. If the strict sublevel \(f<a\) in the current span is empty, the infimum of the entire corresponding semialgebraic domain is \(a\), a contradiction. Otherwise separate that strict sublevel weakly from the actual cone. Make candidate space of \((\ell,s)\) consisting of proper functionals nonpositive on \(f<s\), with all dense bad sets finite, conjoining the discrete positivity certificates at the witness \((\ell,a)\). It is algebraic semialgebraic. The analytic witness stratum projects onto a semialgebraic subset of the threshold line containing the nonalgebraic \(a\), hence containing an interval about it. Restrict to a nonempty relatively open part with threshold \(s>r>a\) for some rational \(r\) in that interval. The avoidance argument gives an algebraic positive separator and threshold there. Its exposed zero restriction preserves every feasible point with \(f<s\) and thus preserves the infimum, while strictly lowering span. Finite descent contradicts nonalgebraicity. Enumerating algebraic values with the two comparisons now isolates the finite infimum; its attainment is exact convex feasibility at that value.
\end{proof}

\begin{theorem}[Two dense observables: exact degree-three boundary]\label{twoscalar}
Suppose the observed pair has jointly dense image in \(\R^2\), described as an algebraic affine image of a semilinear hidden integer set. Independent dense scalar monoids are a special case. Permit arbitrary additional real coordinates and algebraic affine admission constraints on the observed pair and those coordinates. For polynomial features of ordinary total degree at most three, the real-weight exact convex and quasiconvex conclusions of Theorem~\ref{onescalar} remain valid. Finite unions of these components and one-scalar components are allowed. Degree four already makes actual affine feasibility recursively enumerable complete, as in Theorem~\ref{scalarhard} below.
\end{theorem}
\begin{proof}
Let \(A\) be the affine admission space. If its projection onto the observed plane is full, actual atoms are dense in \(A\): lift small observed approximations through an affine right inverse, retaining the free real kernel coordinates. Polynomial continuity makes the closed projected feature cone semialgebraic by QE on the whole affine space. Positivity of a functional is equivalent to global nonnegativity of its polynomial pullback to \(A\). In unrestricted affine coordinates, a globally nonnegative cubic has zero degree-three part by odd scaling, so every such pullback is quadratic at most. Its quadratic part is positive semidefinite; the linear term annihilates its kernel, and completing the square gives empty or affine zero set. Exact exposed restrictions therefore remain affine until the observed projection drops dimension.

If the projection is a point, membership of the observed pair follows by rationalizing the linear equations over a number-field basis and integer linear feasibility, and the remaining real fiber is semialgebraic. If it is a line, choose one of its coordinates as scalar parameter. Substitute the hidden affine integer parametrization into its algebraic linear equation and expand over a common number-field basis. The resulting rational integer linear system has an effective semilinear solution description (integer polyhedron decomposition). On each of its finitely many affine monoids, the chosen observed scalar is precisely an algebraic scalar monoid, the second coordinate is affine in it, and the remaining real coordinates can be parametrized by an affine section and unrestricted kernel variables. This is Theorem~\ref{onescalar}. All subsequent zero restrictions stay in its class. Thus finite unions possess the same closure, positivity-transfer and exact zero-restriction interfaces; the previous argument, including avoidance for the scalar components, gives all asserted conclusions.
\end{proof}

\begin{theorem}[Two dense observables: fixed graph and quartic hardness]\label{scalarhard}
There are two fixed dense algebraic scalar monoids \(X,Y_0\), a fixed algebraic quadratic polynomial \(H\), and a fixed real algebraic number \(\beta\), such that, for the single varying integer \(N\), admission on
\[
         x\in X,\quad y\in N\beta+Y_0,\quad y=H(x)
\]
is recursively enumerable complete. Equivalently actual probability feasibility on the unrestricted jointly dense raw product \(X\times(N\beta+Y_0)\), with fixed degree-at-most-four features \(1,(y-H(x))^2\) and fixed affine target \((1,0)\), is recursively enumerable complete. The two raw observed coordinates are dense algebraic real outputs of independent integer monoids, not ordinary integer decision variables.
\end{theorem}
\begin{proof}
Use the fixed universal quadratic arithmetic system \(Q_j(n)=0\) from Section~2, with \(n_1=N\), all arithmetic \(n_i\in\N\), \(1\le i\le k\). Add a free dummy \(m\in\N\). Set \(e_i=3^i\), \(E_0=e_{k+1}\), and take \(\gamma=2^{1/D}\), where the fixed degree \(D\) will be chosen large. Let
\[
 X=\left\{\sum_{i=1}^k n_i\gamma^{e_i}-m\gamma^{e_{k+1}}\right\}.
\]
The two opposite-sign generators \(\gamma^{e_1}\) and \(-\gamma^{e_{k+1}}\) have irrational ratio for \(D>E_0\), by Eisenstein independence, so \(X\) is dense.

Choose distinct slots \(E_j,E_*\) that are positive multiples of \(5E_0\), and then \(D>\max(E_j,E_*)+2E_0\). Write \(X(T)=\sum_i n_iT^{e_i}-mT^{e_{k+1}}\). For each monomial \(n^p\) of degree \(d\le2\), put \(u_p=\sum_i p_i e_i\) and \(b_p=d!/\prod_i p_i!\). Uniqueness of base-three digits gives coefficient \(b_p n^p\) at exponent \(u_p\) in \(X(T)^d\), with no dummy contribution. Write \(Q_j(n)=\sum_p c_{jp} n^p\). Define the fixed scalar quadratic
\[
 H(s)=\sum_{j,p}\frac{2c_{jp}}{b_p}\gamma^{E_j-u_p}s^{|p|}
                     +\gamma^{E_*-e_1}s .
\]
All coefficients in its formal expression in powers of \(\gamma\) are integral. After substituting \(X(\gamma)\), the exponents from block \(j\) lie between \(E_j-2E_0\) and \(E_j+2E_0\), disjoint from all other blocks; the input block is separate as well. All exponents are nonnegative and below \(D\). Thus the basis coefficient of \(H(x)\) at slot \(E_j\) is exactly \(2Q_j(n)\), and at \(E_*\) it is \(n_1\). Take
\[
 Y_0=\sum_{0\le r<D,\ r\notin\{E_j,E_*\}}\Z\gamma^r,
 \qquad \beta=\gamma^{E_*}.
\]
This is a scalar monoid by using both signs of each generator, and is dense since it contains \(\Z+\gamma\Z\). The field basis independence now gives \(H(x)\in N\beta+Y_0\) exactly when \(Q_j(n)=0\) for all \(j\) and \(n_1=N\). Conversely any arithmetic witness yields the point by taking the dummy zero and using signed generators for the other integral coefficients of \(H(x)\). This proves the fixed graph reduction and recursive enumerability by exact algebraic equality. The squared residual is pointwise nonnegative, so its zero expectation under actual mass one is equivalent to existence of a graph atom. The fixed quartic feasibility claim follows.
\end{proof}

Theorems~\ref{onescalar}--\ref{scalarhard} give two precise sharp boundaries: for general semialgebraic admission/features one observed scalar is decidable while two dense observed scalars suffice for undecidability; for unrestricted jointly dense raw pairs with affine real fibers, ordinary polynomial feature degree three is decidable and degree four already fails. Neither assertion settles unrestricted pointed inhomogeneous cubic moments of general integer vectors.

\section{The sharp degree boundary for full number-field lattices}
The dimension restriction in Theorem~\ref{twoscalar} is unnecessary for a different natural class of dense arithmetic supports. Here all arithmetic coordinates must have full additive lattices in one common real-embedded field, rather than arbitrary monoid images.

\begin{theorem}[Full field-lattice optimization at degree three]\label{fieldlattice}
Let \(K\subset\R\) be an effectively specified number field of degree at least two. For each arithmetic coordinate let \(\Lambda_i\subset K\) be a full additive \(\Z\)-lattice (of rank \([K:\Q]\)), with an optional algebraic translate \(b_i\). Admit atoms \((x,w)\) with \(x_i\in b_i+\Lambda_i\), arbitrary free real coordinates \(w\), and an arbitrary algebraic affine support constraint. For algebraic polynomial feature maps of degree at most three, in arbitrary observed dimension, exact actual convex feasibility and all real-weight quasiconvex optimization conclusions of Theorem~\ref{quasi} hold. Finite unions of components are allowed (fields may differ between components). There is no trace bound. At degree four the analogous problem is undecidable, even for a single fixed lattice, feature and affine input family as below.
\end{theorem}
\begin{proof}
Let \(A\) be an affine support, and put \(x=b+z\). Eliminate the free real coordinates from its affine equations by linear algebra, obtaining algebraic affine equations \(Cz=e\). Choose a finite extension of \(K\) containing their coefficients and expand over a \(K\)-basis. For \(z\in K^d\) the equations are equivalent to \(Bz=f\) over \(K\). To find an exact lattice point, substitute the given integer basis of each \(\Lambda_i\) and expand the equations over a rational basis of \(K\). Integer linear algebra decides the resulting rational affine integer equations and yields a point \(z_0\) if there is one. Otherwise this atom component is empty.

Write \(W=\ker_K B\). Choose an integral multiple \(c\mathcal O_K\) contained in every \(\Lambda_i\), where \(\mathcal O_K\) is the ring of integers; this is possible by full rank. Scale a \(K\)-basis \(v_1,\ldots,v_r\) of \(W\) by suitable nonzero integers so that its entries lie in \(c\mathcal O_K\). Then
\[
       z_0+\sum_{j=1}^r a_j v_j,\qquad a_j\in\mathcal O_K,
\]
are all exact lattice solutions. Since \(K\) has degree at least two, \(\mathcal O_K\) contains 1 and a real irrational algebraic integer, and their signed integer span is dense in \(\R\). The basis vectors remain real linearly independent. Hence the closure of the exact lattice solutions is precisely \(z_0+\Span_\R W\), with the reverse inclusion following from the equations. The original real projected affine equations hold on that flat, since they are linear combinations, over the extension field, of the expanded equations. Lift observed approximations through an algebraic affine section of the original real fiber equations and keep its free kernel coordinates fixed. This proves that the actual support is dense in the effectively computable affine space
\[
          A'=A\cap\{x-b\in z_0+\Span_\R W\}.
\]
In particular density is an exact consequence of the arithmetic equations, not an assumption that all of \(A\) is densely sampled.

Polynomial continuity gives the closed cone as the closure of the cone generated by the finite union of real feature images of these \(A'\). This is effectively semialgebraic by QE and conic Carath\'eodory. Functional positivity on each actual component is equivalent to global nonnegativity of its polynomial pullback on \(A'\), a QE condition on even real coefficients, giving algebraic separator transfer. A globally nonnegative polynomial of degree at most three on a real affine space has zero homogeneous cubic part by odd scaling, so is quadratic at most. Complete the positive-semidefinite square (the linear term annihilates the quadratic kernel). Its zero locus is empty or affine. Enforce that affine locus in the original support and repeat the field-basis argument. Every proper exposed restriction thus preserves the exact class; linear feature projections also preserve it. The effective span is computed from the real images. Finite actual witness searches enumerate integer coefficients of lattice atoms and use QE for weights and free real variables. These are precisely the interfaces used in Theorems~\ref{main} and~\ref{family}, including the finite real positivity certificate for algebraicity of endpoints. Their facial descent and nested-family algorithms give all the stated conclusions.
\end{proof}

\begin{theorem}[Fixed quartic hardness for every full additive lattice]\label{fieldhard}
For every such fixed \(K\) and every fixed full additive lattice \(\Lambda\subset K\), there is a fixed rational polynomial feature \(g\) of degree at most four, in finitely many coordinates lying in \(\Lambda\), and a family of affine admission equations with only one varying integer input pin, for which actual probability feasibility with \(\mathbb E g=0\) is recursively enumerable complete. No inequalities or curved support tests are used. Thus the boundary in Theorem~\ref{fieldlattice} is sharp for every fixed full lattice.
\end{theorem}
\begin{proof}
We use the published theorem of Alp\"oge, Bhargava, Ho and Shnidman \cite[Corollary~1.2]{abhs}: \(\Z\) is Diophantine in \(\mathcal O_K\) for every number field \(K\). This is a result about rings of integers, not Hilbert's tenth problem over the fields themselves. Take one fixed universal DPRM polynomial system on nonnegative integers, replacing every nonnegative unknown by a sum of four signed integer squares (Lagrange's four-square theorem). This yields an equivalent signed-integer polynomial system. Attach a fixed Diophantine definition of integer membership to each of its signed arithmetic unknowns. With the integer input \(a=N\), solvability over \(\mathcal O_K\) is then exactly the universal predicate. Quadratize the fixed resulting system using addition and multiplication gates and constant variables; all gate equations have rational coefficients, with constants fixed by algebraic affine pins.

First suppose the atom domain is an order \(R\subseteq\mathcal O_K\). Choose a positive integer \(c\) with \(c\mathcal O_K\subseteq R\), and an integral basis \(\omega_i\) of \(\mathcal O_K\). Encode each variable \(x\in\mathcal O_K\) by \(v_x\in R\) and auxiliary \(r_{xi}\in R\) subject to the fixed affine equality
\[
                v_x=\sum_i(c\omega_i)r_{xi}.
\]
This gives exactly \(v_x=cx\), \(x\in\mathcal O_K\): each product \(\omega_i r_{xi}\) is integral, and integer coefficients in the integral basis give every integral element. Scaled addition and product gates are \(v_x+v_y=v_z\) and \(v_xv_y=cv_z\); constants are fixed affine pins. The input pin is \(v_a=cN\). The sum of squared gate residuals is a fixed rational polynomial \(g\) of degree at most four. At the given real embedding it is nonnegative, and actual probability mass one with zero expectation exists exactly when some solution atom exists. Recursive enumerability follows by integer basis enumeration and exact algebraic equality.

Finally for an arbitrary full additive lattice \(\Lambda\), its multiplier ring
\[
             R_\Lambda=\{a\in K:a\Lambda\subseteq\Lambda\}
\]
is an order. It contains 1 and \(m\mathcal O_K\) for a positive integer \(m\) by commensurability; its elements are integral because their multiplication matrices on a full lattice have integral characteristic polynomials. Let \(\lambda_i\) be a lattice basis and choose a nonzero ordinary integer \(c_0\in\Lambda\), possible by full rank. Encode any order variable \(a\in R_\Lambda\) by \(u_0,u_i\in\Lambda\) with fixed affine equations
\[
                    c_0u_i=\lambda_i u_0 .
\]
These enforce precisely \(a=u_0/c_0\in R_\Lambda\), and every such \(a\) lifts because \(a\lambda_i\) and \(ac_0\) belong to \(\Lambda\). Use this encoding for each coordinate of the preceding order construction. Substitute \(u_0/c_0\) in its rational quartic feature and its affine constraints, including the input pin. All polynomial coefficients stay rational, all additional admission constraints affine algebraic, and exact solution atoms correspond both ways. This proves the claim for every full additive lattice.
\end{proof}

These two results apply in arbitrary dimension over a common nontrivial real-embedded field. They do not apply to ordinary nonnegative integer orthants, nor to partial lattices that need not be full in a common field. The arithmetic undecidability input is the prior theorem \cite{abhs}; the new boundary concerns actual moment optimization over these dense arithmetic supports.

\section{The geometry of atom admission}
We now separate the role of the atom admission set from the ordinary degree of the measured features. The resulting degree boundaries concern arithmetic images; a bounded observed image need not give a bound on its hidden integer parameters.

\begin{theorem}[Polyhedral versus curved convex admission]\label{admission}
In the jointly dense two-observable class of Theorem~\ref{twoscalar} and the common full-field-lattice class of Theorem~\ref{fieldlattice}, the following exact convex-feasibility and real-weight quasiconvex optimization algorithms hold, with arbitrary real ancillary coordinates:
\begin{enumerate}
\item arbitrary algebraic polyhedral atom admission, including strict inequalities, and polynomial features of ordinary degree at most three;
\item arbitrary convex algebraic semialgebraic atom admission and affine features.
\end{enumerate}
Both degree bounds are sharp: degree four already fails with affine admission, while degree two fails with a single convex quadratic admission inequality, as proved below. No trace cap or target/objective continuity assumption is imposed in the positive statements.
\end{theorem}
\begin{proof}
In the field-lattice class, compute the affine hull \(A\) of the current convex admission set. The exact lattice-affine density procedure in Theorem~\ref{fieldlattice} gives empty actual support or an affine space \(A'\subseteq A\) in which the raw lattice/real points in \(A\) are dense. In the latter case, intersect admission with \(A'\), preserving all actual points. If \(A'\ne A\), compute the new affine hull and repeat, decreasing dimension. At stabilization raw points are dense in the current affine hull. The relative interior of a nonempty convex admission set is open there and dense in the set, so actual admitted points are dense in it. This preprocessing is valid after any subsequent affine admission restriction.

For the jointly dense observed pair, if the affine hull projects onto the full observed plane, lift small approximations of observed points through a fixed affine section, retaining the free real kernel coordinates, to obtain the same density conclusion. If the affine hull projects to a line or point, rationalize the hidden integer equations exactly as in Theorem~\ref{twoscalar}; subsequent constraints are handled by the one-scalar or semialgebraic generator algorithms. This does not assume density of a lower-dimensional arithmetic slice.

The closed feature cone of a dense component is therefore computed from its continuous semialgebraic image, and positivity is exactly a QE test on the retained admission set, giving finite real separator certificates. For affine features, exposed zero restrictions are affine equations and preserve convex admission. For degree at most three on a polyhedron, let \(F\) range over the faces of its closure whose relative interiors are admitted. These finitely many relative interiors cover the polyhedron: every original strict inequality is either identically active or strict throughout such a relative interior. (Replacing strict inequalities by weak gives the closure, by mixing toward a feasible point.) A polynomial \(q\) of degree at most three nonnegative on \(\ri F\) has convex zero set there. Indeed the line through two distinct zeros has a nonnegative restriction on neighborhoods of both zeros, giving two roots of multiplicity at least two unless that restriction vanishes identically. The degree bound forces the latter. If the zero set is nonempty, its affine hull has a relatively open subset on which \(q=0\); polynomial identity makes \(q\) vanish on that whole affine hull. Thus the exact zero set in \(\ri F\) is that relative interior intersected with an algebraic affine subspace, computed by QE. The zero restrictions are finitely many algebraic polyhedral pieces, to which the preceding density preprocessing applies. This argument does not require the cubic leading part to vanish on a pointed polyhedron.

Consequently proper facial restriction and linear feature projection preserve the given classes. Finite-union closure coverage and algebraic transfer use the same scalar-component and semialgebraic pieces as Theorems~\ref{onescalar}--\ref{twoscalar}. Actual convex feasibility by facial descent and the nested-family algorithm now prove the two claims. Degree-four failure is included by Theorems~\ref{scalarhard} and~\ref{fieldhard}. The constructions below establish the asserted curved-admission boundary.
\end{proof}

\subsection{All signed additive lattices with affine admission}
The full common-field hypothesis is not needed for the affine-admission degree boundary, although the simpler direct density proof uses it.

\begin{theorem}[Arbitrary additive lattice boundary]\label{arbitrarylattice}
For arbitrary finitely generated algebraic additive groups in the observed coordinates (with optional translates), arbitrary affine admission and unrestricted real ancillary coordinates, the ordinary degree-three exact real-weight convex and quasiconvex optimization theory holds. For every fixed nonzero such group \(\Lambda\subset\R\), a fixed rational quartic feature on finitely many \(\Lambda\)-valued coordinates, with fixed affine admission except one varying input pin, has recursively enumerable complete actual affine moment feasibility.
\end{theorem}
\begin{proof}
For the positive part, expand each additive group in an integer basis, allowing signed integer parameters. Pull back the affine support and polynomial features. Eliminating the real variables from the affine equations and expanding the remaining equations over a number-field basis yields a rational affine integer system; integer linear algebra parametrizes its signed integer solutions, and an algebraic affine section parametrizes the real fibers. Thus we reduce to unrestricted signed integer parameters \(n\) and unrestricted real coordinates \(w\), with features of degree at most three.

As in the signed-lattice argument of Theorem~\ref{higher}, the span of the homogeneous cubic values lies in closed-cone lineality: scale both signs of every real direction, rounding signed integer coordinates and taking real coordinates exactly. Projecting removes cubic terms. The mixed integer/continuous quadratic inner-cone enumeration in the proof of Theorem~\ref{main} covers this closure (split signs into orthants), so its inverse images cover the original closure. Any positive functional annihilates the cubic span. Its quadratic pullback on \((n,w)\), nonnegative on the whole signed/real domain, has positive-semidefinite joint quadratic part by scaling and rounding. Complete the continuous square: if the block on \(w\) is \(B\succeq0\), its kernel annihilates cross terms by joint positive semidefiniteness and annihilates the linear \(w\)-term by nonnegativity along kernel lines. An algebraic generalized inverse gives an affine stationary choice \(w_*(n)\), and
\[
       q(n,w)=q_*(n)+(w-w_*(n))^TB(w-w_*(n)).
\]
Positivity reduces exactly to \(q_*\ge0\) on signed integers, including real separator transfer. For clarity the finite certificate can use the entries of the generalized inverse as extra real variables, the polynomial identities for completion of squares, and the finite signed quadratic certificate from Appendix~A; the identity and positive-semidefinite conditions certify the same reduction even for real coefficients. The parity argument of Theorem~\ref{higher} makes integer zeros finitely many signed affine lattice cosets. Real zeros over these satisfy \(w\in w_*(n)+\ker B\), so exact exposed restrictions remain in the same class. The earlier closure, actual and nested-family algorithms apply.

For hardness, choose a number field containing \(\Lambda\) and define its multiplier ring \(R=\{a:a\Lambda\subseteq\Lambda\}\) inside that field. Multiplication on a nonzero lattice element injects the additive group of \(R\) into \(\Lambda\); every multiplier is integral by the characteristic polynomial of its integer matrix on the lattice. Its rational span is a finite-dimensional domain, hence a field \(F\), and \(R\) is an order in \(F\). (Multiplication injects \(R\) into a finite-rank free abelian group, so it has a full integer lattice basis in its rational span.)

Choose any nonzero \(\lambda_0\in\Lambda\) and lattice basis \(\lambda_i\). Encode an order variable \(a\in R\) exactly by \(u_0,u_i\in\Lambda\) with affine constraints \(\lambda_0u_i=\lambda_i u_0\); then \(a=u_0/\lambda_0\) and conversely every \(a\) lifts. Use the order arithmetic from the proof of Theorem~\ref{fieldhard} over \(F\) (if \(F=\Q\), use signed integer DPRM directly). If its product residual is \(a_xa_y-c a_z\), substitute the primary coordinates \(u_x,u_y,u_z\) and a single coordinate \(u_{\rm one}\) fixed by affine admission to \(\lambda_0\). The equivalent residual \(u_xu_y-c u_{\rm one}u_z\) has rational coefficients. Addition constraints, constant pins, integer-definability wiring and the single input pin all scale by the fixed \(\lambda_0\); affine equations remain affine. Sum the squared gate residuals. The fixed rational quartic feature is nonnegative and has zero actual mass-one expectation exactly on solving atoms, giving the claimed reduction.
\end{proof}

\subsection{One curved inequality already suffices}
The next theorem uses ONLY the observed scalar graph of Theorem~\ref{scalarhard}. Its compact negative examples do not rely on divergent physical trace.

\begin{theorem}[Compact convex admission, attained binary values]\label{compactbinary}
There are fixed independent dense algebraic scalar monoids \(X,Y_0\) and a fixed translate vector \(\beta\), a fixed compact convex physical support described by affine equations, box constraints and just one convex quadratic inequality, fixed affine constraints on ordinary first and second moments, and a fixed linear moment objective, such that the exact optimal value on \(X\times(N\beta+Y_0)\) with free real ancillary coordinates is either 0 or 1, always attained. The positive-value test is recursively enumerable complete. Hence even uniform additive approximation of the value to error less than \(1/2\) is impossible. All physical coordinates are uniformly bounded.
\end{theorem}
\begin{proof}
In the fixed graph construction, the free dummy coefficient can be chosen as the floor of the sum of the arithmetic terms divided by \(\gamma^{e_{k+1}}\), putting every YES witness in \(0\le x<\gamma^{e_{k+1}}\) without changing selected coefficients. Choose the sign of \(y\) and its monoid so that \(H(x)=ax^2+bx+c\) is convex, with \(a>0\) (the separated slots of a genuine quadratic gate give a nonzero quadratic coefficient). Fix rational boxes containing all these graph witnesses and \((0,y)\) with \(|y-c|<1\). Add free real \(z\in[0,1]\), \(r,p,u\) with
\[
       |r|\le M(1-z),\qquad p=\sqrt a\,x,quad
       u=y-bx-c+r,\qquad p^2\le u
\]
for fixed rational \(M>1\). All but the last inequality are affine constraints or pairs of affine constraints. Enlarge the fixed boxes to bound these auxiliaries. Require mass one and
\[
                    \mathbb E(z-z^2)=0,\qquad \mathbb E(u-p^2)=0.
\]
Both gaps are nonnegative on admitted atoms, so every feasible atom satisfies \(z\in\{0,1\}\), \(u=p^2\). If \(z=1\), then \(r=0\) and the original graph equality follows. Conversely every bounded graph witness gives an actual \(z=1\) atom. For every input a \(z=0\) atom exists: take \(x=0\in X\), choose \(y\) in the translated dense monoid with \(|y-c|<1\), and put \(r=c-y\), \(p=u=0\). Thus maximizing the linear objective \(\mathbb E z\) gives precisely the stated attained values. Hidden integer coefficient magnitudes need not be bounded.

For the corresponding known-zero attainment example, omit selector and slack, use the fixed compact epigraph itself, and minimize \(\mathbb E[y-H(x)]\). Raw density and the nonempty interior of the epigraph slice give approximating atoms for every input, so the infimum is zero; graph equality is necessary and sufficient for attainment. The constant-gap conclusion above is stronger for value approximation.
\end{proof}

There is also a single-inequality degree-two negative in the full-lattice class, in arbitrary observed dimension. Use the scaled arithmetic gates in Theorem~\ref{fieldhard} (including its arbitrary-lattice encoding if desired). Replace each product equation \(v_xv_y=cv_z\) by affine wiring
\[
 s_+=v_x+v_y,\quad s_-=v_x-v_y,\quad t_+-t_-=4cv_z
\]
and two square gates \(t_+=s_+^2,t_-=s_-^2\); all new order variables lie in the same scaled integer ring when the gates hold. The remaining nonlinear residuals are \(e_j=s_j^2-t_j\), which belong to the selected field \(K\) on every raw lattice atom. Choose fixed positive algebraic \(\gamma_j\) linearly independent over \(K\) (powers of a positive prime-degree radical with extension degree larger than the number of gates suffice). The single convex quadratic admission inequality \(G=\sum_j\gamma_j e_j\le0\), together with mass one and \(\mathbb E G=0\), enforces every square gate at every feasible atom, by positivity of \(-G\) and field independence. The affine inputs and target therefore give the same recursively enumerable complete feasibility. This also works for ordinary signed integers via signed DPRM directly (split signed coordinates into differences of nonnegative coordinates if desired). With a finite list of separate rational convex square inequalities the independent weights are unnecessary.

\subsection{Compact universal values with three observed scalars}
\begin{theorem}[Every right-c.e. value from a linear moment objective]\label{compactrightce}
There are three fixed independently dense algebraic scalar monoids (one translated by a single varying integer input), one fixed compact convex physical support with a single convex quadratic epigraph inequality, a fixed affine target in ordinary degree-two moments, and a fixed linear objective such that every right-c.e. real in \([0,1]\) occurs as an exact infimum. Every instance is feasible; attainment holds exactly when its associated computably enumerable list contains its infimum. In particular noncomputable transcendental values occur with all physical coordinates uniformly bounded.
\end{theorem}
\begin{proof}
Put \(F=\mathbb Q(\sqrt2)\), \(O=\mathbb Z[\sqrt2]\), and consider the dense computable alphabet
\[
       \{a-\sqrt2 b:a,b\in\N,\quad 0\le a-\sqrt2b\le1\}.
\]
Every right-c.e. real in \([0,1]\) is the infimum of a nonempty c.e. list of its values: approximate a decreasing computable rational upper sequence by alphabet values slightly above it, and include 1. Fix a universal c.e. predicate \(R(N,a,b)\) for such pairs, filtered by exact alphabet admissibility and including \((1,0)\) for every input. Quadratize its fixed DPRM definition over nonnegative integers, as in Section~2.

Use the exponent-slot construction of Theorem~\ref{scalarhard}, now over \(F\), with the same separate negative dummy in \(x\). In addition to the gate and input slots, select an output slot \(E_r\) and a separate unselected bonus block \(E_b\). Choose the degree \(D\) of \(\gamma=2^{1/D}\) to be an odd prime greater than every block bound, so \([F(\gamma):F]=D\). The three observed scalars are independent: \(x=\sum_i n_i\gamma^{e_i}-m\gamma^{e_{k+1}}\) as before, \(r\in O\), and
\[
 y\in N\gamma^{E_*}+\sum_{0\le j<D,\ j\notin\{E_i,E_*,E_r\}}O\gamma^j .
\]
They are each dense (the second monoid contains \(O\)). Start with the gate/input encoder \(H_0(x)\) of Theorem~\ref{scalarhard}. Add the output and bonus terms to obtain
\[
 H(x,r)=H_0(x)+\gamma^{E_r}r-\gamma^{E_r-e_a}x
                   +\sqrt2\,\gamma^{E_r-e_b'}x
                   +L\gamma^{E_b}(x^2+r^2),
\]
where \(e_a,e_b'\) are the arithmetic alphabet-label exponents, not the bonus slot, and \(L>0\) is an integer chosen large enough. All blocks are separated by more than their possible exponent spread and all powers are below \(D\), just as before. The selected coefficients are the twice-gate residuals, the input \(n_1\), and the output \(r-a+\sqrt2 b\); no bonus term enters a selected slot. All remaining coefficients lie in \(O\). The diagonal quadratic coefficients of \(H\) in \(x,r\) are strictly positive by choice of \(L\). Independence of the \(F\)-basis powers therefore proves that graph membership \(y=H(x,r)\) is exactly the c.e. arithmetic predicate with its listed alphabet value \(r\).

The dummy packs every listed graph witness into the same fixed physical \(x\)-interval; \(r\in[0,1]\) already, and \(y\) is bounded by the maximum of the fixed quadratic on that rectangle. Use a fixed closed rational box containing these witnesses, with the one convex inequality \(y\ge H(x,r)\), and target mass one, \(\mathbb E[y-H(x,r)]=0\). Every actual feasible atom lies on the graph. All inputs feasible by the default list value1. Minimize the linear objective \(\mathbb E r\): every feasible expectation is at least the list infimum, Diracs approach it, and equality holds iff the list contains that value. This proves the claimed universal exact values and attainment. The hierarchy reductions of Theorem~\ref{hierarchy} also apply to this list model: use any computable strictly decreasing positive alphabet sequence tending to zero in the TOTAL and FIN constructions, with default1 and exact algebraic comparisons to rational thresholds.
\end{proof}

\paragraph{Rational coefficients and bounded real auxiliaries.}
The compact examples can simultaneously have rational physical support coefficients, rational affine raw-moment targets and rational linear objectives; the fixed dense scalar monoids themselves remain algebraic. For the quadratic graph replace its positive quadratic terms by squares of real affine copies (e.g. \(p=\sqrt A\,x,q=\sqrt C\,r\)) and its linear part by an affine variable \(u\). Then the one nonlinear inequality is \(p^2+q^2\le u\) (omit the second square in the binary example), with the corresponding rational gap expectation. To make every auxiliary affine coefficient rational, take a real primitive element \(\eta\) for their fixed algebraic field, rational companion matrix \(C\) with eigenvector \(v=(1,\eta,\ldots,\eta^{d-1})^T\), and rational interval \((l,h)\) isolating \(\eta\) among real roots. For each scalar \(X\) whose coefficients need replacement (also \(X=1\)), add free real coordinates \(W=(X,w_1,\ldots,w_{d-1})\) and vectors \(R_-,R_+\). Impose the rational linear second-moment identities, with \(M=\mathbb E WW^T\),
\[
 CM=MC^T,\quad CM-lM=\mathbb E R_-R_-^T,\quad
 hM-CM=\mathbb E R_+R_+^T.
\]
The first preserves \(U=\ran M\). On \(U\) the matrix \(M_U^{-1/2}C_U M_U^{1/2}\) is symmetric with spectrum in \([l,h]\) by the automatic positive-semidefinite right sides. It satisfies the companion polynomial, hence equals \(\eta I\). Thus \(\ran M\subseteq\langle v\rangle\), forcing \(W=Xv\) atomwise (including \(M=0\)). Conversely \(W=Xv\), \(R_-=\sqrt{\eta-l}W\), \(R_+=\sqrt{h-\eta}W\) lift each atom. Expand each algebraic coefficient in the rational power basis to replace its affine read through these copies. All added constraints are affine support or affine moment equations except the one fixed convex quadratic inequality. Since the original observed atoms and the displayed linear copies and Gram witnesses are uniformly bounded, fixed rational box constraints on every real auxiliary preserve every constructed lift. The converse holds by the exact atomwise enforcement. This proves the rational compact variants without moving the arithmetic into ordinary bounded integer coordinates.

\section{Ordinary mixed-integer atoms with arbitrary convex admission}
The affine positive result does not in fact require a dense observable lattice. Here and below, mixed-integer means that \(n\in\Z^k\) and the remaining coordinates are real (not that the integer direction is irrationally relaxed). The atom admission set is distinct from the target set in moment coordinates.
\begin{theorem}[Sharp convex-admission degree boundary]\label{convexatoms}
Let there be finitely many algebraic convex semialgebraic atom sets \(C_i\subset\R^{k_i+h_i}\), with \(n\in\Z^{k_i}\) on the first coordinates and unrestricted real remaining coordinates. Let \(\Phi_i\) be arbitrary affine algebraic features, and form their actual finite-combination cone \(K\). There is an effective enumeration of closed semialgebraic subcones covering \(\cl K\), including all its real points. Exact membership of algebraic points in \(\cl K\) and exact actual convex-target feasibility are decidable. For actual moment laws with convex algebraic semialgebraic targets and finite-valued algebraic semialgebraic quasiconvex objectives, exact finite values (as algebraic numbers), infeasibility, unboundedness, attainment and attained algebraic laws are computable. No read bound, recession rationality, or continuity is required.

Degree two already fails: on a fixed relatively open rational convex semialgebraic support of pure ordinary integer atoms, exact affine feasibility of mass-one degree-two moments is recursively enumerable complete. Thus the affine feature bound is sharp even when the negative support is relatively open and convex.
\end{theorem}

\subsection{Affine rationalization and positivity certificates}
We first give the oracle for arbitrary real separating functionals. Project the affine hull of an atom set onto its integer coordinates. Expand the algebraic linear equations of this projected affine hull over a common number-field basis; on integer points they are equivalent rational affine equations. Solve by integer linear algebra and substitute a signed integer lattice parametrization of all their solutions (or discard the impossible component). Intersect the original support with this exact affine restriction and use an algebraic affine section to parametrize the free real coordinates. Repeat if the projected affine hull drops again. At stabilization the integer projection has full affine dimension in the retained integer coordinates; the direction space of the joint affine hull surjects onto these coordinates. All actual atoms are preserved. Convex semialgebraic integer feasibility, including additional affine strict inequalities, is decidable by Khachiyan--Porkolab~\cite{kp}: eliminate the continuous coordinates by real QE, and encode algebraic coefficients using their isolated real roots. This supplies the empty-component test.

Suppose \(q=\ell\Phi\) is nonnegative on actual atoms, where \(\ell\) is an arbitrary REAL functional. Its strict negative set in the admitted \(C\) is convex. If nonempty, it meets \(\ri C\) by mixing a negative point slightly toward a relative-interior point. Its projection onto the integer coordinates is then full-dimensional, by the preceding surjectivity and a relative ball. By hypothesis this projected convex set contains no integer point. The classical lattice-width flatness theorem~\cite{schrijver,flatness} gives a nonzero integer direction \(b\) of bounded width. This also holds for unbounded or nonclosed convex sets: exhaust by compact convex bodies containing a fixed ball, apply the dimension-dependent width bound, and select a repeated integer normal from the finitely many normals bounded by that ball. Hence some integers \(p\le r\) satisfy the real predicate
\[
 \forall z\in C:\quad q(z)<0\ \Longrightarrow\ p\le b\cdot n\le r.
\]
Freeze \(b,p,r\) and impose this predicate by QE in the coefficients of \(\ell\). Check positivity recursively on the finitely many fixed slices \(C\cap\{b\cdot n=j\}\), \(p\le j\le r\), rationalizing their integer affine hulls as above. The integer dimension drops by at least one. At zero dimension, or with empty real strict negative set, universal QE suffices. Thus a finite semialgebraic positivity certificate exists for every REAL positive functional, is sound, and is effectively enumerable. This is useful beyond deciding positivity of already algebraic coefficients: conjunction with additional algebraic semialgebraic restrictions on the functional gives algebraic witnesses by real-closed-field transfer. Separate components by conjoining their certificates.

Compute the feature span by enumerating finite algebraic actual atom lists and checking containment in their span via positivity of both signs of its orthogonal equations. Every real fiber is semialgebraic and has sufficiently many algebraic points for its span, so the search terminates. The exact actual-feasibility argument of Theorem~\ref{main} now applies with this oracle: search for finite actual witnesses by integer enumeration and QE, or for a proper algebraic separator nonnegative on the cone and nonpositive on the convex target. Exposed zero restrictions \(q=0\) are affine equations in the physical atom coordinates, so preserve convex semialgebraic support and reduce the output span. This proves actual feasibility. For full trace-free endpoint algorithms we still need closure coverage after \emph{every} affine feature projection. Two steps supply it.

\subsection{Relatively open support: eliminating invisible recession}
Suppose first that the admitted \(C\) is relatively open. Project away ancillary coordinates to
\[
 S=\{(n,y): (n,w)\in C,\ y=\Phi(n,w)\}.
\]
This is relatively open convex and semialgebraic, with full-dimensional integer projection after rationalization. The actual atom image is \(Y=\{y:(n,y)\in S,\ n\in\Z^k\}\). Let \(D=\operatorname{rec}(\cl S)\cap(\R^k\times\{0\})\). If nonzero, compute its saturated annihilator lattice
\[
 L_0=\{b\in\Z^k:b\cdot d_n=0\ \text{for all }(d_n,0)\in D\}.
\]
An algebraic basis of \(\Span D\), coefficient expansion over a number field, and integer kernel computation give the annihilator. Take a lattice basis for its rows in a matrix \(U\), of rank \(l<k\); saturation gives \(U(\Z^k)=\Z^l\). Replace \(S\) by \(S'=\{(Un,y):(n,y)\in S\}\). We claim that the closure of its actual atom image is unchanged, despite relaxing integer coordinates.

Indeed, one inclusion is immediate. For a point \((Un,y)\in S'\) with \(Un\in\Z^l\), lift to \((n,y)\in S\). Choose \(d=(d_n,0)\) in the relative interior of \(D\) whose integer annihilator is exactly \(L_0\): all additional integer annihilation equations exclude only countably many proper hyperplanes in its span. The closure of the continuous flow \(t d_n\) modulo \(\Z^k\) is the subtorus annihilated by these integer characters (the closed-subgroup character argument used in Appendix~A). Its positive-time closure is the same, by recurrence to identity on the compact torus. Since \(Un\) is integral, there are \(t_j\ge0\) and integer vectors \(n_j\) with \(n_j-n-t_j d_n\to0\). The relative ball about \((n,y)\) in \(S\) translates with the same radius along \(t_jd\), because \(S=\ri\cl S\). A fixed linear right inverse of the integer-coordinate projection on the affine direction space corrects the small integer-coordinate errors while changing \(y\) by \(o(1)\). For large \(j\) the corrected points remain admitted, proving the claim. Only the integer matrix \(U\), not the generic flow direction, must be computed.

Repeat this projection, which preserves relative openness and strictly reduces integer dimension whenever a neutral direction exists. In the resulting support with no such direction,
\[
                  \|n\|\le C_0(1+\|y\|)                         \tag{A1}
\]
for a finite constant \(C_0\): otherwise normalize a sequence from a fixed point of \(\cl S\) by its diverging first-coordinate size, obtaining a nonzero neutral recession direction by convexity. For bounded \(y\), only finitely many integer \(n\) are possible. Thus every bounded-output normalized limit belongs to the closed set of normalized directions of some fixed semialgebraic fiber \(S_n\). This includes approach to the zero output, which itself is not normalized. Unbounded outputs, on division by \(\|y\|\), have subsequential limits in
\[
       B=\{d_y:(d_n,d_y)\in\operatorname{rec}(\cl S),\ \|d_y\|=1\}.
\]
By (A1) this is compact semialgebraic. Every direction of \(B\) is an actual normalized limit: translate an actual anchor by large positive multiples of the recession direction, choose the multiples with integer-coordinate errors tending to zero by simultaneous torus recurrence, and round through the same affine right inverse inside the translated relative ball. If the integer dimension has become zero, simply use the continuous semialgebraic image. The normalized-direction closure of the original atom image is unchanged by replacement with a closure-dense image: approximate each nonzero point sufficiently closely before normalizing. Consequently we have a countable effective cover of the compact normalized set by semialgebraic direction pieces contained in it.

\subsection{General convex support: boundary slices and torus averaging}
We show that every normalized actual output direction of an arbitrary convex admitted support \(C\) is in the normalized-direction closure of the actual atoms of \(\ri C'\), for SOME fixed support \(C'\) obtained by at most \(k\) integer-affine slices (in the current rationalized integer coordinates). Include the empty chain. Take a sequence \(z_j\in C\) of actual atoms, with nonzero output \(y_j\) and \(y_j/\|y_j\|\to a\). If some nonzero integer form \(b\) has bounded \(b\cdot n_j\) on a subsequence, pass to a fixed integer value, restrict to that affine slice, rationalize, and induct on the smaller integer dimension. At dimension zero ordinary relative-interior approximation suffices.

Otherwise \(|b\cdot n_j|\to\infty\) for every nonzero \(b\in\Z^k\). Fix any anchor \(z_0=(n_0,w_0)\in\ri C\) with relative ball radius \(\rho>0\). For any fixed interval \(J\subset(0,1)\) of positive length, consider the points \((1-\lambda)z_j+\lambda z_0\), \(\lambda\in J\). Each has a relative ball of radius \(\lambda\rho\) in \(C\) by convexity. Their first coordinates modulo \(\Z^k\) are asymptotically uniformly distributed on the torus as \(\lambda\) ranges uniformly over \(J\): for a nonzero integer character \(b\), the normalized integral of
\[
                 \exp(2\pi i\lambda\, b\cdot(n_0-n_j))
\]
tends to zero. Trigonometric polynomial approximation of continuous functions on the torus gives weak convergence to Haar measure. In particular choose \(\lambda_j\in J\) having first-coordinate distance to the integer lattice tending to zero. Correct this by the fixed affine right inverse, inside the uniform relative ball. The corrected actual atoms belong to \(\ri C\) and have outputs
\[
           y'_j=(1-\lambda_j)y_j+\lambda_j y_0+o(1).
\]
If \(\|y_j\|\to\infty\), choose any interval \(J\) away from the endpoints; the output direction tends to \(a\). If \(\|y_j\|\to s\in(0,\infty)\), choose an arbitrarily small but FIXED interval \(J=[\epsilon,2\epsilon]\) before taking the sequence limit; the directions approach \(a\) as \(\epsilon\downarrow0\). Finally, if \(\|y_j\|\to0\), choose a fixed anchor with nonzero output direction arbitrarily close to \(a\): approximate one of the original nonzero-output points within \(\ri C\) sufficiently closely, not requiring its anchor integer coordinates. Then take \(J=[1/3,2/3]\); the corrected outputs approach positive multiples of that fixed nonzero output. This avoids rounding at a shrinking scale and gives the desired direction by varying the anchor. Passing to subsequences of output norms exhausts the cases. Thus the normalized-direction claim holds even after projections discarding mass.

Enumerate all such fixed integer slice chains, their rationalizations and relative interiors, and the relatively-open direction streams above. Every component lies in the original support, and the compact normalized-direction set of all actual outputs is covered. For each returned direction piece enumerate its closed conic hull and closures of finite conic sums. If a finite sum contains a nonzero vector and its negative, use certified algebraic lineality exactly as in the proof of Theorem~\ref{main}: quotient the ORIGINAL output map by that span, rerun this algorithm and lift the cones by the inverse image. Output dimension drops strictly. If no lineality is detected, the cone of the compact unit-direction set is pointed, since any opposite pair could be expressed using finitely many covered directions. Its convex hull is compact away from zero, so its cone is closed and equals \(\cl K\). Every point is a finite conic combination of covered directions, hence is enumerated. Dovetail the finite-sum stream with possible quotient recursions. The same argument handles finite unions. This gives the all-real closure coverage; strict separation and the positivity transfer above give the negative membership semidecision.

Together the actual-feasibility oracle, finite real positivity certificates and arbitrary projected closure coverage are precisely the three ingredients of Theorem~\ref{family} and the subsequent algebraicity/isolation proof. They apply here unchanged: every exposed atom restriction remains convex semialgebraic and every radial or recession quotient only changes the affine output map. Thus the full exact quasiconvex conclusions follow, with algebraic real weights (not a general assertion of rational weights in mixed real fibers).

For comparison, simply applying invisible-recession relaxation to a closed support without the integer slices is incorrect. For integer \((n_1,n_2,k)\), take \(k\ge0\), \(|n_1-\sqrt2 n_2-\sqrt3|\le k\) and output \((1,k)\). Relaxing the invisible line \((\sqrt2,1,0)\) leaves integer \(k\) and creates the spurious atom \((1,0)\), while all actual atoms have \(k\ge1\). The boundary-slice argument is what repairs such examples, not a closure identity on all closed supports.

\subsection{Matching strict convex-support hardness}
Fix a universal DPRM system with nonnegative integer unknowns and input \(a\). Express it using affine wires and square gates \(s=L(n)^2\) with affine integer-valued \(L\), by replacing a product \(z=xy\) by the three squares of \(x+y,x,y\) and the linear relation \(2z=s_1-s_2-s_3\). Retain the linear equations (including output pins) as one fixed rational affine hull. Original nonnegative variables satisfy the strict condition \(n_i>-1\), equivalent on integers. Replace each square equation by the strict convex admission inequality \(s>L(n)^2-1/2\). Their intersection with the affine hull is relatively open convex rational semialgebraic, with fixed dimension and number of inequalities. On ordinary integer atoms each residual \(s-L(n)^2\) is exactly a nonnegative integer. Impose mass one and the two affine degree-two moment equations
\[
       \mathbb E\sum_{\rm gates}(s-L(n)^2)=0,
       \qquad \mathbb E(a-N)^2=0.
\]
All actual positive-weight atoms satisfy the whole arithmetic system with input \(N\); conversely a solution gives a Dirac witness. Hence feasibility is recursively enumerable complete. The argument uses a fixed finite list of strict rational convex quadratic inequalities (equivalently a single strict convex semialgebraic maximum inequality), not a claim of one strict quadratic inequality. In combination with the positive proof this completes Theorem~\ref{convexatoms}. The classical integer-point problem of Khachiyan--Porkolab concerns convex semialgebraic sets, not arbitrary moment combinations and projected limits; the present proof uses that decision algorithm as a subroutine and the additional closure coverage to decide exact optima.

\section{Closed moment cones of arbitrary order}
\label{sec:properread}
Actual and closed cones have different exact optimization theories.
A positive coercive read gives a closure algorithm without any general
high-degree polynomial integer-positivity oracle.

\begin{theorem}[Arbitrary order with a proper read]\label{thm:properread}
Let $C\subset\R^{k+l}$ be a convex algebraic semialgebraic set, possibly
nonclosed or lower dimensional, and let $S=C\cap(\Z^k\times\R^l)$.
Let $\Phi$ be an algebraic polynomial feature map of degree at most
$d\ge1$. Suppose a supplied linear read $h=\ell_0\Phi$ satisfies
$h\ge\epsilon>0$ on $C$, and its homogeneous degree-$d$ part $h_d$
is strictly positive on every unit recession direction of $\cl C$.
For $l=0$ the uniform lower bound on $C$ may be replaced by $h>0$ on $S$; the recession condition on $h_d$ is retained.
Then $L=\cl\cone\Phi(S)$ admits an effective enumeration of closed
semialgebraic subcones covering every real point of $L$, and exact
membership of algebraic points is decidable.
The same holds for finite unions of such supports and maps sharing the
output read, with degrees allowed to differ.

Feasibility in $L$ under compact convex algebraic semialgebraic targets
is decidable. A continuous finite-valued algebraic semialgebraic
quasiconvex objective on such a target, if feasible, has an attained
algebraic minimum, decidable comparisons of the form minimum
$\le a$ for algebraic $a$, and computable additive approximations.
The maximization version uses quasiconcavity.
\end{theorem}

\begin{proof}
First decompose the physical support into finitely many components
having an interior mixed-integer point in affine coordinates.
For clarity, rationalize the affine hull of the projection onto the
integer coordinates: expand its algebraic affine equations in a
rational basis of a number field and solve the resulting rational
integer linear system. The integer solutions are an affine integer
lattice, or the component is empty. Substitute its lattice basis;
repeat if the projected affine hull drops again. Then the integer
projection has full affine span in the remaining integer parameters.
The full affine hull of the transformed joint set is parameterized
by these integer coordinates and additional free real coordinates,
using an algebraic affine section and a basis of the real kernel.
The map back to the physical coordinates is injective affine.

The convex semialgebraic integer feasibility theorem of Khachiyan
and Porkolab~\cite{kp} decides whether the projected set has integer
points and whether its interior has one. These queries allow strict
and Boolean predicates and real quantified variables; algebraic
constants may be specified by rational polynomial equations and
isolating intervals. If an interior integer point exists, it lifts
to an interior point in the joint affine coordinates by the
relative-interior projection identity. Otherwise, if the projection
has positive dimension $j$, the lattice-width flatness theorem
\cite{flatness} gives a nonzero integer direction with finite width.
For an unbounded or nonclosed projection, apply flatness to a compact
convex exhaustion of its interior containing a fixed ball. The
dimension-only bound on width and the fixed ball bound the norms of
the integer directions, so a single direction works along an
unbounded subsequence of this exhaustion. Its finite width extends
to the closure. Enumerate integer $a\ne0$ and bounds $p\le q$ until
quantifier elimination verifies $p\le a^T n\le q$ throughout the
projection. Slice along $a^T n=i$, $p\le i\le q$ integral, and repeat.
Every slice lowers the integer dimension. This is a finite effective
decomposition preserving all actual atoms. A component of integer
dimension zero is a pure real semialgebraic set.

In each component let $D$ denote the set of physical unit recession
directions, computed from the closed convex set in its transformed
coordinates and the injective affine map. These are precisely the
physical limiting directions of unbounded sequences of actual atoms.
Necessity follows by taking convex combinations of an unbounded
sequence with any fixed point of the closed convex set. Conversely,
an interior anchor in transformed coordinates can be translated
along any recession direction together with a fixed-radius ball:
$\operatorname{int}C'+\operatorname{rec}(\cl C')\subset
\operatorname{int}C'$ in full-dimensional coordinates. For a direction
$(v_n,v_w)$ choose arbitrarily large positive integers $t$ with
$\operatorname{dist}(t v_n,\Z^j)\to0$ by simultaneous torus recurrence.
Round the integer coordinates of the translated anchor and leave the
real coordinates unchanged. The correction tends to zero and stays
in the translated ball. This realizes every direction, including
irrational ones. For pure real components no rounding is needed.

Normalize actual outputs by $a(z)=\Phi(z)/h(z)$; all have read one.
For physically unbounded sequences with unit direction $v\in D$ the
normalized limit is
\[
 E(v)=\frac{\Phi_d(v)}{h_d(v)} .
\]
The set of such escapes is compact semialgebraic, since $D$ is compact
and $h_d>0$ there. Each escape really is a limit by the preceding
rounding construction. Bounded physical sequences have bounded
transformed coordinates, hence take only finitely many integer
tuples. For every one fixed tuple include the closure of the normalized
output of its whole real fiber, computed by quantifier elimination.
All these fiber closures are bounded: on bounded physical regions use
$h\ge\epsilon$, or the finitely many actual atoms in the pure integer
case; on unbounded regions any unit limiting direction lies in $D$ and
has positive $h_d$. Therefore the closure $A$ of normalized actual
outputs is compact, and is exactly the union of the finite collection
of escape sets and the countable collection of fiber closures.
The empty support gives $L=\{0\}$.

All points of $A$ have read one, so $\cone A$ is closed by compactness
of $\operatorname{conv} A$, and equals $L$. Finite unions of the listed
pieces generate closed semialgebraic cones by conic Carath\'eodory
and quantifier elimination. Enumerating them gives the asserted
all-real inner cover and a membership YES search.

For NO, if $b\notin L$, separate by a real row $u$ with
$uL\ge0$ and $ub<0$. Adding a sufficiently small positive multiple of
$\ell_0$ makes the row uniformly positive on $A$, still negative at
$b$. Approximate the resulting row by a rational row $q$ preserving
both strict margins. In particular for each component,
$q\Phi_d(v)>0$ on its unit recession set $D$. The polynomial
$q\Phi$ therefore has bounded real negative region on that component:
an unbounded real negative sequence would have a unit recession limit
with positive leading value, a contradiction. Enumerate rational rows
and integer radii jointly; check $qb<0$, and by quantifier elimination
check nonnegativity on the real component outside the radius. Inside
the radius only finitely many integer tuples occur in transformed
coordinates, and each remaining real test is semialgebraic.
These are valid separation certificates and one exists. Dovetail
with the YES search. No decision of noncoercive high-degree integer
polynomial positivity is needed. For compact convex targets disjoint
from $L$, strict separation gives $uL\ge0$ and $\max_T u<0$.
The same perturbation and rational approximation work uniformly on
the compact target; replace $qb<0$ in the search by $\max_T q<0$.
YES tests intersection with the enumerated cones by quantifier
elimination.

A continuous quasiconvex objective has compact convex weak sublevel
targets. Thus the weak threshold algorithm gives arbitrarily tight
rational brackets for its minimum, which exists by compactness.
A minimizing point belongs to one finite semialgebraic inner cone;
the minimum on that cone intersected with the target is the same and
algebraic by quantifier elimination. This does not give a terminating
search for the exact algebraic representation. Constant polynomial
maps and zero-dimensional supports are decided directly using
convex integer feasibility, with at most one ray per constant map.
\end{proof}

In particular full raw moments on a nonnegative physical support
retain $h=1+\sum_i z_i^d$, as do all signed raw even orders. Arbitrary
linear projections retaining the read are allowed. For odd signed
orders on rational polyhedra one can remove this qualification for
the full raw feature vector.

\begin{corollary}[All signed raw orders on rational polyhedra]
\label{cor:signedraw}
For ordinary integer points in any rational polyhedron, the entire
closed raw moment cone through any finite degree has an effective
all-real inner cover and decidable algebraic membership. Compact
convex target feasibility and continuous quasiconvex weak comparisons,
algebraicity of the minimum and computable precision hold as above.
\end{corollary}
\begin{proof}
Only odd order needs attention. Convert strict rational inequalities
to weak integer inequalities by clearing denominators and adjusting
integer right sides. Split the rational recession lineality using
unimodular coordinates $(w,z)$, with $w\in\Z^r$ free and $z$ in a
rational polyhedron of pointed recession. Replace the latter
polyhedron by the integer hull $Q$ (effective by the rational integer
hull theorem~\cite{schrijver}), preserving the actual integer atoms.
Test empty support separately. Raw moment vectors transform by an
invertible rational linear map under these coordinate changes.

All pure-$w$ homogeneous order-$d$ coordinate directions belong to
the lineality of the closed cone: fix an actual $z$, round $tu$ to
integer $w$, and scale the feature vector by $t^{-d}$. The pure
Veronese vectors attained this way span exactly these coordinates;
for odd $d$, their negatives occur by replacing $u$ by $-u$.
Drop these coordinates. The original closed cone is the inverse
image of the quotient closed cone since the dropped space is in its
lineality. For $r=0$ or $d=1$ the pointed part has a coercive
positive read $l(z)^d$, where $l(z)=M+\ell z\ge1$ on $Q$ and
$\ell$ is strictly positive on nonzero recession directions.
For a singleton zero-dimensional $Q$ take $l=1$.

For odd $d\ge3$ with free $w$ let $\Phi'$ denote the retained
monomials and use the read
\[
 h(w,z)=(1+\norm w^2)^{(d-1)/2}l(z)+l(z)^d.
\]
Here $l(z)$ controls $1+\norm z$ on $Q$ by positivity on its recession.
The read uses only retained monomials, controls their absolute values
up to a constant (split $\norm w\le l$ and $\norm w>l$), and is
positive and coercive. Its leading form can vanish on pure-$w$
directions, so we explicitly classify the extra escapes.

If $z$ is not negligible compared with $\norm{(w,z)}$, take a unit
limiting direction $(u,v)$ with $v\ne0$ in the pointed recession
for the $z$ component. The leading read is
$\norm u^{d-1}\ell v+(\ell v)^d>0$ and normalization has the
usual homogeneous limit. Each such limit is realized by rational
recession ray approximations in $Q$ starting from an integer point,
and rounding free $w$. Include the closure of this bounded
semialgebraic escape family. Otherwise $\norm z=o(\norm w)$; take
$w/\norm w\to u$. Only retained monomials of $w$-degree $d-1$
survive, with coefficients $u^\alpha$ multiplying the limiting
normalized pair $(1,z)/l(z)$. Indeed the denominator is asymptotic
to $\norm w^{d-1}l(z)$ and all smaller $w$-degrees vanish by the
total degree bound. If $z$ is unbounded, the pair tends to
$(0,v/\ell v)$ for a unit recession vector $v$ of $Q$. This compact
semialgebraic family is realized by taking $w$ much larger than
actual recession sequences in $z$. If $z$ stays bounded and integral,
it is fixed on a subsequence. Enumerate a sphere image for each
such integer $z$ giving the pair $(1,z)/l(z)$ and arbitrary unit $u$.
All these pieces, plus finite bounded atomic boxes, cover the compact
normalized actual closure, so generate an inner-cone stream as before.

For a bounded real $z$ limit $z_*$ in the last case, write
$z_*=\sum_i\lambda_i z_i$ as a convex combination of integers in $Q$
using the integer hull. The normalized pair is a convex combination
of the corresponding normalized integer pairs with coefficients
$\lambda_i l(z_i)/l(z_*)$. Keeping $u$ fixed gives the same
combination of actual escapes. Thus every unbounded real sequence
has normalized limit, after subselection, in the convex hull of
the actual normalized escape set. A strict rational separator
perturbed by a small positive read as in Theorem~\ref{thm:properread}
is uniformly positive there. Its negative region on the real
$\R^r\times Q$ is bounded. Jointly enumerate rows and radii with
the real outside-radius and finite integer inside-radius tests
as above. This yields the NO search, without requiring the
homogeneous leading condition. Lift all inner pieces to the full
space by the dropped lineality. Compact convex targets project
to compact convex targets for feasibility; weak sublevels can
be projected individually. The same algebraicity proof uses
the lifted semialgebraic inner piece containing an optimizer.
\end{proof}

\begin{theorem}[Sharp exact-output obstruction for closed optimization]
\label{thm:closedhard}
Even for a fixed full nonnegative integer raw moment cone of degree
four, compact rational affine targets and a fixed rational linear
objective, exact optimal-value output is undecidable. All instances
of the construction are feasible, with attained rational optima and
computable additive precision. Throughout the compact closed class
of Theorem~\ref{thm:properread} (and Corollary~\ref{cor:signedraw}),
strict comparison of two optimal values is c.e., equality and
non-strict comparison are co-c.e.; the respective bounds are sharp.
An oracle for the halting problem suffices to produce exact algebraic
optimal values uniformly, and is necessary in the Turing sense.
\end{theorem}
\begin{proof}
Use the fixed universal DPRM quadratic system $Q_j(n)=0$ on ordinary
nonnegative arithmetic variables, with input coordinate $a=N$,
and an independent nonnegative integer dummy $s$. Take all raw
monomials through degree four on this single fixed orthant and
the reads
\[
 h=1+\sum_i n_i^4+s^4,\qquad
 g=\sum_j Q_j(n)^2,\qquad p_N=(a-N)^2,
\]
interpreted linearly on moment coordinates (the constant reads
the mass). The compact target imposes $h=1,g=p_N=0$ and all raw
coordinates in $[0,1]$. The bounds lose no normalized point, since
every nonnegative monomial through degree four is bounded above by
$h$. Only the coefficients in $p_N$ depend on the input.
Maximize mass, a fixed linear read. The normalized dummy-axis
escape is a feasible point of mass zero for every input.
Every feasible point is a finite convex combination of normalized
actual atoms and normalized degree-four recession escapes by the
proof of Theorem~\ref{thm:properread}. Both $g,p_N$ are nonnegative
on these generators, and their vanishing forces every actual atom
of positive coefficient to solve the universal system at input
$N$. Escapes of degree four have mass zero; the input pin $p_N$ also
vanishes on all such escapes. Thus the maximum is zero on NO
instances, and on YES instances is
\[
 \frac{1}{\min\{1+\sum_i n_i^4: Q_j(n)=0\ (\forall j),\ a=N\}}.
\]
The latter is rational and attained by a normalized single
integer solution with $s=0$; the denominator is a minimum of a
nonempty set of positive integers. The NO value is attained by
the dummy escape. Positivity of this optimum is r.e.-complete.

In the stated compact closed class every optimum is uniformly
computable as a real and algebraic. Strict order of two such values
is semidecided by refining rational brackets until they separate,
so the complementary comparisons and equality have the indicated
co-c.e. bounds. The construction proves sharpness even against zero
by reversing comparison or negating as appropriate. A halting oracle
decides equality of the computed real to each enumerated algebraic
candidate (inequality is c.e.); one candidate must work, giving
an exact representation. Conversely such a representation on the
constructed inputs decides the halting predicate by sign. No
computable bound on the denominator or bit length of the positive
rational optima in terms of the input exists, as it would decide
the same sign using computable precision. This does not contradict
the one-sided weak comparisons in the optimization direction.
It concerns closed-cone points, not actual probability laws, and
does not establish degree four as the minimal degree for this
closed-value obstruction.
\end{proof}

\section{An ordinary pointed cubic sector along an irrational ray}
The full ordinary pointed cubic feature problem is not settled here. There is nevertheless an exact noncoercive cubic class, with an arithmetic boundary inside that class.
\begin{theorem}[Centered cubic features]\label{centeredcubic}
Let \(x\ge1,y\ge0\) be ordinary integers, \(\alpha>0\) algebraic irrational, \(\delta\) algebraic, and \(e=y-\alpha x-\delta\). The complete trace-free projected closure and actual quasiconvex optimization results hold for arbitrary algebraic linear images of
\[
                         (1,x,x^2,e^2,xe^2).
\]
If \(\alpha\) is quadratic irrational and \(\delta\in\Q(\alpha)\), the signed feature \(e\) may also be included. Arbitrary convex semialgebraic moment targets and finite-valued quasiconvex semialgebraic objectives are allowed, with real weights, exact algebraic values and attainment. The separate feature \(xe\) is not included.
\end{theorem}
\begin{proof}
We give the stronger signed-feature proof with its precise field assumption. Arbitrary projected features have form
\[
        \Phi=A x^2+B xe^2+C x+E e^2+F e+G.
\]
For any fixed real \(s\), arbitrarily large \(x\) have \(e\to s\), by irrational rotation. More strongly, for every \(\lambda\ge0\) there are \(x\to\infty\), \(e\to0\) with \(xe^2\to\lambda\). Indeed, take convergents \(p/q\) of \(\alpha\), \(X=\lfloor q^{4/3}\rfloor\). The fractional parts of \(k\alpha\), \(0\le k<q\), lie within \(1/q\) of a permuted uniform grid. Thus some \(x=X+k\) admits \(e=\sqrt{\lambda/X}+O(1/q)\). Here \(x/X\to1\), \(\sqrt X/q\to0\) and \(X/q^2\to0\); the resulting \(y\) is nonnegative for large \(x\). Both approximations require only irrationality.

We use a simple exact one-variable arithmetic orbit observation. In the quadratic field \(\Q(\sqrt D)\), clear denominators by an integer \(c_0>0\) so that \(\gamma=c_0 e=u+v\sqrt D\) has integral coefficients. On any fixed nonzero norm equation \(u^2-Dv^2=N\), all integral solutions split effectively into finitely many orbits of multiplication by a positive norm-one integer unit \(\epsilon>1\) (available by the classical Pell theorem). Indeed by multiplying by a power of \(\epsilon\), place \(|\gamma|\) in \([1,\epsilon)\); then \(|\gamma'|=|N/\gamma|\le|N|\), bounding both integer coefficients of a representative. The inverse affine map from \((u,v)\) to \((x,y)\) is rational and invertible because \(\alpha\) is irrational. Its integer congruence restrictions are periodic in the unit orbit, since multiplication by \(\epsilon\) is invertible modulo each fixed denominator. Thus finitely many Laurent-affine parametrizations in a geometric variable \(s=\epsilon^{hj+r}\), \(j\in\Z\), cover the norm locus with all further semialgebraic constraints retained; the zero norm case is a singleton or empty. For such geometric variables and any semialgebraic features, both ends \(s\to0,\infty\) are captured by the one-variable continuous semialgebraic directional limits, since a semialgebraic subset accumulating at an end contains a whole interval there and the geometric sequence hits it. The remaining actual parameters lie in a finite middle range. Positivity on the orbit likewise has a finite REAL semialgebraic certificate: a negative-parameter set must avoid the geometric progression, hence be bounded away from both ends, with the absence of end tails certified by QE and the finitely many middle powers checked exactly. The same one-variable argument applies to ordinary discrete tails. Consequently these orbit pieces have the all-real inner-cone stream, finite real positivity transfer and exact semialgebraic zero restrictions of the one-scalar proof, with two ends instead of one.

\paragraph{Closure coverage.}
If \(B=0\), the original quadratic closure theorem applies. Otherwise include the \(B\) ray, obtained by large \(x\) and positive \(e\) proportional to \(x\), and fixed-integer-\(x\) column streams. For any remaining normalized limit pass to \(x\to\infty\). If \(|e|\not=o(x)\), pass to \(|e|\ge cx\) and the \(B\) term dominates. Otherwise \(e=o(x)\). If \(A\ne0\), its ray is genuine by bounded \(e\), so include it. Opposite nonzero \(A,B\) provide lineality; otherwise the norm of \(x^2A+xe^2B\) is bounded below by a fixed positive multiple of \(x^2+xe^2\), and all other terms are negligible. All these limits belong to the cone of the two rays. If \(A=0\) and \(|e|\to\infty\), again \(B\) dominates. If \(e\to s\) is bounded, include the closed cone generated by \(Bs^2+C\) over real \(s\), genuinely obtained by division by \(x\) and rotation. Any cancellation with nonzero \(C\) creates opposite rays; otherwise the only unresolved case is \(A=C=0,e\to0\). If \(xe^2\to\infty\), the direction is \(B\). For \(xe^2\to\lambda<\infty\), include the cone of \(\lambda B+G\) for \(\lambda\ge0\), genuine by the stronger approximation. Cancellation with nonzero \(G\) again yields lineality. The final case is \(A=C=G=0\), \(xe^2\to0\), with
\[
                       \Phi=e[(xe)B+eE+F].
\]
An irrational slope permits at most one integer point \(e=0\); otherwise if \(x|e|\to\infty\), \(B\) dominates. For bounded \(xe\), the norm of \(\gamma=c_0 e\) is bounded: its conjugate differs from \(\gamma\) by \(c_0[(\alpha-\alpha')x+\delta-\delta']\). Pass to one fixed integer norm and use the orbit stream just proved, enumerating all norms. All emitted pieces lie in the closed projected cone. The compact normalized-set/lineality argument of Theorem~\ref{main} now covers every real point: take closures of finite sums and recurse in a lower-dimensional quotient whenever a nonzero opposite pair appears.

\paragraph{Positivity and faces.}
A real functional gives \(q=ax^2+bxe^2+cx+de^2+fe+g\). If \(b<0\), a sufficiently large fixed \(x\) and \(y\to\infty\) refute positivity. If \(b=0\), use the quadratic oracle; a proper nonzero exposed quadratic has semilinear zeros by Appendix~A, whose linear components here have dimension at most one (a two-dimensional monoid would force the polynomial identically zero). Their further polynomial features are one-variable class. If \(b>0\), the minimum over real \(e\) for large \(x\) is
\[
                     ax^2+cx+g-\frac{f^2}{4(bx+d)}.
\]
The first nonzero among \(a,c,g\) must be positive, by bounded displacement, rotation toward zero, and the stronger \(xe^2\to0\) construction respectively. If positive, the displayed lower bound is eventually strictly positive; freeze a sufficient integer cutoff and certify the real tail by QE, checking finitely many integer columns with the univariate oracle. Zeros also lie in those columns. The remaining case \(a=c=g=0\) has \(q=e[(bx+d)e+f]\). Freeze a large \(X\) with \(bx+d\ge bx/2\) for \(x\ge X\), and integer \(R>2|f|/b\). Any tail negative or zero satisfies \(|e|\le R/x\), hence lies on finitely many integer norm loci as above. Use their orbit positivity certificates and zero restrictions, keeping all original inequalities; check finitely many central columns. All cutoffs and norm bounds can be frozen for any REAL positive functional, with the sufficient conditions expressed semialgebraically, giving algebraic transfer. Algebraic zeros in the orbit and column parametrizations remain one-variable semialgebraic restrictions. Thus actual convex feasibility by facial descent and the full nested-family algorithm apply, exactly as in Theorem~\ref{family}.

Finally if the signed feature is omitted, \(F=f=0\). In the last closure case the output is simply \(e^2(xB+E)\), so direction \(B\) regardless of smallness of nonzero \(e\). The critical positivity tail is \((bx+d)e^2\ge0\) with zero only at the at-most-one point \(e=0\), found by expanding an algebraic linear equation over \(\Q\). All other steps used only irrationality, so arbitrary algebraic irrational \(\alpha\) and arbitrary algebraic \(\delta\) are permitted in this even-displacement class.
\end{proof}

The precise higher-field difficulty for the signed feature is already visible with \(\delta=0\). For an arbitrary algebraic irrational slope let \(A=\mathbb E[xe^2]\), \(B=\mathbb E[e]\). On the convex domains \(B>0\) and \(B<0\), minimize \(A/B\) and \(-A/B\) respectively (quasiconvex by affine sublevels). The two infima equal the corresponding one-sided infima of \(x|e|\): on positive displacements the pointwise inequality \(xe^2\ge c_+e\) holds for the one-sided constant \(c_+\), and negative displacements only help that lower inequality; Dirac atoms prove the reverse bound. The negative side is identical. Their minimum equals \(\inf_{x\ge1}x\|x\alpha\|_{\Z}\), since nearest nonnegative integers are available for \(\alpha>0\). Thus exact optimization of this same sector for arbitrary higher-degree irrational slopes would decide the badly-approximable condition for those slopes; this is a reduction, not an undecidability proof. No full ordinary cubic result is claimed.

\section{A fixed compact feasible set and one rational objective coefficient}
\begin{theorem}[Exact compact phase diagram]\label{compactphase}
There exist three fixed independently dense algebraic scalar monoids, a fixed compact convex physical support with one convex quadratic epigraph inequality, and a fixed affine target in ordinary degree-two moments. For one fixed linear moment objective plus one varying rational coefficient, the exact infima encode all right-c.e. reals in \([0,1]\) by explicit known algebraic normalizations. The entire real-parameter landscape is the squared distance to a closed union of disjoint intervals accumulating at zero, minus a square. Its phase transitions can encode arbitrary right-c.e. reals, including noncomputable transcendental ones. All physical coordinates remain bounded, and no input-dependent translation or constraint is used.
\end{theorem}
\begin{proof}
Use the alphabet, fixed DPRM relation and exponent-slot encoder of Theorem~\ref{compactrightce}. Put \(O=\Z[\sqrt2]\), \(\eta=3-2\sqrt2\), \(\kappa=1/4\) and \(t_M=\eta^M\) for \(M\in\N\). The exact coefficient pair \((u_M,v_M)\in\Z^2\) of \(t_M\) is computable from \(M\). On even indices use a universal family of nonempty c.e. lists from the alphabet \(a-\sqrt2b\in[0,1]\), \(a,b\in\N\), with default 1; on odd indices use just 1. Take the upward closure of each list within this computable alphabet. This remains c.e., preserves its infimum \(\alpha_M\) and whether it contains that infimum, and has closure exactly \([\alpha_M,1]\). On even indices the infima cover all right-c.e. reals in \([0,1]\); odd infima equal 1.

For each listed \(r=a-\sqrt2 b\) allow the sole observed output
\[
                         t=t_M(1+\kappa r)\in\tfrac14 O.
\]
The coefficient pair \((c,d)\in\Z^2\) of \(t_M(4+r)\) is a fixed computable relation of the index and alphabet parameters (ring multiplication in \(O\)). Combine it with the list predicate, the exact unit-coding relation for \((u_M,v_M)\), and signed splits of all integer unknowns into nonnegative ones. A fixed DPRM circuit produces a fixed finite set of quadratic gate equations \(Q_j(n)=0\) over nonnegative integers. Conversely any solution gives precisely such a listed output and unit code.

Use the base-three exponent slots of Theorem~\ref{scalarhard} over \(F=\Q(\sqrt2)\), with \(\beta=2^{1/D}\) for a sufficiently large odd prime \(D\), so the powers up to \(D-1\) are a basis over \(F\). Keep the same negative dummy in the first scalar \(x\). Besides the gate slots \(E_j\), reserve one selected output slot \(E_t\) and an unused bonus block \(E_b\), separated by more than twice the maximum variable exponent. In the graph polynomial \(H(x,t)\) include the gate compiler, the slot terms
\[
  4\beta^{E_t}t-\beta^{E_t-e_{c_+}}x+\beta^{E_t-e_{c_-}}x
       -\sqrt2\beta^{E_t-e_{d_+}}x+\sqrt2\beta^{E_t-e_{d_-}}x,
\]
and the bonus \(A\beta^{E_b}(x^2+16t^2)\), with large fixed positive integer \(A\). Thus \(H\) is strictly convex quadratic. In the basis of powers of \(\beta\), the selected coefficients are the twice gate residuals and \(4t-c-\sqrt2d\). All unselected coefficients belong to \(O\): the gate coefficients have integral twice multinomial inverse for degree at most two, and \(4t,16t^2\in O\). The bonus has no selected slots. Exactly as before, take \(X\) the fixed first packed-scalar monoid, \(T=\tfrac14O\), and \(Y_0\) the \(O\)-span of the unselected powers. They are independently dense and FIXED, with no input translate. The equality \(y=H(x,t)\) is possible on them exactly for the listed outputs. The dummy packs every witness into a fixed bounded interval in \(x\); every output is in \([0,1+\kappa]\). Choose fixed rational boxes bounding those values and the graph, and admit \(y\ge H(x,t)\). Mass one and \(\mathbb E[y-H(x,t)]=0\) are fixed affine degree-two constraints forcing equality at each actual atom. The bounded rational companion lift of the previous section also applies to this graph and target if rational physical equations are desired. The three raw monoids remain algebraic.

Let \(T_{\rm act}\) be the set of actual graph outputs. Its closure is exactly
\[
 C_* = \{0\}\cup\bigcup_{M\ge0}[L_M,U_M],\qquad
 L_M=t_M(1+\kappa\alpha_M),\quad U_M=t_M(1+\kappa).
\]
The intervals are disjoint because \((1+\kappa)\eta<1\), and zero is their only additional accumulation point. Every \(U_M\) is actual, and \(L_M\) is actual exactly when its list contains its minimum. For objective \(\mathbb E t^2-2u\mathbb E t\), actual mixtures cannot lower the infimum of their atom objectives, and every listed output has a Dirac witness. Hence
\[
                    V(u)=\operatorname{dist}(u,C_*)^2-u^2.       \tag{P}
\]
For \(u\le0\) the value is zero and unattained, since every actual output is strictly positive; for \(u\ge U_0\) the active endpoint is the attained \(U_0\). Inside an interval \([L_M,U_M]\) the value is \(-u^2\), attained exactly when \(u\in T_{\rm act}\). Inside the gap \((U_{M+1},L_M)\) the nearest endpoint switches once, at
\[
                         b_M=\frac{U_{M+1}+L_M}{2}.
\]
The objective is the lower envelope of the two endpoint affine functions there. The \(U_{M+1}\) side always attains; the \(L_M\) side attains exactly when its list minimum exists; the crossing attains via \(U_{M+1}\). The value function is continuous, concave and \(2(1+\kappa)\)-Lipschitz, as an infimum of affine functions with slopes in \([-2(1+\kappa),0]\). The crossing on every even index is a known nonzero affine transform of \(\alpha_M\), because the other endpoint is fixed. Thus normalized transitions include all right-c.e. values.

For a literally single varying RATIONAL objective coefficient, compute the dyadic floor
\[
           c_N=2^{-(3N+5)}\lfloor2^{3N+5}t_N\rfloor.
\]
Since \(\eta>1/8\), \((1-1/32)t_N\le c_N\le t_N\); algebraic comparison computes the floor exactly and its bit length is \(O(N+1)\) (not claimed polynomial in \(\log N\)). Its nearest point of \(C_*\) is uniquely \(L_N\): distance to \(L_N\) is at most \((\kappa+1/32)t_N\), to any lower interval at least \((1-1/32-(1+\kappa)\eta)t_N\), and to any higher interval at least \((\eta^{-1}-1)t_N\). The latter two bounds are strictly larger; the extra point zero is farther as well. Therefore
\[
 V(c_N)=L_N^2-2c_NL_N,\qquad
 \alpha_N=\frac{(c_N+\sqrt{V(c_N)+c_N^2})/t_N-1}{\kappa}.
\]
Attainment is equivalent to list-minimum membership. Only the coefficient \(-2c_N\) on \(\mathbb E t\) varies. This recovers arbitrary right-c.e. reals after the stated normalization, not a claim that all unscaled values occur at these tilts. It also does not claim minimal observable count. The compact fixed model gives a value and phase obstruction even without an input-dependent admissible set, unlike the earlier translated-list construction.
\end{proof}

\section{Relation to prior work and limitations}
Quadratic lifting and moment cones have an extensive literature \cite{ds,ikls}. Burer and Letchford \cite{bl} analyze unbounded quadratic moment hulls, including extreme points, rays, and low-dimensional descriptions. Wei, Xu and Yu \cite{wxy} give an exact rank-one Chv\'atal--Gomory closure comparison for the full integer quadratic moment hull through dimension six and separation-complexity results for the rank-one closure. Their objectives concern hull descriptions and cut complexity, not the recursive exact closure membership algorithm for arbitrary algebraic projected quadratic images considered here. Del Pia, Dey and Molinaro \cite{ddm} prove the stronger NP bound for feasibility of a single rational mixed-integer quadratic inequality. Our appendix allows algebraic coefficients and obtains exact zero restrictions and finite real positivity certificates; the new optimization theorem uses more than a single quadratic-inequality decision, namely exact recognition of projected limits and reserve correction under fixed constraints. Jeroslow~\cite{jeroslow} proved undecidability for integer programming with quadratic constraints. Theorems~\ref{boundary} and~\ref{values} instead optimize over convex actual moment sets of probability laws, with only affine target constraints and fixed quadratic objectives. The former isolates attainment at a known optimum; the latter separates exact and approximate value computation in the bounded and unbounded regimes. Theorems~\ref{rightce}--\ref{knowntopology} use the same classical DPRM and finite moment mechanisms to identify universal right-c.e. values and sharp decision complexity, including optimizer topology with a supplied optimizer. The bounded-trace affine-quadratic obstructions persist for covariance-only quadratic optimization under fixed means and uniform near-isotropy. They do not concern integer-point optimization with polynomial constraints alone, nor arbitrary measures on compact continuous semialgebraic supports. The classical quadratic characterization~\cite{luc,schaible} is not novel; its arithmetic optimization consequence follows from our closure algorithm. The general quasiconvex theorem goes beyond that characterization. Khachiyan and Porkolab~\cite{kp} optimize integer points in convex semialgebraic sets; that model uses integer decision vectors, not arbitrary real-weight laws on integer atoms subject to moment constraints. Agrawal and Boyd~\cite{dqcp} discuss bisection for quasiconvex optimization through convex feasibility. Our nested-family theorem instead decides exact endpoint comparisons and algebraic isolation over the nonclosed actual cone, using recession and radial-tangent quotient certificates. The scalar-observable results combine classical analytic semialgebraic stratification and integer linear arithmetic with exact moment-family decisions; the two-observable hardness uses the fixed DPRM system through separated number-field coefficients. In particular this does not assert undecidability of ordinary polynomial optimization over two integer coordinates. For the full field-lattice quartic obstruction we use the published theorem of Alp\"oge, Bhargava, Ho and Shnidman~\cite{abhs}, explicitly concerning rings of integers rather than number fields themselves. The exact degree-three optimization proof instead uses affine lattice density and low-degree facewise zero restrictions. The admission results distinguish the geometry of the atom set from convexity of the moment target: a single convex quadratic atom inequality, unlike polyhedral admission, suffices for fixed compact linear-objective hardness in the dense observed arithmetic model. Theorem~\ref{convexatoms} treats arbitrary convex semialgebraic admission on ordinary mixed integer/real atoms for affine features. It uses the integer-point algorithm of Khachiyan and Porkolab, flatness~\cite{flatness}, and standard torus character and averaging arguments to cover projected limits and obtain exact finite-law optimization; it is not an improvement to their integer-point complexity bound. Its degree-two negative direction uses classical DPRM arithmetic and elementary strict integer square inequalities, rather than a new Diophantine theorem. Theorem~\ref{thm:properread} treats arbitrary feature degree under a proper positive read for closed-cone recognition, not arbitrary actual high-degree optimization; Theorem~\ref{thm:closedhard} identifies the different decidability of exact values on compact closed sections. The centered cubic result of Theorem~\ref{centeredcubic} uses standard continued fractions and Pell units but deliberately excludes the separate mixed-displacement feature, and its higher-irrational reduction is not an undecidability result. Theorem~\ref{compactphase} fixes the physical admission, raw scalar monoids and affine moment constraints, leaving only one objective coefficient; it concerns dense arithmetic observations, not a bounded ordinary integer alphabet. No efficiency comparison, fixed rank-one cut description, general higher-degree actual support theorem, general nonconvex optimization algorithm, or assertion that arbitrary quasiconvex epigraphs are convex is made. Targeted public literature searches, including indexed Hexagon searches, did not identify the combined result; this is not certification of worldwide priority.

\appendix
\section{Integer support and closed additive images}

Call a set \emph{linear} if it is of the form
\[
 b+\sum_{j=1}^k \N r_j,\qquad b,r_j\in\Z^d.
\]
A finite union of linear sets is called semilinear here; generators
need not be independent or nonnegative. A linear image of such a set
under an integer matrix is again semilinear, and affine translates
are permitted.

\begin{lemma}[Integer polyhedra]\label{monoid}
The integer points of a rational polyhedron form an effectively
computable finite union of linear sets. In particular this holds
for the integer solutions of any finite system of rational linear
equations and inequalities.
\end{lemma}
\begin{proof}
Intersect a polyhedron with the finitely many signed coordinate
orthants to obtain pointed rational polyhedra. For a nonempty
pointed piece write
\(P_0=Q+\operatorname{cone}(r_1,\ldots,r_k)\),
where \(Q\) is the bounded convex hull of its vertices and the
\(r_j\) are integral recession generators. These are computable
by the rational polyhedral decomposition theorem~\cite{schrijver}.
Every integer \(x=q+\sum t_j r_j\) in \(P_0\),
where \(t_j\ge0\), subtracts \(\sum\lfloor t_j\rfloor r_j\)
to give an integer point of \(P_0\) in the bounded region
\(Q+\sum_j [0,1]r_j\). Enumerate its finitely many integer points,
testing membership in \(P_0\). For every obtained base point, adding
nonnegative integer sums of recession generators stays in \(P_0\).
Taking their union gives exactly the integer points. Union over
the pointed pieces proves the assertion.
\end{proof}

If linear equations have algebraic coefficients but their variables
are integers, one can replace them by rational equations exactly:
expand all coefficients and constants in a rational basis of a
common finite number field, then equate basis coefficients.
This observation, together with Lemma~\ref{monoid}, will implement
all projected zero restrictions.

\begin{lemma}[Positive neutral directions and integer characters]
\label{group}
Let \(L:\R^j\to\R^t\) have full row rank, with arbitrary real
coefficients, and suppose \(Ld_0=0\) for a vector \(d_0\) strictly
positive in all \(j\) coordinates. Then
\[
       \overline{L\N^j}=\overline{L\Z^j}=:G.
\]
Let \(r_1,\ldots,r_s\) be an integer lattice basis of
\(\Z^j\cap\ran L^T\), and let \(\xi_i\) solve \(L^T\xi_i=r_i\).
With \(A\) the matrix of rows \(\xi_i^T\),
\[
                      G=\{y:Ay\in\Z^s\}.                 \tag{1}
\]
If \(L\) is algebraic, all this lattice and linear data is
computable.
\end{lemma}
\begin{proof}
The pigeonhole argument for simultaneous approximation gives positive
integer multiples of \(d_0\) arbitrarily close to integer vectors:
partition the unit cube into \(R^j\) boxes of side \(1/R\) and
compare the fractional parts of the first \(R^j+1\) multiples.
If the resulting multipliers have a bounded subsequence as
\(R\to\infty\), a fixed positive multiple is integral exactly,
and its multiples can be taken. Otherwise take a diverging
subsequence. In either case there are integer vectors
\(n_\ell\to+\infty\) componentwise with \(Ln_\ell\to0\).
For every \(z\in\Z^j\), eventually \(n_\ell+z\in\N^j\)
and \(L(n_\ell+z)\to Lz\). This proves the closure identity.

The elementary closed subgroup structure theorem for Euclidean
space states that a closed additive subgroup is a linear subspace
plus a lattice in a complementary subspace. Consequently
a point belongs to it exactly when every real linear functional
taking integer values on the subgroup takes an integer value
at the point. Indeed, decompose into the vector part, the real
span of the lattice and its complement, and use dual lattice
coordinates; a point outside the span can be separated by an
arbitrary linear functional vanishing on the span. The functionals
integer on \(L\Z^j\) are precisely the \(\xi\) with
\(L^T\xi\in\Z^j\). Continuity gives the same condition on
\(G\). Since \(L^T\) is injective, the basis \(r_i\) gives all
characters and proves (1); its members are linearly independent
over \(\R\) because they are integer vectors independent over \(\Q\).

For algebraic \(L\), compute real-algebraic linear equations for
its row space and expand in a rational number-field basis to
get exactly its integer member equations. Compute an integer
lattice basis by rational elimination and Smith normal form,
then solve for the \(\xi_i\). The zero-dimensional range or
empty basis is interpreted in the natural way.
\end{proof}

\section{Quadratic nonnegativity and exact zero sets}

\begin{theorem}[Algebraic integer quadratic oracle]\label{oracle}
Let \(q(n)=n^THn+c^Tn+d\) have algebraic coefficients,
\(H=H^T\), on \(\N^k\). There is a terminating algorithm to decide
whether \(q\ge0\) on \(\N^k\). If it is nonnegative, the algorithm
computes its exact zero set as a finite union of linear sets.
Consequently existence of an integer solution to a single quadratic
inequality \(q(n)\le0\) is decidable. These conclusions hold as well
on any supplied semilinear integer support.
\end{theorem}
\begin{proof}
We induct on the number \(k\) of nonnegative integer variables.
The case \(k=0\) is a constant. Two necessary conditions for
nonnegativity are
\begin{align}
 x^THx&\ge0 && (x\ge0),\tag{A}\label{cop}\\
 c^Tx&\ge0 && (x\ge0,\ x^THx=0).\tag{B}\label{slope}
\end{align}
Both are decided by real quantifier elimination.
If \eqref{cop} fails, scale a negative direction to infinity
and round its coordinates to nonnegative integers. A bounded
rounding error cannot compensate the negative quadratic leading
term. If \eqref{cop} holds, at a nonnegative null vector \(x\) one has
\[
 (Hx)_i=0\quad(x_i>0),\qquad (Hx)_i\ge0\quad(x_i=0)
\]
by differentiating along both signs in the positive coordinates
and inward in the others. Thus if \eqref{slope} fails, round the
positive-support coordinates of \(t x\), leaving its zero
coordinates zero. The bounded rounding error has exactly zero
cross term with \(H(tx)\). The quadratic contribution stays
bounded, and the linear contribution tends to minus infinity.
Either failure therefore gives a negative answer.

We now suppose both necessary conditions pass.
Call a nonzero vector \(d_0\ge0\) \emph{stationary neutral}
if \(Hd_0=0\) and \(c^Td_0=0\). Its existence is a linear
algebraic feasibility test. We consider the two alternatives.

\paragraph{No stationary neutral direction.}
Let \(x\) range over nonnegative unit null vectors of \(H\).
Since \(x\) is a null vector, \(Hx\ge0\) as above.
If some coordinate \((Hx)_j>0\), then \(x_j=0\).
In a sufficiently small conic neighborhood of \(x\) there is
a fixed \(a>0\) such that for all \(n\) in that neighborhood,
\[
        H_j(n-t n_j e_j)\ge a\norm n\qquad(0\le t\le1),
\]
where \(H_j\) is the \(j\)-th row of \(H\). Indeed both
\(n/\norm n\) and its segment obtained by deleting its
\(j\)-th coordinate are uniformly close to \(x\); the row
value at \(x\) is positive. Integrating the quadratic's
coordinate derivative and using copositivity at the
nonnegative point with coordinate \(j\) deleted gives
\[
              n^THn\ge 2a\norm n\, n_j .
\]
Hence \(q(n)\le0\) and \(\norm n\ge1\) imply a uniform
bound on \(n_j\) in this neighborhood.
If instead \(Hx=0\), then \(c^Tx>0\), because
\eqref{slope} holds and there is no stationary neutral
direction. In a neighborhood of that direction the linear
term is at least a positive constant times \(\norm n\);
the quadratic term is nonnegative. No nonpositive values
occur there outside a bounded ball.

Compactness gives finitely many such neighborhoods covering
all null directions. On the remaining compact set of unit
orthant directions the quadratic leading form is strictly
positive, so nonpositive values there lie in a bounded ball.
Consequently some integer \(B\) satisfies
\[
 \forall n\ge0:\quad
      q(n)\le0\ \Longrightarrow\ \bigvee_{i=1}^k n_i\le B.
                                                               \tag{2}
\]
The argument includes the case of no null directions.
Find a bound by enumerating integers \(B\) and testing
(2) by real quantifier elimination. The proof ensures
eventual success. Enumerate the finitely many slices
\(n_i=b\), \(0\le b\le B\), for each \(i\). On each slice
we have a quadratic in \(k-1\) variables; apply induction.
These slices contain every nonpositive integer point.
They therefore detect every negative point, and, if
nonnegative, give all zeros by a finite union of the
returned linear sets with the fixed coordinate inserted.

\paragraph{A stationary neutral direction.}
Choose one such \(d_0\) with algebraic coordinates.
Let \(J\) be its positive support, and write
\(n=(m,z)\), \(m\in\N^J,z\in\N^{J^c}\).
The principal block \(H_{JJ}\) is positive semidefinite:
for any real vector on \(J\), adding a sufficient multiple
of \((d_0)_J\) makes it nonnegative without changing its
quadratic value, since \(Hd_0=0\).
Take \(L\) to be an independent-row submatrix spanning the
rows of the stacked matrix
\[
                 \begin{bmatrix}H_{JJ}\\ H_{J^c,J}\\c_J^T\end{bmatrix}.
\]
It has \(t\le |J|-1\) rows because
\(L(d_0)_J=0\) and \((d_0)_J>0\).
A linear algebra computation over \(\A\)
gives an exact polynomial factorization
\[
                         q(m,z)=Q(Lm,z).                       \tag{3}
\]
Indeed any change in \(\ker L\) annihilates the terms
quadratic and linear in \(m\), including their cross terms
with \(z\); one may evaluate using a fixed linear right
inverse of \(L\). The leading quadratic block of \(Q\) in
its first variable \(y=Lm\) is positive semidefinite.

Apply Lemma~\ref{group} to \(L\). With its character matrix
\(A\), choose algebraic matrices \(U,V\) such that
\[
 AU=I_s,\qquad AV=0,\qquad [U,V]\text{ invertible}.
\]
These are obtained by a right inverse and a kernel basis.
Every \(y\in G\) has the unique form
\(y=Up+Vw\) with \(p\in\Z^s\),
\(w\in\R^{t-s}\). At each fixed \(z\) continuity and density
imply the equivalence
\[
 q\ge0\text{ on }\N^k
 \quad\Longleftrightarrow\quad
 Q(Up+Vw,z)\ge0
 \quad( p\in\Z^s,\ z\in\N^{J^c},\ w\in\R^{t-s}).           \tag{4}
\]
Write the expression on the right as
\[
       w^T M_0w+b(p,z)^Tw+h(p,z),\qquad M_0\succeq0,
\]
where \(b\) is affine and \(h\) quadratic.
If \(b(p,z)\) does not belong to \(\ran M_0\) for a
discrete choice of \((p,z)\), its continuous quadratic
is unbounded below along a kernel direction, implying
negative original integer values by (4).
Whether this happens is a finite coefficient check:
the projection of affine \(b\) onto the kernel of
\(M_0\) vanishes on the entire discrete domain exactly
when it vanishes identically, as is tested at zero and
at each standard positive unit vector. If it does
vanish identically, find an algebraic affine solution
\(w_0(p,z)\) to
\(2M_0w_0+b=0\). With
\(q_*(p,z)=Q(Up+Vw_0(p,z),z)\), the exact identity is
\[
 Q(Up+Vw,z)=q_*(p,z)+(w-w_0)^TM_0(w-w_0).                     \tag{5}
\]
Therefore (4) reduces to nonnegativity of the single
algebraic quadratic \(q_*\) on \(\Z^s\times\N^{J^c}\).
Split the signed integer coordinates into their finitely
many sign orthants. Each gives at most
\[
                        s+|J^c|\le t+|J^c|\le k-1
\]
nonnegative integer variables. By induction all such
problems are decidable. This concludes the nonnegativity
test. Empty continuous or discrete coordinate lists
are allowed in the formulas.

Finally suppose the answer is nonnegative. Induction
computes the exact zeros of \(q_*\) on the mixed
integer domain as a finite union of linear sets, restoring
the signs after the orthant splits. By (5) a zero of the
original \(q\) must in addition satisfy
\[
                  M_0(w-w_0(p,z))=0,\qquad Lm=Up+Vw .
\]
Here \(p=ALm\) is an integer linear read of \(m\),
because its rows are \(r_i^T\), and \(w\) is a fixed
algebraic linear read of \(Lm\) from \([U,V]^{-1}\).
For each linear set of allowed \((p,z)\), introduce its
nonnegative integer monoid coefficients as auxiliary
variables. Impose its defining affine equations along with
the displayed stationary equations, substituting the known
linear reads for \(p,w\). These are only algebraic
\emph{linear} equations in integer variables.
Expanding in a rational number-field basis and applying
Lemma~\ref{monoid} gives a finite union of linear sets
for their solutions; projection to the original integer
\((m,z)\) gives exactly the zeros.
All maps can be computed by algebraic arithmetic.
This completes the induction. The assertion for arbitrary
semilinear support follows by substituting each of its
linear-set parametrizations into \(q\) and projecting
the resulting zero sets.
\end{proof}

The decision above works with an indefinite copositive leading block.
It is important that the neutral direction is in the full kernel of
\(H\), not merely a null direction of \(x^THx\) on the orthant.
The latter can have nonzero inward derivative at the boundary; those
directions were handled by the bounded-coordinate reduction.
The dense-image step permits irrational neutral directions and
does not replace an integer optimization problem by an unwarranted
continuous relaxation: it uses the exact computed integer-character
conditions (1).

\section{Finite semialgebraic certificates for real coefficients}

For the application to moments, effective positivity for algebraic
inputs alone is insufficient. A supporting quadratic obtained by
convex separation may initially have arbitrary real coefficients.
Rational approximation need not preserve the exact zero of its
prescribed expectation. We use the following transfer statement.

\begin{theorem}[Finite real certificates]\label{transfer}
For each quadratic \(q\) with arbitrary real coefficients that
is nonnegative on \(\N^k\), there is a finite first-order formula
over the rationals in the coefficients of a variable quadratic
\(\widetilde q\) and finitely many auxiliary real variables, with
the following properties:
\begin{enumerate}
\item the formula has a real solution whose quadratic is \(q\);
\item every solution of the formula has \(\widetilde q\ge0\)
on \(\N^k\).
\end{enumerate}
Universal quantifiers over real variables are allowed in the
formula. No integer quantifiers or fixed transcendental constants
are needed.
\end{theorem}
\begin{proof}
Induct on \(k\) as in Theorem~\ref{oracle}.
The case \(k=0\) is the ordinary constant inequality.
Apply the same mathematical dichotomy to the given real \(q\).
Its necessary conditions \eqref{cop}--\eqref{slope} hold,
by the same rounding proofs, which require no algebraicity.

If there is no stationary neutral direction, the compact
argument in the proof of Theorem~\ref{oracle} gives a fixed
integer \(B\) for (2). Include in the formula for
\(\widetilde q\) the universally quantified real implication
(2), with \(\widetilde q\) in place of \(q\).
For each finite slice \(n_i=b\), impose the inductively
obtained certificate for the restricted quadratic.
The original restrictions are all nonnegative, so the
original coefficients satisfy these certificates with suitable
auxiliaries. Any new solution must be nonnegative, since
a hypothetical negative integer point belongs to one of the
certified slices. Notice that the formula need not
preserve the original null geometry.

If there is a stationary neutral direction, select one
in the proof, with positive support \(J\). It need not have
algebraic coordinates. Use the same construction (3)
on the original real coefficients: choose an independent-row
submatrix \(L\), and factor through a real quadratic \(Q\).
In the certificate formula introduce an auxiliary vector
\(\widetilde d_0\) strictly positive on \(J\), zero elsewhere,
and require
\[
 \widetilde H\widetilde d_0=0,\qquad
 \widetilde c^T\widetilde d_0=0.
\]
Let \(\widetilde L\) be the same selected rows of the new
stacked matrix, require full row rank \(t\), and introduce
a quadratic \(\widetilde Q\) satisfying the polynomial identity
\[
             \widetilde q(m,z)=\widetilde Q(\widetilde Lm,z).
                                                               \tag{6}
\]
The selection of row indices and the polynomial identity
require only integer constants. They hold for the original
coefficients and their suitable auxiliaries.

Now choose, in the proof, the finite integer basis
\(r_1,\dots,r_s\) of \(\Z^J\cap\ran L^T\)
for the ORIGINAL real map \(L\). Such a basis exists as
a subgroup of an integer lattice, even when the original
coefficients are transcendental. These integer vectors
are the fixed constants used by the certificate. Introduce
auxiliary \(\widetilde A\), with rows satisfying
\[
 \widetilde A_i\widetilde L=r_i^T,
\]
and auxiliary \(\widetilde U,\widetilde V\) with
\(\widetilde A\widetilde U=I_s\),
\(\widetilde A\widetilde V=0\) and
\([\widetilde U,\widetilde V]\) invertible.
All requirements hold at the original coefficients
by Lemma~\ref{group}. Importantly, we need not preserve
the COMPLETE group of integer characters of a new map.
Every integer image of \(\widetilde L\) satisfies these
selected character equations; any additional characters
only shrink the actual image further.

In the certificate repackage
\(\widetilde Q(\widetilde Up+\widetilde Vw,z)\)
as a quadratic in \(w\) with auxiliary
leading matrix \(\widetilde M_0\), affine
\(\widetilde b(p,z)\), and quadratic constant term.
Require \(\widetilde M_0\succeq0\) and
an affine auxiliary function \(\widetilde w_0(p,z)\)
satisfying the polynomial identity
\(2\widetilde M_0\widetilde w_0+\widetilde b=0\).
Define the quadratic \(\widetilde q_*\) by evaluating
at this stationary function, via another coefficient identity.
These requirements hold at the original coefficients:
the original real quadratic is nonnegative on the entire
closed group by density, so the continuous minimization
argument in Theorem~\ref{oracle} guarantees all the stated
properties, without assuming the coefficients algebraic.

For each sign orthant of \(p\), impose an inductive
positivity certificate for \(\widetilde q_*\) on the
resulting nonnegative variables. The dimension is at
most \(s+|J^c|\le k-1\); the original reduced
quadratic was nonnegative, so these certificates exist.
Polynomial identities and matrix positivity are
first-order real polynomial conditions, and substitution
into the finitely many inductive certificates preserves
that form.

To see sufficiency, take any new solution of this
finite formula and any integer \(m,z\ge0\).
Set \(y=\widetilde Lm\).
The chosen characters give \(p=\widetilde Ay\in\Z^s\),
so \(y=\widetilde Up+\widetilde Vw\) for some real \(w\).
By (6), positive semidefiniteness and the stationary
identity, the new quadratic is at least
\(\widetilde q_*(p,z)\), which is nonnegative
by the inductive certificates. Thus the formula
is sound for every integer point. The only fixed
constants introduced throughout were rational,
in particular the integer basis vectors, row-index
choices, finite slice bounds and dimensions.
All original real coefficient and character data
that were not integers appear as VARIABLES, not
as constants. This is the required finite formula.
\end{proof}

Theorem~\ref{transfer} is not an assertion that the entire set
of nonnegative integer quadratics is one semialgebraic set.
There is a family of finite semialgebraic certificates,
whose discrete choices can depend on the particular real
quadratic. Its importance is that we can append finitely
many algebraic equalities or strict inequalities on the
coefficients and apply real-closed-field transfer. If a real
nonnegative quadratic satisfying those additional restrictions
exists, then an algebraic one does as well. For a finite
union of linear sets, apply the theorem to the pullback
quadratic on each integer orthant, using the same physical
quadratic coefficients but separate auxiliary variables.
There are finitely many certificates, so the same transfer
holds on that whole support.

\end{document}